\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=28mm,vmargin=25mm,ignoreheadfoot,verbose]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{RGB}{19,65,107}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdfauthor={Haibo Lu},pdftitle={A classification of generic stabilizability by real static output feedback at the critical dimension}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pl}{\mathcal P}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\V}{\mathcal V}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\scm}[1]{\mathcal L\bigl(#1\bigr)}
\newcommand{\mom}[1]{\mathcal I\bigl(#1\bigr)}
\newcommand{\field}{\mathbb R(u)}
\newcommand{\resp}{\mathcal D}
\newcommand{\MJ}{\mathcal M_J}
\newcommand{\MW}{\mathcal M_W}
\newcommand{\epar}{\mathrm e}
\newcommand{\opar}{\mathrm o}
\newcommand{\res}{\operatorname{res}}
\newcommand{\wedgeform}{\mathcal B}
\newcommand{\OO}{\mathrm O}
\newcommand{\MM}{\mathrm M}
\newcommand{\NN}{\mathrm N}
\newcommand{\hatS}{\widehat S}
\newcommand{\hatB}{\widehat B}
\newcommand{\hatC}{\widehat C}
\newcommand{\hatD}{\widehat D}
\newcommand{\PP}{\mathbb P}
\newcommand{\sheaf}{\mathcal O}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\meet}[1]{\langle #1\rangle}
\numberwithin{equation}{section}
\title{A classification of generic stabilizability by real static output feedback at the critical dimension}
\author{Haibo Lu\\ \normalsize Shanghai Institute of Technology}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider real continuous-time linear plants with $m$ outputs, $p$
inputs and $mp$ states. We prove that those stabilizable by real
static output feedback are dense if and only if the Grassmannian
$\Gr(m,\C^{m+p})$ has odd Pl\"ucker degree. Equivalently, one
channel count is one, or the smaller is two and the larger is
one less than a power of two. Otherwise, for each $M>0$ we
construct a nonempty Euclidean open set of plants on which every
real constant gain leaves a pole with real part greater than $M$.
To control unbounded gains we construct polynomial determinants
on real planes that omit every multiple of $t^{mp}$, including
zero. To complete the classification we move the center of a
dilation and combine the resulting relations at the roots of a target
polynomial with two vanishing moments and a further coefficient at infinity.
\end{abstract}
\section{Density at the critical dimension}\label{sec:intro}

Eremenko asks when stabilizable real plants are dense if the
number of states equals the number of entries in a static gain
\cite[pp.~2--4]{Ere}. We classify all input and output counts.

Fix positive integers $m,p$ and let $n=mp$. A plant $\Sigma=(A,B,C)$ in the
Euclidean space
\[
 \Pl_{m,p}=\R^{n\times n}\times\R^{n\times p}\times\R^{m\times n}
\]
has equations $\dot x=Ax+Bu$, $y=Cx$. Static feedback $u=Ky$
gives the state matrix $A+BKC$. Write
$\alpha(D)=\max_{\lambda\in\operatorname{spec}D}\Re\lambda$ and set
\[
 S_{m,p}=\{\Sigma\in\Pl_{m,p}:\ \alpha(A+BKC)<0
                  \text{ for some } K\in\R^{p\times m}\}.
\]
Ferudun \cite[Problem~6.1]{Fer} asks whether $S_{m,p}$ is dense
exactly when the Pl\"ucker degree of $\Gr(m,\C^{m+p})$ is odd.
Schubert's formula for this degree is \cite[(2)]{RS}
\begin{equation}\label{eq:degree}
          d(m,p)=(mp)!\prod_{i=0}^{m-1}\frac{i!}{(p+i)!}.
\end{equation}
We answer this question affirmatively.

\begin{theorem}\label{thm:classification}
The set $S_{m,p}$ is dense in $\Pl_{m,p}$ if and only if $d(m,p)$
is odd. Equivalently, the dense cases are
\[
 \min(m,p)=1\qquad\text{or}\qquad
 \min(m,p)=2,\quad \max(m,p)=2^j-1\quad(j\ge2).
\]
In these cases there is a dense open set of plants on which every
monic real polynomial of degree $n$ is the characteristic polynomial
of $A+BKC$ for some real $K$.

If $d(m,p)$ is even, then for every $M>0$ there is a nonempty open
set $\mathcal U\subset\Pl_{m,p}$ such that
\begin{equation}\label{eq:margin}
       \alpha(A+BKC)>M
       \quad\text{for all }\Sigma\in\mathcal U
       \quad\text{and all } K\in\R^{p\times m}.
\end{equation}
\end{theorem}

The set $S_{m,p}$ is open since a successful gain works for all
nearby plants. We use \emph{generic stabilizability} to mean that
this set is dense. Even in the cases of \eqref{eq:margin}, it
contains the nonempty open set given by $\alpha(A)<0$.

\subsection{Stabilization and pole placement}

For a generic complex plant, the pole placement map
$K\mapsto\det(sI_n-A-BKC)$ takes each monic value of degree $n$
exactly $d(m,p)$ times, counting multiplicities, by Brockett and
Byrnes \cite{BB}, \cite[Theorem~1.3]{RS}. The positive assertion in
Theorem~\ref{thm:classification} and Berstein's parity criterion
are classical \cite{Ber}, \cite[Corollary~1.4 and Proposition~1.5]{RS}.

Over $\R$ a nonsurjective map can still attain a Hurwitz polynomial,
one with all roots in the open left half-plane. On the open set
in \eqref{eq:margin} the map omits every Hurwitz polynomial. This
proves Conjecture~2.5 of Rosenthal and Sottile \cite{RS} on failure
of generic surjectivity at even degree. Willems and Hesselink
proved such failure at $(2,2)$, and Rosenthal and Sottile at $(2,4)$
\cite[Proposition~1.7 and Example~2.4]{RS}. Eremenko and Gabrielov
treated two outputs with an even number of inputs \cite[Theorem~1]{EGcounter}
and then all pairs of even counts \cite[Theorem~1.1]{EGpole}.
We allow exchange of inputs and outputs throughout.

When $m+p$ is odd the real map is surjective on a nonempty open
set \cite[Corollary~10]{EGdegree}. At $(5,6)$ such a set coexists
with the open set in \eqref{eq:margin}. Thus odd $m+p$ does not
suffice for generic stabilizability as claimed in \cite[p.~306]{EGpole}.
The corresponding passage in the preprint \cite[p.~3]{EGpre} uses
odd $d(m,p)$.

For stabilization, Byrnes and Anderson verified Molander's result
that $S_{2,2}$ is not dense \cite[Theorem~3]{BA}, \cite[p.~2]{Fer}.
Ferudun proved failure of density at $(2,4),(2,5),(3,3)$ and in
the families $(2,2k),(4,2k)$ \cite[Theorems~1.1--1.3]{Fer}.
At $(3,4)$ Hao \cite[Theorem~1]{Hao} gave a rational plant with a
neighborhood on which $\alpha(A+BKC)>1$ for every real gain.

The author's earlier preprint \cite[Theorem~1.1]{Lu} proves
\eqref{eq:margin} for all even-degree pairs with smaller count two
or three and for all pairs of even counts. The remaining range is
\begin{equation}\label{eq:high}
                m,p\ge4,\qquad \text{at least one count odd}.
\end{equation}
For the residue pairs $(0,1),(0,3),(3,1)$ modulo four in
\eqref{eq:high}, the author's unpublished manuscript \cite[Theorem~1.1]{Luhigh}
proves \eqref{eq:margin} using a dilation about zero. We complete the classification by
moving the center of dilation. This treats two odd counts congruent
modulo four and an odd count paired with a count congruent to two
modulo four. The dilation argument extends to $(3,p)$ for
$p\ge4$ with $p\not\equiv3\pmod4$. We give the remaining
constructions of \cite{Lu} here as well.

\subsection{The polynomial problem}

Put $N=m+p$. A frame is an $N\times m$ matrix $X$ of column rank $m$.
For a real $m\times N$ polynomial matrix $V(t)$ put
\[
                            F_X(t)=\det(V(t)X).
\]
This is defined up to a nonzero constant on the plane spanned by
$X$. A plane with $F_X\equiv0$ is a base point. Stacking $V$ over
a row basis of the annihilator of $X$ as in \cite[p.~3]{Ere}
gives the same determinant up to scale, by extending $X$ to a basis.

In the formulation of Eremenko \cite[p.~3]{Ere}, the criterion of
Byrnes and Anderson \cite[Theorem~1]{BA} equates generic
stabilizability to the realization of a nonzero multiple of $t^n$
on a real plane for every $V$ as below without base points.
As Ferudun notes \cite[Remark~2.4]{Fer}, Eremenko's definition of
degeneracy does not specify whether the test plane is real or
complex. Excluding complex base points is the stronger hypothesis.
We settle both versions.

\begin{corollary}\label{cor:grass}
Consider real $V$ whose maximal minors have greatest common divisor
one and maximum degree $n$. If $d(m,p)$ is odd, every such $V$ with
no real base point realizes every nonzero real polynomial of degree at
most $n$ as $F_X$, up to a nonzero scalar, on a real plane.

If $d(m,p)$ is even, there is such a $V$ with no complex base point
for which $F_X\notin\R t^n$ on every real plane.
\end{corollary}

To prove \eqref{eq:margin} we construct determinants missing the
whole line $\R t^n$. After reversal this says that every determinant
is nonconstant. Excluding zero even on the boundary of the chart of
gain matrices gives a uniform bound on the modulus of at least one
pole. Translating the state matrix then gives the prescribed margin.

Table~\ref{tab:cases} assigns a proof to each pair. For two outputs,
a zero determinant allows descent to polynomials in the squared
variable. For two even counts, we count conditions on a complex
matrix according to the dimension of the largest complex subspace
in a real plane.

In the dilation cases we evaluate two lists of polynomial rows on
the double cover $u=t-t^{-1}$. A first limit reduces a possible
failure to simultaneous approximation of two polynomial lines by
determinants differing in one row. Either determinant could tend
to zero before rescaling. We normalize their common covector and
study it as the dilation approaches a reflection.

\begin{table}[htbp]
\centering
\caption{Proofs up to exchange of $m,p$. Residues are modulo four.}\label{tab:cases}
\begin{tabular}{@{}ll@{}}
\toprule
Ordered counts after exchange & Argument \\
\midrule
$m=1$, or $m=2$, $p=2^j-1$, $j\ge2$ & Odd degree, Section~\ref{sec:plants}\\
$m=2$, $p\ge2$, $p+1$ not a power of two & Descent, Section~\ref{sec:two}\\
$m,p\ge4$ both even & Realification, Section~\ref{sec:incidence}\\
\midrule
\multicolumn{2}{@{}l}{For $m,p\ge3$ with $p$ odd, use the indicated order.}\\
$(m,p)\equiv(0,1),(0,3),(3,1)$ & Center zero, Section~\ref{sec:centered}\\
$m\equiv 2$ & Moving center \eqref{eq:choices}, $\MM$ if $m<p$, $\NN$ if $m>p$\\
$m,p$ odd, $m\equiv p$, $5\le m\le p$ & Moving center, type $\OO$ in \eqref{eq:choices}\\
$m=3$, $p\equiv3$ & Two coordinates, Sections~\ref{sec:three}--\ref{sec:roots}\\
\bottomrule
\end{tabular}
\end{table}

We divide the exterior product of the covector and its shift by the
centered variable. At reflection this quotient is even. The first
variation of its odd part yields a sum of squares with positive weights
at negative nodes. With center zero, a leading coefficient comparison
gives the vanishing needed to use this sum. In the other cases the
displacement adds a derivative of one target, multiplied by a free
real parameter. If simultaneous approximation were possible for
unbounded values of this parameter, we would obtain a limiting
relation at each node. Combining these relations with two vanishing
moments and one more coefficient at infinity gives a vanishing sum
of squares. In one case we also need an induction on derivatives
to reach a contradiction. For $m=3$, $p\equiv3\pmod4$, we use
a different perturbation of two reflected rows. Divisibility in
the reciprocal coordinate retains information about roots that
escape to infinity in the original coordinate.

\paragraph{Organization.}
Section~\ref{sec:plants} proves the positive assertion and reduces
all negative cases to the same determinant condition.
Sections~\ref{sec:two} and~\ref{sec:incidence} establish it by
descent and by a dimension count. Sections~\ref{sec:construction}--\ref{sec:quad}
reduce the dilation construction to two adjacent determinants.
Section~\ref{sec:adjacent} develops the exterior identity used for
center zero in Section~\ref{sec:centered} and for moving centers
in Sections~\ref{sec:displacement}--\ref{sec:moments}.
Sections~\ref{sec:three}--\ref{sec:roots} treat the last row of
Table~\ref{tab:cases}. Section~\ref{sec:completion} assembles
the cases. Appendix~\ref{sec:parameters} specifies
an open box of plants and a rational matrix for
Corollary~\ref{cor:grass} in every even-degree case.

\paragraph{Conventions and notation.}
We work over $\R$ unless another field is specified. Write
$\V_d=\R[t]_{\le d}$, using the indicated variable in place of
$t$ as needed, and $\V_d=0$ for $d<0$. Grade $d$ means degree
at most $d$. Reversal in this grade is $f(t)\mapsto t^d f(1/t)$,
even for a polynomial of smaller degree. We use Euclidean norms
on coefficient arrays except for the $\ell^1$ norm used in
height estimates (Section~\ref{sec:heights}).
Convergence in bounded grade means convergence of coefficients.
Rows in lists of shifts are indexed from zero.

\section{Polynomial determinants and gain matrices}\label{sec:plants}

We use the same compactification of the gain matrices for every
channel pair. It lets us pass from a polynomial exclusion to
an open set in the full plant space. In the other direction it
relates real pole assignment to a linear section of the Grassmannian.
The homeomorphism $\Sigma\mapsto(A\tp,C\tp,B\tp)$ preserves the
closed-loop spectrum on replacing $K$ by $K\tp$, so we can exchange
the channel counts.

\subsection{A determinant outside the gain chart}

For $X=\binom{H}{J}$ with $H$ square of size $m$, define
\begin{equation}\label{eq:extended}
 f_{\Sigma,X}(s)=\det\begin{pmatrix}sI_n-A&-BJ\\-C&H\end{pmatrix}.
\end{equation}
The coefficients are linear in the maximal minors of $X$, by
expansion in the last $m$ columns. The coefficient at degree $n$ is
$\det H$. When $H$ is
invertible the Schur complement gives
\begin{equation}\label{eq:gain}
       f_{\Sigma,X}(s)=\det H\,\det(sI_n-A-BJH^{-1}C).
\end{equation}
A block companion realization \cite[Lemma~2.2]{Lu} will be useful
also on the boundary $\det H=0$.
For an arbitrary matrix
\begin{equation}\label{eq:companion}
 W(s)=[D(s)\ {-P(s)}],\qquad
 D=s^p I_m+\sum_{i=0}^{p-1}D_i s^i,\qquad P=\sum_{i=0}^{p-1}P_i s^i,
\end{equation}
where $D_i\in\R^{m\times m}$ and $P_i\in\R^{m\times p}$,
take $A$ in $p$ block rows of size $m$, with first block column
$-D_{p-1},\ldots,-D_0$, identity superdiagonal and zeros elsewhere.
Take $B$ with blocks $P_{p-1},\ldots,P_0$ and $C=[I_m\ 0\ \cdots\ 0]$.
Then
\begin{equation}\label{eq:realize}
                 f_{\Sigma,X}(s)=\det(W(s)X)
\end{equation}
for all frames, including $\det H=0$. Indeed, for $H=I_m$ and $J=K$
successive elimination of the blocks $x_{j+1}=s x_j+
(D_{p-j}-P_{p-j}K)x_1$ leaves $(D-PK)x_1=0$. The pivots are
constant and the polynomials monic. Equations \eqref{eq:gain} and
\eqref{eq:realize} then agree for invertible $H$, hence everywhere
by polynomiality.

We allow Laurent polynomial rows and rows with finite nonzero
poles. Only the maximal minors need be polynomial after a common
rescaling. As in \cite[Proposition~2.4]{Lu}, we reverse the
polynomial matrix and then shift $A$. See \cite[Proposition~2.3]{Fer}
for a related M\"obius map.
For $(3,4)$, Hao \cite[\S\S3--4]{Hao}
also treats limits of gain graphs with $\det H=0$.

\begin{proposition}\label{prop:transfer}
Let $V(t)$ be an $m\times N$ matrix over $\R(t)$. Suppose that
for a fixed integer $k$,
\begin{equation}\label{eq:missing}
       t^k\det(V(t)X)\in\V_n\setminus\R t^n
                    \qquad\text{for every real frame }X .
\end{equation}
Then \eqref{eq:margin} holds on a nonempty open set for each $M>0$.
\end{proposition}

\begin{proof}
We first find polynomial rows of grade $p$ with the same scaled
minors up to one nonzero constant. Let $\mathcal R$ be the row
space of $V$ over $\R(t)$, of dimension $m$ by \eqref{eq:missing}.
The module $\mathcal R\cap\R[t]^{1\times N}$ has rank $m$ and
torsion-free quotient in $\R[t]^{1\times N}$. Over the principal
ideal domain $\R[t]$ the quotient is free. Thus a basis of the
module extends to a polynomial basis of the ambient module.
The matrix $V_0$ of these $m$ rows has relatively prime maximal
minors, by expansion of the determinant of the extended basis.
Since the rows span $\mathcal R$, the scaled minors of $V$ are
the corresponding minors of $V_0$ times one rational function.
This function is polynomial by coprimality and \eqref{eq:missing}
on coordinate frames.

We can arrange that the leading row vectors of $V_0$ are independent.
Given a dependence, reduce a row of largest participating degree
by multiples of the others, using powers of $t$ to match the degrees.
This preserves the minors and decreases the sum of row degrees.
At termination the sum is the degree of some minor, hence at most
$n$. Every nonzero polynomial row in $\mathcal R$ has degree at
least $p$. Otherwise its at most $p$ coefficient vectors have an
$m$-plane in their common kernel, contradicting \eqref{eq:missing}
on a frame of that plane. All row degrees are therefore $p$, the
sum is $n$, and the common polynomial factor is constant. The
basis extension also gives $\operatorname{rank}V_0(0)=m$.

Choose a real invertible $T$ with $V_0(0)T=[I_m\ 0]$. Apply
\eqref{eq:realize} to $s^p V_0(1/s)T$. For this plant
$f_{\Sigma,X}=s^n\det(V_0(1/s)TX)$ is nonconstant on every real
frame. On the compact set $X\tp X=I_m$, and uniformly on some
neighborhood of the plant, we therefore have
\[
  \sum_{j=1}^n\big|[s^j]f_{\Sigma,X}\big|\ge c_0>0,\qquad
  |f_{\Sigma,X}(0)|\le B_0 .
\]
Take $R>0$ with $B_0((1+1/R)^n-1)<c_0$. If all roots had modulus
greater than $R$, expansion of $f_{\Sigma,X}(0)\prod_j(1-s/s_j)$
over its roots $s_j$ would contradict the lower bound. Orthonormalizing
$\binom{I_m}{K}$ preserves the roots for every $K$. Thus every
closed loop has a pole of real part at least $-R$ throughout this
neighborhood. Translation by $A\mapsto A+(M+R+1)I_n$ gives
\eqref{eq:margin}.
\end{proof}

\subsection{Generic plants and the pure power}

We need the converse construction on a dense open set. We include
the choice of coordinates since density is taken in the entire
space $\Pl_{m,p}$.

\begin{lemma}\label{lem:generic}
On a dense open subset of $\Pl_{m,p}$, \eqref{eq:realize} holds
with a matrix \eqref{eq:companion} having no complex base point.
Its maximal minors have greatest common divisor one and maximum
degree $n$.
\end{lemma}

\begin{proof}
The stack of $C,CA,\ldots,CA^{p-1}$ is invertible on a dense open
set, since it is invertible for the block shift with first block
column zero in \eqref{eq:companion}. On this set solve
\[
        CA^p+\sum_{i=0}^{p-1}D_i CA^i=0 .
\]
Let $S_1=C$ and $S_{j+1}=S_j A+D_{p-j}C$ for $1\le j\le p$.
Then $S_{p+1}=0$ and the stack $S$ of $S_1,\ldots,S_p$ is
invertible by unit triangularity. The matrices $SAS^{-1},SB,CS^{-1}$
are those of \eqref{eq:companion}, with $P_i$ read from $SB$.
All the coefficients depend continuously on the plant. Conversely,
small changes in the lower coefficients of $W$ are realized by
small changes of the plant, keeping this basis $S$ fixed.

In the complex coefficient space of \eqref{eq:companion}, the
matrices with a complex base point form a Zariski closed set.
Indeed the incidence defined by $\det(WX)\equiv0$ is closed in the
product with the projective Grassmannian, so its projection is closed
\cite[Tag 01WC]{Stacks}. To give a point outside this set we use
the Wronskian of the annihilator, a variant of
\cite[proof of Proposition~2.5]{Lu} with a prescribed leading block.
Set
\begin{equation}\label{eq:osc}
        O(s)_{ij}=[z^j]\,z^i(s-z)^p,\qquad
                   0\le i<m,\quad 0\le j<N .
\end{equation}
The leading coefficient is $[I_m\ 0]$. Given a complex frame $X$,
let the rows of $L$ form a basis of its annihilator. Regard them
as polynomials $L_i(z)$ of grade $N-1$. Then
\[
       \det\binom{O(s)}{L}
           =\det\left(\frac{L_i^{(j)}(s)}{j!}\right)_{0\le i,j<p}.
\]
Indeed in powers of $z-s$ the first $p$ columns of $O$ are zero
and the last $m$ form a lower triangular matrix with diagonal
$(-1)^p$. The column permutation contributes the same sign
$(-1)^{mp}$ as this block. Choosing the $L_i$ with strictly
increasing degrees gives a nonzero leading coefficient on the
right by the Vandermonde determinant of the degrees.
Thus $\det(O(s)X)\not\equiv0$ on every complex frame. The proper
algebraic exceptional set has empty interior on real coefficients.
By the changes of $W$ allowed above, this proves density among
plants as well.

The minor $\det D$ is monic of degree $n$. A common nonconstant
factor would leave all minors in a space of dimension at most $n$.
Then $\det(WX)\equiv0$ would impose at most $n$ homogeneous linear
equations on the Pl\"ucker coordinates. Such equations have a common
complex solution on the Grassmannian, since $n$ general hyperplanes
have $d(m,p)>0$ distinct points of intersection with it
\cite[(2) and the discussion following Theorem~1.3]{RS} and the
complex Grassmannian is compact. We may pad a shorter list by zero
equations before approximation.
\end{proof}

For odd $d(m,p)$, any $n$ real homogeneous linear equations on the
Pl\"ucker coordinates have a real solution. A general real tuple
cuts the smooth complex Grassmannian transversely in $d(m,p)$
distinct points by \eqref{eq:degree}, so conjugation gives a real
plane. Such tuples are dense since the exceptional algebraic set is
proper. The real Grassmannian is compact, so the conclusion holds
for every tuple.
For $V$ in Corollary~\ref{cor:grass} and a target $T\ne0$ of grade $n$, apply
this to the coefficients of $F_X$ modulo the line $\R T$. These
are $n$ linear equations by Cauchy--Binet. In the absence of real
base points the resulting multiple of $T$ is nonzero. For plants
in Lemma~\ref{lem:generic} and monic targets of degree $n$, the
block $H$ is then invertible and \eqref{eq:gain} supplies the gain.

Conversely, in any nonempty open set disjoint from $S_{m,p}$ choose
a plant as in Lemma~\ref{lem:generic}. Then $V(t)=W(t-1)$ has no
complex base point and retains the degree and gcd conditions. A
multiple of $t^n$ on a real frame would be nonzero, hence would give
a gain assigning $(s+1)^n$, a contradiction. This proves
Corollary~\ref{cor:grass} once \eqref{eq:margin} is established.

\subsection{The parity test}

We include the arithmetic behind the list in
Theorem~\ref{thm:classification} \cite{Ber}, \cite[Proposition~1.5]{RS}.
By symmetry suppose $m\le p$. In
\[
    d(m,p)=\frac{(mp)!}{\prod_{0\le i<m,\ 0\le j<p}(i+j+1)}
\]
the denominator has at most $\lfloor mp/q\rfloor$ factors divisible
by any $q\ge2$. Indeed, writing $m=Aq+r$, $p=Bq+s$, $0\le r,s<q$,
their number is
\[
       ABq+As+Br+\max(0,r+s-q)
              \le ABq+As+Br+\lfloor rs/q\rfloor .
\]
For $p\ge m\ge3$ there is a power of two in $[m+p,mp]$. The largest
power at most $mp$ works since $mp/2\ge m+p-1$ except at $(3,3)$,
where we use $8$. At this power the inequality is strict by the
largest denominator factor $m+p-1$. Summing over powers of two
proves evenness.

For $m=2$ we have $d(2,p)=\binom{2p}{p}/(p+1)$. The exponent of
two in $j!$ is $\sum_{k\ge1}\lfloor j/2^k\rfloor=j-s_2(j)$,
where $s_2$ counts ones in binary. Thus the exponent in $d(2,p)$
is $s_2(p+1)-1$. Finally $d(1,p)=1$.

It remains to construct \eqref{eq:missing} for each even-degree
pair. We use $k=0$ unless the power of $t$ is indicated explicitly.

\section{Two outputs and descent through the squaring map}\label{sec:two}

For two outputs and $p+1$ not a power of two, we prove
\eqref{eq:missing} by descent as in \cite[Section~3]{Lu}.
The induction uses targets with strictly negative real roots.
For $u=x^2$ write
\[
 F(x)=F_{\rm e}(u)+x F_{\rm o}(u).
\]
If the second row of a two-row matrix takes $F$ to $F_{\rm o}(x^2)$
and the first row evaluates $F(x)$, every determinant is even.
A zero determinant for an independent pair $f,g$ says precisely that $f/g$ is
unchanged by $x\mapsto-x$. After cancelling the common factor, we
can descend to $u$. This step is related to the polynomial
factorization and doubling argument for phase retrieval in
\cite[\S\S4--5]{Kim}.

The common factor enters the determinant of a perturbed second row.
To retain it in the induction, we will allow an arbitrary tuple of
factors. For a linear operator $L$ on polynomials write
\[
       [f,g]_L=f\,Lg-g\,Lf.
\]

\begin{lemma}\label{lem:two}
Let $d\geq3$ be an integer that is not a power of two, and let
$T\in \V_{2d-2}$ have degree $2d-2$ with all roots strictly negative
and real. Fix an integer $\ell\geq1$. There is a linear map
$L:\V_d\to \V_{d-1}$ with $L1=0$ and
$\deg L(x^j)=j-1$ for $1\leq j\leq d$ such that
\begin{equation}\label{eq:tuple}
        \sum_{i=1}^{\ell}[h_i f,h_i g]_L\notin\R T
\end{equation}
for every $1\leq k\leq d$, every independent pair $f,g\in \V_k$,
and every nonzero tuple $(h_i)_{i=1}^{\ell}\in \V_{d-k}^{\,\ell}$.
\end{lemma}

\begin{proof}
We argue by induction on $d$. For odd $d$ we perturb by ordinary
differentiation. For even $d$ we use the assertion at $d/2$ with
twice as many factors.

\paragraph{The operator.}
The odd part $T_{\rm o}$ has degree $d-2$ and all its roots are real
and strictly negative. In fact, up to a constant multiple
$T(x)=\prod_{j=1}^{2d-2}(x+b_j)$ with $b_j>0$. For $t>0$ the sum
\[
              \sum_{j=1}^{2d-2}\arctan(t/b_j)
\]
increases strictly from $0$ to $(d-1)\pi$. Each of the $d-2$
intermediate multiples of $\pi$ gives a distinct zero $-t^2$ of
$T_{\rm o}$ since $\operatorname{Im} T(\ii t)=t T_{\rm o}(-t^2)$.
This accounts for the full degree bound, even for repeated roots of $T$.

Set $r=\lfloor d/2\rfloor$. If $d$ is odd, take $M=d/du$ on $\V_r$.
If $d$ is even, then $r$ is not a power of two and $d-2=2r-2$.
Use the inductive operator $M$ for $(r,T_{\rm o},2\ell)$. With a
parameter $\eps>0$ define
\begin{equation}\label{eq:operator}
       L_\eps F=F_{\rm o}(u)
          +\eps\bigl(x(MF_{\rm e})(u)+(MF_{\rm o})(u)\bigr).
\end{equation}
The first term gives the leading coefficient for every odd monomial,
and the term with $xM$ does so for every positive even monomial.

\paragraph{The limiting even part.}
Suppose \eqref{eq:tuple} fails along a sequence $\eps\downarrow0$.
We can fix $k$ along a subsequence. Replacing $f,g$ by an orthonormal
basis of their span multiplies the sum by a nonzero scalar. We can
also normalize the tuple to have norm one. Passing to limits, we
obtain an independent pair $f,g$ and a nonzero tuple $(h_i)$.
We use these symbols for the limits only.

For arbitrary arguments the sum at $\eps=0$ is even, so the limit
must be zero since $T_{\rm o}\ne0$. By multiplication of the even
and odd parts, this limit is
\begin{equation}\label{eq:fact}
 \left(\sum_i h_i(x)h_i(-x)\right)
 ( f_{\rm e}(u)g_{\rm o}(u)-g_{\rm e}(u)f_{\rm o}(u)).
\end{equation}
The first factor is nonzero. If $v$ is the least order at zero of a
nonzero $h_i$, its coefficient at $x^{2v}$ is $(-1)^v$ times a
nonzero sum of squares. Hence $f(x)g(-x)=g(x)f(-x)$. Let $a$ be
a real greatest common divisor of $f,g$. The coprime quotients divide
their respective reflections and therefore each has a definite parity.
They have the same parity by the identity, and cannot both be odd.
Consequently
\[
       f=a F(u),\qquad g=a G(u)
\]
with $F,G$ independent. Put $s=\max(\deg F,\deg G)$. Then $s\geq1$
and $\deg(h_i a)\leq d-2s$. In particular, writing
\[
       h_i(x)a(x)=B_i(u)+x C_i(u)
\]
gives $B_i,C_i\in \V_{r-s}$, with at least one nonzero.

\paragraph{The odd part after division by $\eps$.}
For every element of the sequence the odd coefficient polynomial of
the sum divided by $\eps$ belongs to $\R T_{\rm o}$. By
\eqref{eq:operator} the term independent of $\eps$ contributes
nothing to this odd part for \emph{any} arguments. The quotient is
thus continuous in the input coefficients down to $\eps=0$.
At the limit the even and odd coefficient polynomials of $h_i f$
are $B_i F$ and $C_i F$, respectively, and likewise for $g$.
Multiplying out gives
\begin{equation}\label{eq:twice}
  \sum_i\bigl([B_i F,B_i G]_M+[C_i F,C_i G]_M\bigr)
           \in\R T_{\rm o}.
\end{equation}
For even $d$ this contradicts the inductive assertion. For odd $d$ the
left hand side is
\[
     \left(\sum_i(B_i^2+C_i^2)\right)(F G'-G F').
\]
It is nonzero, since $F/G$ is nonconstant in characteristic zero.
Its degree is at most $2(r-s)+2s-2=d-3$, whereas
$\deg T_{\rm o}=d-2$. This also contradicts \eqref{eq:twice}.
Thus every sufficiently small $\eps>0$ works.
\end{proof}

We now realize the alternating determinant as a matrix of the required
row degrees.

\begin{proposition}\label{prop:two}
If $p+1$ is not a power of two, there is a real $2\times(p+2)$
polynomial matrix of grade $p$ satisfying \eqref{eq:missing}.
\end{proposition}

\begin{proof}
Take $d=p+1$, $T=(1+x)^{2d-2}$, $\ell=1$, $k=d$ and $h_1=1$ in
Lemma~\ref{lem:two}. The rows $F\mapsto F(x)$ and $F\mapsto LF(x)$
on the monomial basis of $\V_d$ give the determinant $[f,g]_L$.
If $c$ is the leading coefficient of $L(x^d)$, subtract $x/c$ times
the second row from the first. The coefficient of $x^d$ vanishes and
both rows have degree at most $d-1=p$. The determinant is unchanged.
Substitution $x=t-1$ gives \eqref{eq:missing}.
\end{proof}

For example, when $p=2$ the two rows after subtraction are
\[
        \begin{pmatrix}
        1&0&(1-\eps)x^2&-\eps x\\
        0&1&\eps x&x^2+\eps
        \end{pmatrix},\qquad 0<\eps<1.
\]
The coefficient of $x^3$ vanishes in every minor, excluding nonzero
multiples of $(1+x)^4$. To check zero, write $z_{ij}$ for the
minors of $X$, indexing its rows from zero. An identically zero
determinant would give
\[
 z_{23}=0,\qquad z_{02}=-z_{13},\qquad
 z_{03}=(1-\eps)z_{12},\qquad z_{01}=-\eps z_{03}.
\]
The Pl\"ucker relation becomes $z_{13}^2+(1-\eps)z_{12}^2=0$.
Thus all minors would vanish, impossible for a real frame.

\section{Realification for arbitrary even channel counts}\label{sec:incidence}

When both counts are even we identify the ambient real space and the
range of our matrix with complex spaces. We prove \eqref{eq:missing}
for almost all complex polynomial matrices viewed in these real coordinates.
We use the extension in \cite[Section~4]{Lu} of Ferudun's
realification argument \cite[\S\S4--5]{Fer}. The issue is to
allow every possible dimension of the complex subspace contained
in a real test plane.

Let $a,b\geq1$ and $d=2b$. For a complex polynomial matrix
$Z=Z_1+\ii Z_2$ with $Z_1,Z_2$ real, write
\[
        Z_{\R}=\begin{pmatrix}Z_1&-Z_2\\ Z_2&Z_1\end{pmatrix}.
\]
This is a construction on coefficients. We regard the variable as
real under conjugation, so the conjugate polynomial has conjugate
coefficients.

\begin{proposition}\label{thm:realify}
Outside a semialgebraic subset of smaller real dimension in the space
of complex $a\times(a+b)$ polynomial matrices $Z$ of degree at most $d$,
the real matrix $Z_\R$ satisfies \eqref{eq:missing} for
$(m,p)=(2a,2b)$.
\end{proposition}

\subsection{Determinants of sections on the projective line}

We count conditions on square matrices whose rows may have unequal
degrees. Homogenization in these degrees records zeros at infinity.
We use $\sheaf(e)$ for the line bundle on $\PP^1$ whose sections for
$e\geq0$ are binary forms of degree $e$. Write $x_+=\max(x,0)$.
The dimensions of its cohomology groups are
\[
 h^0(\sheaf(e))=(e+1)_+,\qquad h^1(\sheaf(e))=(-e-1)_+ .
\]
These formulas follow on the two affine charts by counting monomials,
with the Laurent monomials of exponents strictly between $e$ and $0$
representing the first cohomology.

We recall briefly the splitting argument used in the count. For a
vector bundle $E$ on $\PP^1$ choose the largest $k$ with a nonzero
map $\sheaf(k)\to E$. Such integers exist and are bounded above by clearing
the poles of a rational section of $E$ and of a rational basis of
$E^*$, respectively. A zero of the chosen map would give, by removing
its zero divisor, a subline of larger degree. The quotient is therefore
a bundle. By induction it is a sum of $\sheaf(l_j)$. After twisting by
$-k-1$ every section of the quotient lifts since $H^1(\sheaf(-1))=0$.
Maximality of $k$ gives $l_j\leq k$, so the inclusions of all summands
lift by $H^1(\sheaf(k-l_j))=0$, proving the splitting. We use here the
description of line bundles by degree on $\PP^1$, which follows by
moving any divisor to infinity using rational functions.

For a vector bundle on this curve the saturation of a subsheaf is the subbundle
with the same generic fibre and torsion-free quotient. Locally it is
the intersection of the generic fibre with the free module of the
ambient bundle. A bundle spanned by sections at a generic point has
nonnegative summand degrees, since every map $\sheaf\to\sheaf(l)$ is zero
for $l<0$.

The next count treats the nonzero and zero polynomials separately.
Dimensions in this subsection are complex dimensions. The same lower
bounds on codimension hold over the reals for split bundles, by passing
to the real loci of sets defined over $\R$.

\begin{lemma}\label{lem:sections}
Let $E=\bigoplus_{i=1}^r\sheaf(e_i)$ with $r\geq1$, $e_i\geq0$ and
$e=\sum_i e_i$. Put $e_*=\min_i e_i$. In $H^0(E)^r$ consider the
determinant of the $r$ sections as a section of $\sheaf(e)$.
\begin{enumerate}
\item The locus of nonzero determinants with all zeros at a specified
point has codimension at least $e$.
\item The locus of identically zero determinants has codimension at least
\[
            e+1-\sum_i(e_i-e_*-1)_+ .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(1)}
The image of $\sheaf^r\to E$ is a copy of $\sheaf^r$ with quotient of
length $e$ supported at the specified point. By a composition series
of this quotient, the image occurs at the end of a chain of $e$
successive kernels of nonzero maps to the residue field of that point.
Each kernel is locally free, and each choice amounts to a hyperplane
in a fibre of dimension $r$. This gives at most $e(r-1)$ parameters.
An ordered basis of the final trivial bundle costs $r^2$ more.
Subtracting from $r(e+r)$ proves the bound.

\noindent\textbf{(2)}
It suffices to count matrices of rank $r-1$ over the rational function
field. Indeed at a smaller rank one can choose a column redundant at
the generic point and add to it a small scalar multiple of a section
outside the generic span. Such a section exists by global generation.
Iterating gives the lower ranks in the closure.

Let $F$ be the saturation of the image at rank $r-1$. It has
nonnegative summand degrees. The quotient is a line bundle $\sheaf(h)$
with $e_*\leq h\leq e$, and the map on sections to $H^0(\sheaf(h))$
is surjective since $H^1(F)=0$. Thus a fixed quotient imposes
$r(h+1)$ independent conditions. The quotient map up to scalar costs
at most $\sum_i(h-e_i+1)_+-1$ parameters. Subtracting gives
\[
 r(h+1)-\sum_i(h-e_i+1)_++1
       =e+1-\sum_i(e_i-h-1)_+ .
\]
The asserted estimate follows from $h\geq e_*$.
\end{proof}

\subsection{Counting the intermediate complex subspaces}

We apply Lemma~\ref{lem:sections} after separating the complex part
of a real plane. The quotient by its image can have summands of widely
different degrees. We count the cost of that splitting before estimating
the residual determinant.

\begin{proof}[Proof of Proposition~\ref{thm:realify}]
We use the usual dimension rules for algebraic and semialgebraic sets.
In particular a family over a base of dimension $d_0$ with fibres of
dimension at most $d_1$ has dimension at most $d_0+d_1$. If every
nonempty fibre has dimension at least $d_2$, the image has dimension
at most the dimension of the family minus $d_2$. All maps of split
bundles below are given by homogeneous polynomial matrices. The degree
ranges are finite, so conditions on their ranks, determinants and
factorizations give constructible or semialgebraic sets by elimination.

We divide the incidence calculation into four steps.

\paragraph{Step 1. Complex planes.}
For each complex $a$-plane the restriction of $Z$ consists of $a$
arbitrary sections of $\sheaf(d)^a$. By Lemma~\ref{lem:sections}, the
complex codimension for the determinant to belong to $\C t^{ad}$,
including zero, is at least $ad=2ab$. The complex Grassmannian of these
planes has dimension $ab$. Thus outside a lower-dimensional set, no
such plane exists. On the same complement, the generic rank of $Z$
on every complex $j$-plane with $j\leq a$ is $j$, by extension to
an $a$-plane.

Fix a real $2a$-plane $X\subset\C^{a+b}$ and set
\[
 U=X\cap \ii X,\qquad j=\dim_\C U,\qquad q=a-j .
\]
When $q=0$ the real determinant is, up to a constant, the product of
the complex determinant and its coefficient conjugate. By Step~1 the product
cannot belong to the target line in that case. Suppose $q>0$. Choose a
complex basis of $U$ and $2q$ vectors in $X$ inducing a real basis
modulo $U$. The combined list is complex independent. Indeed the image
of $X$ in the quotient by $U$ has zero intersection with its multiple
by $\ii$. In these directions the matrix $Z$ gives $j$ arbitrary complex
columns $A$ and $2q$ further arbitrary complex columns $T$ in $\sheaf(d)^a$.

\paragraph{Step 2. The cost of the splitting.}
Let $S$ be the saturation of the image of $A$ and $\tau=\deg S$.
In the sequence
\[
 0\longrightarrow S\longrightarrow \sheaf(d)^a
    \longrightarrow Q\longrightarrow0
\]
write $Q=\bigoplus_{i=1}^q\sheaf(f_i)$. The bundle $S$ has nonnegative
summand degrees, and $Q(-d)$ is generated by sections. Thus
\[
 0\leq \tau\leq jd,\qquad f_i\geq d,\qquad \sum_i f_i=ad-\tau .
\]
For this splitting type put
\[
                H=\sum_{i,k=1}^q(f_i-f_k-1)_+ .
\]
The dimension of $\Aut Q$ is $q^2+H$, by summing
$(f_i-f_k+1)_+$ over the ordered pairs. Surjective maps onto $Q$
with a given kernel differ by such automorphisms. Hence the possible
kernels cost at most $a(q+jd-\tau)-(q^2+H)$ complex parameters.
In a fixed kernel the $j$ sections cost $j(j+\tau)$ parameters.
The complex codimension in $A$ is therefore at least
\begin{equation}\label{eq:splitting}
     aj(d+1)-a(q+jd-\tau)+q^2+H-j(j+\tau)=q\tau+H.
\end{equation}
This count also holds at $j=0$ with $S=0$.

\paragraph{Step 3. The residual determinant.}
Since $H^1(S)=0$, projection of the columns $T$ gives arbitrary
sections of $Q$. Over the reals this means $2q$ free real sections
of a split bundle whose degrees are the $f_i$ each repeated twice.
Indeed a complex splitting and its inverse give real polynomial maps
on the two lists of real and imaginary coefficients.

Use the real basis of $U$ consisting of its complex basis vectors and
their multiples by $\ii$. By taking determinants in the exact sequence
of Step~2 the real determinant on $X$ is, up to a nonzero constant,
\[
             \det_S(A)\,\overline{\det_S(A)}
                  \det_{Q_\R}(T\bmod S).
\]
One can also see the factorization in a local frame adapted to $S$,
where the matrix is block triangular. After homogenization the three
factors are forms of degrees $\tau$, $\tau$ and $e=2(ad-\tau)$, respectively.
The first two are nonzero by Step~1.

For a nonzero multiple of $t^{2ad}$ the last determinant must have
all zeros at zero. For an identically zero product the last determinant
must vanish identically. Lemma~\ref{lem:sections} gives respective real
codimensions at least $e$ and $e+1-2H$, since
$\sum_i(f_i-\min_k f_k-1)_+\leq H$. Adding twice
\eqref{eq:splitting} gives the respective lower bounds
\[
         2ad+2(q-1)\tau+2H,\qquad 2ad+2(q-1)\tau+1 .
\]
In particular each fixed real plane costs at least $2ad$ real
conditions.

\paragraph{Step 4. Projection to the matrices.}
The real Grassmannian has dimension $4ab=2ad$. Thus the incidence of
pairs $(Z,X)$ with $q>0$ and determinant in the target line has
dimension at most that of the real parameter space of $Z$.
For fixed $Z$, the determinant condition is unchanged by
$X\mapsto e^{\ii\theta}X$, because $Z$ is complex linear and scalar
rotation on its target has real determinant one. The orbit has
dimension one since $X$ is not complex. Every nonempty fibre over $Z$
therefore has dimension at least one. Its image in the parameter space
has strictly smaller dimension. Including the exceptions from Step~1
proves the proposition.
\end{proof}

\section{Two lists of finite differences}\label{sec:construction}

We turn to $m,p\ge3$ with at least one count odd. Our aim is to
deduce two simultaneous limits of determinants from a failure of
\eqref{eq:missing}. We may take $p$ odd and write
\begin{equation}\label{eq:dimensions}
 m=2a+e\ge3,\qquad p=2b+1\ge3,\qquad e\in\{0,1\},\qquad
 mp=2L+e .
\end{equation}
Here $a,b\ge1$, and $a\ge2$ if $e=0$. Put $D=a+b$. Since
$\dim(\V_D\oplus\V_{D-1+e})=N$, a frame in the monomial bases
consists of two polynomial rows $F,G$ of length $m$ whose paired
columns are independent over $\R$.

We develop this reduction for all of \eqref{eq:dimensions},
extending the dilation about zero in \cite{Luhigh} to an arbitrary
nearby center. We will exclude the resulting simultaneous limits
in the three dilation cases of Table~\ref{tab:cases}.

\subsection{The determinant on the double cover}

The relation $u=t-t^{-1}$ will allow us to compare two evaluations
of a determinant over $\field$. We use an affine dilation in $u$
with real center $c$ and multiplier $\theta<0$, $\theta\ne-1$.
Set
\[
 v=u-c,\qquad \phi(u)=c+\theta v,\qquad
           \Delta F=\frac{F(\phi(u))-F(u)}{v}.
\]
On $v^j$, $\Delta$ acts by $(\theta^j-1)v^{j-1}$ for $j>0$ and
annihilates constants. The coefficients outside the differences in
the construction depend on $u$ itself.

\begin{construction}\label{con:main}
For $\eps>0$ put $\mathsf A_i=\eps^i\Delta^i F$,
$\mathsf B_i=\eps^i\Delta^i G$,
$i\ge0$. With $u=t-t^{-1}$ define
\begin{equation}\label{eq:response}
 \resp(F,G)=t^{L-a}
 \det_{0\le i<m}\left(\mathsf A_i+(-1)^i
       \left(t \mathsf B_{m-1-i}+u\sum_{j=1}^{\lfloor i/2\rfloor}
                                      \mathsf B_{m-1-i+2j}\right)\right).
\end{equation}
The displayed rows in order define linear maps on the paired columns.
Their values on the ambient basis form the $m$ by $N$ Laurent matrix
$V$ in \eqref{eq:missing}, with $k=L-a$.
\end{construction}

For $m=4$ the rows are
\[
 \mathsf A_0+t\mathsf B_3,\quad \mathsf A_1-t\mathsf B_2,\quad
 \mathsf A_2+t\mathsf B_1+u\mathsf B_3,\quad
 \mathsf A_3-t\mathsf B_0-u\mathsf B_2 .
\]
The even increments in the $\mathsf B$ indices give the odd subdiagonals
in the factorization of Lemma~\ref{lem:cofactor}.

In the minor calculations $k$ counts rows from the first list.
Call a choice of $m$ rows a \emph{prefix} if it uses the initial
segments of lengths $k,m-k$, respectively.
Write $\eta$ for the sum of the indices chosen less
$\binom{k}{2}+\binom{m-k}{2}$. We shall use minors on the full lists,
including indices beyond those in \eqref{eq:response}.

\begin{lemma}\label{lem:grades}
For any $m$ rows from the two full lists, with $k=a+x$ from
the first, the corresponding minor has grade in $u$ at most
\begin{equation}\label{eq:grade}
                     L+(1+e)x-2x^2-\eta .
\end{equation}
In particular $\resp(F,G)\in\V_{mp}$ in the variable $t$. Only the
prefix $k=a$ without corrections can contribute at $t^{mp}$.
\end{lemma}

\begin{proof}
The exponents of $v$ chosen from the coefficients of each original
row must be distinct by alternation. Their total is at most
\[
       kD+(m-k)(D-1+e)-\binom{k}{2}-\binom{m-k}{2}.
\]
Subtracting the sum of the difference orders gives \eqref{eq:grade}.
A term with $r$ corrections in \eqref{eq:response} has $\eta\ge2r$,
since the second-list indices were distinct before the increments. The
multiplier, up to sign, is $t^{L+e-x-r}u^r$. By \eqref{eq:grade}
all its Laurent exponents after multiplication by the minor lie in
\[
           [(2x-e)(x-1),\ mp-x(2x-e)-2r].
\]
The left endpoint is nonnegative for integral $x$. The upper bound
at $mp$ requires $x=r=\eta=0$.
\end{proof}

\subsection{The two polynomial lines}

In the rest of Sections~\ref{sec:construction}--\ref{sec:quad}
we indicate a shift of the argument by a subscript, as in
$F_j=F(\phi^j(u))=F(c+\theta^j v)$. For $k+l=m$ let
\begin{equation}\label{eq:prefix}
 D_{k,l}=v^{-\binom{k}{2}-\binom{l}{2}}
      \det(F_0,\ldots,F_{k-1},G_0,\ldots,G_{l-1}).
\end{equation}
This is a polynomial by distinctness of the coefficient indices.
The corresponding prefix minor in the difference lists equals
$\eps^{\binom{k}{2}+\binom{l}{2}}
 \theta^{-\binom{k}{3}-\binom{l}{3}} D_{k,l}$.
Indeed $v^j\Delta^j F$ is a constant combination of $F_0,\ldots,F_j$
with coefficient $\theta^{-\binom j2}$ on $F_j$, by induction.

Define
\begin{equation}\label{eq:recurrence}
        P_{-1}=0,\qquad P_0=1,\qquad P_{j+1}=uP_j+P_{j-1}.
\end{equation}
Then $t^j=P_j+t^{-1}P_{j-1}$ for $j\ge0$. The two functions $1,t$
are independent over $\field$ since $u^2+4$ is not a square.

We use the following necessary condition for failure of
\eqref{eq:missing}. The two scalar factors may vary independently,
but both determinants must come from the same frame.

\begin{proposition}\label{prop:reduction}
For $(\theta,c)$ sufficiently close to $(-1,0)$ with $\theta\ne-1$,
fix these parameters. Suppose that for a sequence $\eps\downarrow0$
there are real frames with $\resp(F,G)\in\R t^{mp}$, allowing the
zero polynomial. Put $f=a$, $g=a+e-1$. On a subsequence there are
nonzero real scalars $\alpha,\beta$, depending on the frame, with
\begin{equation}\label{eq:adj}
        \alpha^{-1}D_{f+1,g}\longrightarrow P_{L-1}(u),\qquad
        \beta^{-1}D_{f,g+1}\longrightarrow P_L(u).
\end{equation}
\end{proposition}

To prove the proposition we retain all the minors on the two lists
at one common scale, since minors outside \eqref{eq:adj} may have
comparable size.

\section{The limiting plane and its cofactor}\label{sec:graphs}

We start with the sequence at fixed $(\theta,c)$ in
Proposition~\ref{prop:reduction}. A shift on the two lists restricts
the form of the limiting plane. We use this restriction to compare
the two branches of $t^2-ut-1=0$.

\subsection{The limit of all the minors}

Stack the two lists of difference rows through index $N-1$,
including zero rows. Their $m$ columns are independent over $\field$.
Indeed on each polynomial summand of the ambient space the matrix of
differences has a triangular square submatrix with nonzero diagonal
$\eps^i\prod_{j=1}^i(\theta^j-1)$. Divide the exterior product of
the columns by its coefficient norm. By \eqref{eq:grade}, along a
subsequence we get a nonzero polynomial limit $\omega$. It represents
an $m$-plane $\mathcal E$ over $\field$. For instance, at a nonzero
limiting minor one obtains a frame with an identity submatrix by
ratios of minors.

Let $S$ send a column in either list to the column with entries
$(Sx)_j=x_{j+1}$, with a final zero. Before taking the limit, each
stacked column satisfies
\[
             (S+\eps I/v)x(u)=(\eps/v)x(\phi(u)).
\]
Consequently
\begin{equation}\label{eq:plane}
                        S\mathcal E(u)\subset\mathcal E(\phi(u)).
\end{equation}
Indeed the planes converge at every real $u\ne c$ where the chosen
limiting minor and its dilate are nonzero. For each vector of the
limiting plane at $u$, take convergent representatives in the
varying planes. The operator $S+\eps I/v$ maps these representatives
to the planes at $\phi(u)$ and tends to $S$. This gives the
inclusion at such $u$, hence the rational identity.

In a single list, a subspace satisfying \eqref{eq:plane} is spanned
by an initial segment of coordinate vectors. Given a vector with
largest possible last nonzero index $j$, iteration of $S$ followed
by substitution of $\phi^{-1}(u)$ gives $j+1$ vectors in the subspace
with distinct last indices. This applies both to the projections
of $\mathcal E$ and to its intersections with the two lists.

Let $i,k$ be the dimensions of the two intersections and $r=m-i-k$.
The projection lengths are $i+r,k+r$. After removing the two pure
initial segments, order the remaining coordinates as follows.
\[
 \begin{array}{c|cccc}
    \text{first list}&i&i+1&\cdots&i+r-1\\
    \text{second list}&m-1-i&m-2-i&\cdots&k
 \end{array}
\]
Both projections of the quotient are isomorphisms. Write the first
coordinates as $(-1)^i M$ times the second, with $M$ invertible of
size $r$ (the matrix is empty if $r=0$). Let $S_r$ act on length $r$ as $S$ does on one list,
$T_r=S_r\tp$ and $D_r=\diag((-1)^j)_{0\le j<r}$. Equation
\eqref{eq:plane} in the quotient gives, with $M_1=M\circ\phi$,
\begin{equation}\label{eq:hankel}
 S_r M=M_1 T_r,\qquad
 M_{xy}=b_{x+y}(\phi^x(u)),\qquad b_j=0\quad(j\ge r).
\end{equation}
The entry formula follows from the first row by the shift equation.
For $r>0$ we have $b_{r-1}\ne0$ by invertibility.

The prefix with $i$ first-list and $m-i$ second-list entries
has a nonzero coordinate $w$ in $\omega$. For a minor of $M$ on
row and column sets $I,J$ of size $j$, \eqref{eq:grade} gives
\begin{equation}\label{eq:minor}
 \begin{gathered}
   w\det M_{I,J}\in\V_{L+(1+e)x-2x^2-\eta},\qquad x=i+j-a,\\
   \eta=\sum_{s\in I}s+\sum_{s\in J}s-j(j-1).
 \end{gathered}
\end{equation}
Indeed this is a signed coordinate of $\omega$ obtained by adding
first-list positions $i+s$ for $s\in I$ and removing second-list
positions $m-1-i-s$ for $s\in J$.

\subsection{Comparison on the two branches}

The response \eqref{eq:response} is linear on exterior products,
so its value on $\omega$ belongs to $\R t^{mp}$. Expansion on
the pure initial segments yields
\begin{equation}\label{eq:graph}
 \begin{split}
       w d(t)&=\xi t^{N_0},\qquad N_0=L+a+e-k,\quad \xi\in\R,\\
       d(t)&=\det(tI_r+H),\qquad
       H=D_r M+u(T_r^2+T_r^4+\cdots).
 \end{split}
\end{equation}
All shift sums stop before the size of the matrix. We use the
value one for the determinant of the empty matrix. In this
expansion the first $i$ pure columns select the first $i$ rows.
The last $k$ rows on the remaining pure columns are triangular in
reverse order with diagonal $\pm t$, and the earlier rows are
zero on these columns. In the middle block, an increment $2j$
acts by $T_r^{2j}$. Multiplying the rows by their alternating signs
gives $tI_r+H$. Removing $t^{L-a+k}$ gives $N_0$, with constant
signs absorbed into $\xi$.

Suppose $r\ge2$ and put $d_*=r-1$. Write $[\,\cdot\,]_{\widehat 0}$
for deletion of row and column zero. In the basis $1,t$ over
$\field$ write
\begin{equation}\label{eq:cof}
  Z(t)=\det[tI_r+H]_{\widehat 0},\qquad
  d=d_0+td_1,\qquad Z=z_0+tz_1,\qquad R=z_0d_1-z_1d_0 .
\end{equation}
The entry $b_0$ occurs in $d$ with coefficient $Z$, so $R$ is
independent of $b_0$. Put $J_j=T_j+T_j^3+\cdots$ for $j\ge1$
and take $J_0$ to be empty. Define
\begin{equation}\label{eq:short}
 \begin{split}
 A&=D_{d_*}\bigl(b_{x+y+1}(\phi^x(u))\bigr)_{0\le x,y<d_*}
                                                    +uJ_{d_*},\\
 A^\sharp&=A_1-(u+\phi(u))J_{d_*}.
 \end{split}
\end{equation}
At $(\theta,c)=(-1,0)$ the correction in $A^\sharp$ vanishes.

\begin{lemma}\label{lem:cofactor}
For the quantities in \eqref{eq:graph}--\eqref{eq:short},
\[
 R=\det[H^2+uH-I_r]_{\widehat 0}
                   =(-1)^{d_*}\det(I_{d_*}+A^\sharp A).
\]
\end{lemma}

\begin{proof}
Let $t'=u-t=-1/t$. Take entry $00$ of
\[
 \frac{(H+tI_r)^{-1}-(H+t'I_r)^{-1}}{t'-t}
                         =(H^2+uH-I_r)^{-1}
\]
and multiply by $d(t)d(t')$. The numerator on the left after
clearing denominators is $Z(t)d(t')-Z(t')d(t)=(t'-t)R$.
The determinant identity extends by polynomiality to singular
matrices. To compute $[H(H+uI_r)]_{\widehat 0}$, omit the last
column of the first factor and the last row of the second, since
$H_{x,r-1}=0$ for $x>0$. The two square factors with entries
$H_{x+1,y}$ and $(H+uI_r)_{x,y+1}$ are $-A^\sharp$ and $A$
respectively, by \eqref{eq:hankel} and \eqref{eq:short}.
\end{proof}

The entries of $A$ might diverge as $(\theta,c)\to(-1,0)$. Denoting
the exterior product of all columns by $\bigwedge$, we use instead
\begin{equation}\label{eq:omega}
      \Omega=w\bigwedge\binom{I_{d_*}}{A},\qquad
      B=(-1)^{d_*}w w_1 R
       =w w_1\det\begin{pmatrix}I_{d_*}&-A^\sharp\\A&I_{d_*}\end{pmatrix}.
\end{equation}
Before addition of $uJ_{d_*}$, the minors defining $\Omega$ are
signed minors of $M$ times $w$, so they are polynomial of bounded
grade by \eqref{eq:minor}. The addition acts by a polynomial change
of coordinates. For $w_1\bigwedge\binom{I_{d_*}}{A^\sharp}$ we
apply the dilation to $\Omega$ and then subtract
$(u+\phi(u))J_{d_*}x$ from the second coordinate group on $(x,y)$.
Hence $B$ is polynomial of bounded grade, bilinear in the two
exterior products.

\section{Nonvanishing at the limiting reflection}\label{sec:reflection}

On the imaginary axis the two exterior products in \eqref{eq:omega}
become conjugate in the limit. This gives a sign for the limiting
determinant. To prove that it is nonzero as a polynomial we first
study the shift equation with reflection in place of dilation.

\subsection{A rational obstruction}

For a rational function or matrix $C$ put $C^*(u)=C(-u)$, entrywise.
For real rational entries this is complex conjugation at imaginary
arguments where the entries are defined. There is no transposition. We allow a
vanishing last antidiagonal in the following calculation.

\begin{lemma}\label{lem:shift}
Let $s\ge0$ and let $a_j\in\field$ for $0\le j<s$, extended by
zero for $j\ge s$. For
\[
            A_{ij}=(-1)^i a_{i+j}((-1)^i u)+u(J_s)_{ij}
                       \qquad(0\le i,j<s)
\]
one has $\det(I_s+A^* A)\ne0$ over $\field$.
\end{lemma}

\begin{proof}
We induct from the empty matrix. Consider the equations
\begin{equation}\label{eq:xy}
                         Ax=y,\qquad A^*y=-x .
\end{equation}
The submatrix on deleting row and column zero has the same form
with coefficients $-a_{j+2}^*$. By induction, given $x_0,y_0$,
there is a unique solution of the equations with their first
components omitted.

If a nonzero solution of \eqref{eq:xy} exists, then
$(y^*,-x^*)$ is also a solution. The pair $(x_0,y_0)$ is nonzero
by uniqueness for the reduced equations. Thus
$x_0 x_0^*+y_0 y_0^*\ne0$ by evaluation on the imaginary axis,
so the two initial pairs are independent over $\field$.
Consequently every solution of the reduced equations satisfies
\eqref{eq:xy}. Choose the one with $x_0=1$, $y_0=0$.

Extend the formula for $A$ to indices $i,j\ge0$ with the same
strictly lower triangular odd subdiagonals. Beyond row $s-1$
only this lower triangular part remains, so \eqref{eq:xy} extends
the two sequences uniquely. All rows have finite support. For
the upper and lower shifts $S,T$ on sequences,
\begin{equation}\label{eq:infinite}
                      ST=I,\qquad SA+A^*T=uI .
\end{equation}
The terms with $a_j$ cancel, and
$S(T+T^3+\cdots)-(T+T^3+\cdots)T=I$.

Set $x'=Sy-ux$, $y'=Tx$. By \eqref{eq:infinite}, since $TSy=y$,
\[
 A^*y'=-SAx+ux=-x',\qquad
 SAx'=-A^*TSy+uSy-uSAx=x=Sy'.
\]
On the first $s$ coordinates this pair satisfies the reduced
equations, hence both full equations. Since $y'_0=0$, it is a
multiple of $(x,y)$. The proportionality extends to all indices
by uniqueness. With factor $z\in\field$ this gives $Tx=zy$,
$Sy=(z+u)x$, whence $1=z(z+u)$. This contradicts nonsquareness
of $u^2+4$ in $\field$.
\end{proof}

\subsection{Limits of the two planes}

For any square complex matrix $C$ one has
\begin{equation}\label{eq:nullity}
        \det(I+\overline C C)\ge0,\qquad
          \dim_{\C}\ker(I+\overline C C)\ \text{even}.
\end{equation}
Indeed $\overline C C$ and $C\overline C$ have the same characteristic
polynomial, so the nonreal eigenvalues occur in conjugate pairs.
On the generalized eigenspace of a negative eigenvalue the
conjugate-linear map $x\mapsto\overline{Cx}$ preserves that space
and squares to $\overline C C$. The determinant of this square is
an absolute square, so the dimension is even. The argument also
applies to the eigenspace itself.

Consider data from \eqref{eq:graph} for $(\theta,c)\to(-1,0)$,
with $i,k,r$ fixed and $r\ge2$. Rescale $w,\xi$ by the same real
factor so that $\norm{\Omega}=1$. By the bounded grades we may take
a subsequence on which $\Omega$ converges to a nonzero polynomial
exterior product.

\begin{lemma}\label{lem:strict}
In this normalization $B$ converges to a polynomial $B_\infty$
which is nonnegative on the imaginary axis and is not identically
zero.
\end{lemma}

\begin{proof}
By \eqref{eq:omega} the limit is the determinant obtained by
adjoining to the limiting exterior product its reflection rotated
by $(x,y)\mapsto(-y,x)$. At imaginary arguments where the plane
is a graph of $C$, the value is $\det(I+\overline C C)$ times the
squared modulus of the pivot. The sign extends to all planes by
density of graphs, and the determinant vanishes at a zero of the
exterior product.

Let $\mathcal F$ be the limiting plane over $\field$ in coordinates
$(x,y)$ and put $z=D_{d_*}(y-uJ_{d_*}x)$. Before the limit the
planes in coordinates $(x,z)$ are the graphs with matrix entries
$b_{i+j+1}(\phi^i(u))$. Thus $(x,z)\mapsto(T_{d_*}x,S_{d_*}z)$
takes each plane into its dilate by \eqref{eq:hankel}. The inclusion
passes to the limit with dilation replaced by reflection, as in
\eqref{eq:plane}.

The pure $x$-space is now a final segment of length $k'$ and the
pure $z$-space an initial segment of length $i'$. The projections
are the final segment of length $d_*-i'$ and the initial segment
of length $d_*-k'$, respectively. On the middle indices
$i',\ldots,d_*-k'-1$ the graph from $x$ to $z$ satisfies
\eqref{eq:hankel} with $\phi(u)=-u$. On returning to $y$, its
matrix on these indices has the form in Lemma~\ref{lem:shift}.
The sign $(-1)^{i'}$ can be absorbed into the coefficients, and
$J_{d_*}$ restricts to the corresponding matrix on the interval.

If $B_\infty$ vanished identically, some nonzero $(x,y)$ would
belong to both $\mathcal F$ and its rotated reflection. The first
$i'$ entries of $x,y$ vanish by the projection conditions. The middle
entries satisfy \eqref{eq:xy}, so vanish by Lemma~\ref{lem:shift}.
On the last $k'$ entries the projection condition on $z$ and its
reflected counterpart give $y=uJ_{d_*}x$ and $x=uJ_{d_*}y$.
Strict lower triangularity gives $x=y=0$, a contradiction.
\end{proof}

\section{Orthogonality and the surviving minors}\label{sec:quad}

We finish the proof of Proposition~\ref{prop:reduction}. The sign
in Lemma~\ref{lem:strict} gives a positive limiting integral. The
target in \eqref{eq:graph} gives a second evaluation that is zero
except for one choice of the first prefix. We analyze equality by
quadrature at the roots of $P_L$.

\subsection{Degree bounds in the cofactor expansion}

Let $S_{-1}=0$, $S_0=1$ and $S_{j+1}(y)=yS_j(y)-S_{j-1}(y)$.
These monic polynomials for $j\ge0$ are orthonormal for the measure
$\nu_{\rm sc}$ below, by the substitution $y=2\cos\vartheta$,
\begin{equation}\label{eq:Chebyshev}
   S_j(2\cos\vartheta)=\frac{\sin((j+1)\vartheta)}{\sin\vartheta},
       \qquad \dd\nu_{\rm sc}(y)=\frac{\sqrt{4-y^2}}{2\pi}\dd y
                    \quad(-2<y<2).
\end{equation}
For polynomials in $u$ set
\begin{equation}\label{eq:semicircle}
             \scm F=\int_{-2}^2 F(\ii y)\dd\nu_{\rm sc}(y).
\end{equation}
By \eqref{eq:recurrence}, $P_j(\ii y)=\ii^j S_j(y)$. Thus
\begin{equation}\label{eq:ortho}
       \scm{P_j F}=(-1)^j[u^j]F \qquad(\deg F\le j).
\end{equation}
The roots of $P_j$ are simple and imaginary, and successive
polynomials are coprime. We will also use the identity
\begin{equation}\label{eq:pprime}
            (u^2+4)P_j'=juP_j+2(j+1)P_{j-1},
\end{equation}
which follows by induction from \eqref{eq:recurrence}.

For $0\le r'<s'$ the determinant of the
coefficient vectors of $t^{r'},t^{s'}$ in the ordered basis $1,t$
is $(-1)^{r'}P_{s'-r'-1}$. Indeed multiplication by $t$ has
determinant $-1$, and $t^i=P_{i-2}+tP_{i-1}$ for $i>0$.

In the expansion of $Z$ from \eqref{eq:cof} select a minor of $M$
of order $j$ on index sets $I,J\subset\{1,\ldots,r-1\}$. With $s$
strictly lower triangular corrections in the remaining determinant,
the multiplier is $\pm u^s t^{d_*-j-s}$. We have
\[
 \sum I\ge j(j+1)/2,\qquad \sum J\ge \sum I+2s ,
\]
since the complementary row indices exceed the complementary column
indices by at least $2s$ in total. Thus $\eta\ge2j+2s$ in
\eqref{eq:minor}. The same bound applies with $w$ replaced by
$w_1$. In fact, decreasing the indices of $I$ by one, increasing
those of $J$ by one, then dilating by $\phi$ gives the original
minor by \eqref{eq:hankel}, preserving the excess. If $r-1\in J$
the original minor is zero.

Use \eqref{eq:graph} to replace $wd$ when computing the alternating
determinant of $Z,d$ in \eqref{eq:cof}. Since
$N_0-(d_*-j-s)-1=L+x+s\ge L-a>0$ with $x=i+j-a$, the corresponding term
of $B$ in \eqref{eq:omega} has the form
\begin{equation}\label{eq:term}
 \begin{gathered}
         \pm \xi P_{L+x+s}(u)\ u^s w_1\det M_{I,J},\\
  \deg(u^s w_1\det M_{I,J})\le L+(1+e)x-2x^2-2j-s .
 \end{gathered}
\end{equation}
The index of $P$ exceeds the degree bound by $2x^2-ex+2j+2s$,
positive unless $x=j=s=0$.

\subsection{The case of equality}

Suppose that $r\ge2$ occurs along a sequence
$(\theta,c)\to(-1,0)$. Fix the dimensions on a subsequence and
normalize as in Lemma~\ref{lem:strict}. Since $\scm{B_\infty}>0$,
\eqref{eq:ortho} and \eqref{eq:term} require $i=a$ and $\xi\ne0$
eventually. In particular this excludes the identically zero
response for $r\ge2$ along the sequence.

Now $N_0=L+r$ and $[u^L]w=\xi$. Indeed only the term $w t^r$
of $wd$ can contribute at $t^{L+r}$ by Lemma~\ref{lem:grades}
after restoring the two pure segments. Since $w$ is a coordinate
of $\Omega$, $\xi$ has a finite limit. For $x=j$ the terms in
\eqref{eq:term} have grade at most $2L+ej-2j^2$. The entire
$j=0$ contribution is $\xi P_L w_1$ by triangularity and the
sign $(-1)^{d_*}$ in \eqref{eq:omega}. Hence
\begin{equation}\label{eq:boundary}
       \scm B=(-1)^L\theta^L\xi^2,\qquad [u^{2L}]B=\theta^L\xi^2 .
\end{equation}
In particular $\xi_\infty=\lim\xi\ne0$.

The polynomial $B_\infty-(-1)^L\xi_\infty^2 P_L^2$ has grade
$2L-1$ and integral zero. On this grade \eqref{eq:semicircle}
is a positively weighted sum of the values at the $L$ roots of
$P_L$. Indeed divide by $P_L$, discard the multiple by
\eqref{eq:ortho}, and interpolate the remainder. Positivity of each
weight follows by applying the formula to the square of the
corresponding real cardinal polynomial in $y$ at the roots of $S_L$.
By Lemma~\ref{lem:strict} we obtain
\begin{equation}\label{eq:zeros}
                   P_L(u)=0 \quad\Longrightarrow\quad B_\infty(u)=0 .
\end{equation}

We show that $w_\infty=\lim w$ also vanishes at these roots.
The products $w b_j$ for $1\le j<r$ are bounded in coefficients
by the first row of $A$ and the normalization of $\Omega$. Since
$[u^L]w_\infty=\xi_\infty\ne0$, all the $b_j$ for $j\ge1$ and
their dilates have rational limits away from the zeros of the
limiting denominators. The limiting $Z$ is nonzero in the quadratic
extension. Otherwise evaluating \eqref{eq:cof} with $b_0=0$
would give $B_\infty=0$ identically. Thus at generic $t$ we can use
\begin{equation}\label{eq:lastentry}
     (w b_0) Z(t)=\xi t^{L+r}-w d(t)\big|_{b_0=0}
\end{equation}
to bound $w b_0$. In fact we can choose as many distinct real
$u=t-t^{-1}$ as needed away from the limiting poles and zeros of
$Z$. Interpolating \eqref{eq:lastentry} for $w b_0$ in the grade
given by \eqref{eq:minor} gives a coefficient bound, so we may
also take a limit of $w b_0$.

If $P_L(u)=0$ and $w_\infty(u)\ne0$, then
$w_\infty(-u)=\overline{w_\infty(u)}\ne0$. All entries of $H$
therefore converge there. Both values of the limiting $d$ over
$u$ are nonzero by \eqref{eq:graph}, since $t$ and $-1/t$ are
nonzero. Thus $H^2+uH-I_r$ is invertible in the limit. Deleting
the first row and column leaves nullity at most one. The resulting
matrix is $-I_{d_*}-\overline A A$ in the limit, as in
Lemma~\ref{lem:cofactor}. It is singular by \eqref{eq:zeros} and
has even nullity by \eqref{eq:nullity}, a contradiction.

It follows that $w_\infty=\xi_\infty P_L$. Eventually $w$ has
simple roots, one near each root of $P_L$. Two distinct roots of
$w$ cannot be related by $\phi$. Near a pair of nonzero limiting
roots they would be conjugate by reality and uniqueness in the
two neighborhoods. Comparison of imaginary parts would give
$\theta=-1$. Near zero there is room for at most one root.

For $1\le j<r$ the positions $(0,j)$ and $(1,j-1)$ of $M$ show
that $w b_j$ and $w(b_j\circ\phi)$ are polynomials. Thus both a
finite pole of $b_j$ and its preimage under $\phi$ must be roots
of $w$. Such a pole can occur only at the fixed point $c$. It would be simple,
and the residue matrix of $M$ would have rank at most one, since
$w$ times every minor of order two is polynomial. For the largest
$j\ge1$ with such a pole, the first $j+1$ rows and columns of the
residue matrix have nonzero antidiagonal and zeros beyond it. This
is impossible. Hence each $b_j$ for $j\ge1$ is polynomial, whereas
\eqref{eq:minor} gives
\[
                    \deg(w b_j)\le L-1+e-j<L=\deg w .
\]
This contradicts $b_{r-1}\ne0$ and excludes $r\ge2$ in a
neighborhood of $(-1,0)$ with $\theta\ne-1$.

\subsection{A graph of size one}

For $r=0$, \eqref{eq:graph} gives $w=\xi t^{L+i-a}$ with
$w\ne0$. This is impossible since $L+i-a>0$ and the coefficient
of $t$ in the basis $1,t$ of that power is $P_{L+i-a-1}\ne0$. For $r=1$ it gives
\[
                w(t+b_0)=\xi t^{L+i-a+1}.
\]
Comparing coefficients of $t$ yields $\xi\ne0$ and
$w=\xi P_{L+i-a}$. By \eqref{eq:grade},
$L+i-a\le L+(1+e)(i-a)-2(i-a)^2$, so $i=a$. The constant
coefficient gives $wb_0=\xi P_{L-1}$.

Thus the only nonzero coordinates of $\omega$ are, up to signs,
$w,wb_0$ on the two prefixes $(f,g+1),(f+1,g)$ with $f=a$,
$g=a+e-1$. The corresponding normalized original minors converge
to these coordinates. Removing their nonzero difference factors
in \eqref{eq:prefix} gives \eqref{eq:adj}, proving
Proposition~\ref{prop:reduction}.

\section{The common covector of two adjacent determinants}\label{sec:adjacent}

We now study the simultaneous limits \eqref{eq:adj}. The two
determinants have $m-1$ rows in common. Depending on the residue
classes, we will change the order and sometimes the lengths of
the lists.
In every case we first let the determinants approach their two
lines at a fixed dilation. We then let the dilation tend to a
reflection. Keeping these limits separate allows us to differentiate
an exterior product without differentiating a family of frames.

\subsection{Normalization and deletion of a row}

Use $v$ for the coordinate centered at the fixed point, or its
reciprocal after reversal. Denote the multiplier in this coordinate
by $q<0$, $q\ne-1$, and write $F_j=F(q^j v)$, and likewise for
other functions. Let $F,G$ be polynomial rows of grades $d_F,d_G$ and length
$f+g+1$, where $f,g\ge1$ and $d_F\ge f$, $d_G\ge g$. Their common
list consists of $F_0,\ldots,F_{f-1},G_0,\ldots,G_{g-1}$. For any
row $Y$ of the same length put
\begin{equation}\label{eq:U}
 \begin{split}
 U(Y)&=\sigma v^{-\nu}\det(F_0,\ldots,F_{f-1},G_0,\ldots,G_{g-1},Y),
                 \qquad \nu=\binom f2+\binom g2,\\
 U(F_f)&=\alpha v^f\widetilde J,\qquad
 U(G_g)=\beta v^g\widetilde W .
 \end{split}
\end{equation}
Here $\sigma,\alpha,\beta$ are nonzero real scalars, and
$\widetilde J,\widetilde W$ tend to the prescribed nonzero
polynomials $J,W$ at fixed $q$. Thus the two scalars $\alpha,\beta$
can absorb all nonzero constant factors in a change of lists.
Moving $F_f$ past the $G$ rows
changes only a constant sign. Put
\begin{equation}\label{eq:Ugrades}
 \begin{gathered}
    h=f(d_F+1-f)+g(d_G+1-g),\qquad
    \Delta_F=d_F-2f,\quad \Delta_G=d_G-2g .
 \end{gathered}
\end{equation}
On constant rows $U$ has grade $h$ by distinctness of the coefficient
indices. The grades of $\widetilde J,\widetilde W$ are
$h+\Delta_F,h+\Delta_G$.

We will sometimes reverse both generating rows in their prescribed
grades and replace $q$ by $1/q$. For a list of length $k$ from
a row of grade $D$ the new evaluations contribute a factor
$v^{kD}q^{-D\binom k2}$ relative to the old ones at $1/v$, since
the new row at $q^{-j}v$ is $q^{-jD}v^D F(q^j/v)$ for the first list.
After accounting for the prefix powers at both ends, the contribution
to the grade of reversal is $k(D+1-k)$. Thus the common covector
reverses in grade $h$ and the two determinants in grades
$h+\Delta_F,h+\Delta_G$, up to nonzero constants. These grades
apply even if the limiting target has smaller degree.

We may assume $U$ is an isometry from constant real rows to
polynomials with the coefficient norm. Indeed full coefficient
rank is a nonempty Zariski open condition. For an example, use $f$
separate columns $(v^i,0)\tp$, $0\le i<f$, then $g$ columns
$(0,v^j)\tp$, $d_G-g<j\le d_G$, and a shared column $(v^{d_F},1)\tp$.
Relative to the last coordinate of $U$, the other coordinates are
nonzero multiples of $v^{d_F-i}$ and $v^{-j}$ by the two
Vandermonde determinants. These powers are distinct. Perturb each
approximating frame as little as necessary to obtain full rank
while preserving convergence of both scaled determinants. Right
multiplication of the frame by an invertible matrix $T$ changes
$U(Y)$ to $\det T\,U(YT^{-1})$. Choice of $T$ and $\sigma$ now
gives the isometry. Furthermore multiplying $F,G$ by $a_1,a_2\ne0$
and dividing $\sigma$ by $a_1^fa_2^g$ keeps $U$ fixed. It multiplies
$\alpha,\beta$ by $a_1,a_2$, respectively.

Let $M_F(Y,Z)$ be the determinant on $F_1,\ldots,F_{f-1}$,
$G_1,\ldots,G_g,Y,Z$ divided by $v^{\nu-f+1}$. Define $M_G$
on $F_1,\ldots,F_f,G_1,\ldots,G_{g-1},Y,Z$ with divisor
$v^{\nu-g+1}$. Alternating deletion gives the identity
\begin{equation}\label{eq:wedge}
 \begin{split}
       (U\wedge U_1)/v&=\widetilde J\MJ+\widetilde W\MW,\\
       \MJ&=(-1)^g\sigma q^{-\nu}\alpha M_F,\qquad
       \MW=\sigma q^{-\nu}\beta M_G .
 \end{split}
\end{equation}
Here $(U\wedge U_1)(Y,Z)=U(Y)U_1(Z)-U(Z)U_1(Y)$ and
$U_1(v)=U(qv)$. To verify \eqref{eq:wedge}, apply $U$ to the
alternating dependence of the $f+g+2$ rows
$F_1,\ldots,F_f,G_1,\ldots,G_g,Y,Z$. Only $F_f,G_g,Y,Z$ contribute.
For the $F_f$ term the factor $v^f$ of \eqref{eq:U} cancels the
change $v^{f-1}$ of divisor with one power left over, and the
$G_g$ term gives the same power. Both forms wedge to zero with
$U_1$ and vanish on insertion of any row of their defining lists.

We will use the following degree rules, also on moving rows. On
constant inputs the forms $\MJ,\MW$ have respective grades
\begin{equation}\label{eq:forms}
              j_0=h-\Delta_F-2,\qquad w_0=h-\Delta_G-2.
\end{equation}
For a list of grade $d$ already present $t$ times, select the
parity part $\sum_k c_{2k+\pi} w^k$ of its generating row
$\sum_j c_j v^j$, where $w=v^2$, $\pi\in\{0,1\}$. Inserting its
$n$th derivative in $w$, up to any scalar, increases the grade bound
in $v$ by $d-t-(2n+\pi)$. Inserting this derivative and the next
increases it by
\begin{equation}\label{eq:cost}
                     2d-(2t+1)-2(2n+\pi)-2 .
\end{equation}
Indeed all selected indices in that list are distinct. The two
additional ones increase the maximal sum by $2d-(2t+1)$ before
the powers lost in the derivatives and parity extraction.

If $\widetilde J D+\widetilde W H$ is bounded in fixed grades
and the limiting $J,W$ are coprime, then $D,H$ are separately
bounded provided the grade of $D$ is below $\deg W$ or that of
$H$ is below $\deg J$. Otherwise division by the larger norm
would give a nonzero relation in those grades at the limit.
The same observation applies to arrays of coefficients.

\subsection{A derivative test at reflection}

Write
\[
   U=R(w)+vS(w),\qquad H=\lfloor h/2\rfloor,\quad H'=\lfloor(h-1)/2\rfloor
\]
with $R,S$ of grades $H,H'$. For any polynomial array $T(v)$
write $T=T_{\epar}(w)+vT_{\opar}(w)$. Put $\delta=q^2-1$.
The product in \eqref{eq:wedge} has a useful first variation.
For $U$ converging in coefficients as $q\to-1$, using the same
letters for limits, we have
\begin{equation}\label{eq:variation}
 \begin{split}
 (U\wedge U_1)/v&\longrightarrow -2R\wedge S,\\
 \delta^{-1}\big((U\wedge U_1)/v\big)_{\opar}
 &=\frac{R(w)\wedge R(q^2w)+qw S(w)\wedge S(q^2w)}{\delta w}\\
 &\longrightarrow \wedgeform:=R\wedge R'-wS\wedge S'.
 \end{split}
\end{equation}
Indeed the numerator involves ordinary polynomial divided differences,
since $R\wedge R=S\wedge S=0$. Primes on functions of $w$ denote
derivatives in $w$. For any polynomial row $Y(w)$ with
$R(Y)=S(Y)=0$, differentiation gives
\begin{equation}\label{eq:square}
          \wedgeform(Y,Y')=R(Y')^2-wS(Y')^2 .
\end{equation}
Consequently a vanishing sum with positive weights at negative
nodes implies vanishing of the two contractions there.

To interpolate these contractions we use a degree saving. If a
covector $T$ of grade $h_0$ in $w$ vanishes on the derivatives
of a row $Y$ of grade $d$ through order $j-1$, then
\begin{equation}\label{eq:factorial}
                 \deg T(Y^{(j)})\le h_0+d-2j .
\end{equation}
For $j\le d$, in $w^jY^{(j)}$ replace the falling factorial of
the coefficient index $k$ by $\prod_{r=0}^{j-1}(k-d+r)$. Their
difference has degree below $j$ in $k$ and contributes zero on
contraction by the lower derivative identities. The replacement
removes the $j$ highest indices, and division by $w^j$ gives
\eqref{eq:factorial}. For $j>d$ the assertion is immediate.
If all derivatives of a row are annihilated by both $R,S$,
descending from the highest derivative gives annihilation of
each coefficient separately. The isometry of $U$, preserved in
coefficient limits, then implies that the row is zero.

\section{Comparison with center zero}\label{sec:centered}

We first use the exterior identity with center zero. In the residue
classes $(0,1),(0,3),(3,1)$ a comparison of leading coefficients
gives an extra zero at reflection. After reversal this allows us
to apply the derivative test of Section~\ref{sec:adjacent}.

\begin{proposition}\label{prop:centered}
In \eqref{eq:dimensions} assume either $e=0$ and $a$ even, or
$e=1$ with $a$ odd and $b$ even. Take $c=0$. For all negative
$\theta$ sufficiently close to $-1$, $\theta\ne-1$, there is no
sequence realizing \eqref{eq:adj}.
\end{proposition}

In particular this includes $p=3$ for $m\equiv0\pmod4$ and
$m=3$ for $p\equiv1\pmod4$. We give the argument also for these
endpoints, where a list can have length one.

\subsection{An evaluation at the preceding shift}

Suppose that \eqref{eq:adj} holds along $q=\theta\to-1$ with
$c=0$. We use $u$ for the variable, interchanging $F,G$ for $e=1$.
In \eqref{eq:U} we then have
\begin{equation}\label{eq:old}
 \begin{gathered}
 f=a,\qquad g=a+e-1,\qquad d_F=f+b,\quad d_G=g+b,\quad
 h=(f+g)(b+1),\\
 s=h+b-f=L-1+e,\qquad L=h+b-g,\qquad
 J=P_s,\quad W=P_{L-e}.
 \end{gathered}
\end{equation}
In particular $g$ is odd. The grades of $\widetilde J,\widetilde W$
are $s,L$. Normalize $[u^s]\widetilde J=[u^{L-e}]\widetilde W=1$,
take $U$ isometric and $\norm G=1$. The limits are first to
$J,W$ at fixed $q$, then as $q\to-1$.

We will study the two-variable polynomial
\begin{equation}\label{eq:phi}
    \Phi(u,z)=U(u)\bigl(G(z)\bigr)
            =\prod_{j=0}^{g-1}(z-q^j u)\,\Xi(u,z).
\end{equation}
Here $\norm\Phi=\norm G=1$ by isometry, and $U(G_j)=0$ for
$0\le j<g$ gives the displayed factors.
The separate grades of $\Xi$ are $h-g,b$, and its coefficients
are bounded since multiplication by the product stays injective
at $q=-1$. We have
\begin{equation}\label{eq:mu}
        \Xi(u,q^g u)=\mu\widetilde W,\qquad
                    \beta=\mu\prod_{j=0}^{g-1}(q^g-q^j).
\end{equation}
Thus $\mu$ is bounded. We will prove that it tends to zero.

Consider the polynomial
\begin{equation}\label{eq:back}
 B=U_1(F_0)/u^f,\qquad
 \rho=[u^s]B=(-1)^f q^{T_G-\nu}\alpha,\qquad
 T_G=g d_G-\binom g2 .
\end{equation}
It has grade $s$ by distinctness of indices. At the highest
coefficient, compared to $U(F_f)/u^f$, the $F$ shifts undergo a
cyclic permutation of length $f+1$, the $g$ shifts on $G$ increase
by one with exponent sum $T_G$, and the divisor contributes
$q^{-\nu}$. This proves the formula for $\rho$.

\begin{lemma}\label{lem:back}
At fixed $q$ sufficiently close to $-1$ the polynomials $B/\rho$
are bounded. Their monic limits $B_*$ tend to $P_s$ as $q\to-1$.
\end{lemma}

\begin{proof}
On the pair $F_0,F_{-1}$, multiplication of \eqref{eq:wedge}
by $u^{1-2f}$ gives
\[
    -q^{-f}B(u)B(u/q)=\widetilde J D_1+\widetilde W D_2,
      \qquad \deg D_1\le s,\quad \deg D_2\le L-4+2e .
\]
The multipliers $D_1,D_2$ are polynomials in $u$. Indeed adding two $F$ shifts to $t$ existing
ones gains at least $2t+1$ powers at zero and at most
$2d_F-2t-1$ at the top. Use $t=f-1,f$ respectively in
\eqref{eq:forms}.

For real $D$ of grade $s$ the form $\scm{D(u)D(u/q)}$ is
uniformly positive definite near $q=-1$ by \eqref{eq:semicircle}.
If $B/\rho$ were unbounded at fixed $q$, divide by its norm
and take a limit $D$ of norm one with $\deg D<s$. After the
corresponding quadratic rescaling both multipliers stay bounded
by coprimeness, since $L-4+2e<s$. Thus
\[
         D(u)D(u/q)=P_s H_1+P_{L-e} H_2,\qquad
           \deg H_1\le s,\qquad\deg H_2\le L-4+2e .
\]
The second term has grade at most $2s-2$, so comparison at
$2s$ gives $\deg H_1<s$. Both terms have zero integral by
\eqref{eq:ortho}, a contradiction. For a monic limit the same
comparison gives
$\scm{B_*(u)B_*(u/q)}=(-1)^s q^{-s}$.
Uniform positivity gives boundedness, and as $q\to-1$ the only
monic limit with squared norm one under this form is $P_s$,
by orthogonality.
\end{proof}

\subsection{The highest coefficient of the other row}

Put $c_d=[u^d]G$ with $d=d_G$ and
\[
       V=u^{b-1}U(c_d),\qquad
       \tau=[u^{h-g}z^b]\Xi .
\]
By \eqref{eq:phi}, $V$ is bounded, has grade $L-1$, and
$[u^{L-1}]V=\tau$. Evaluate \eqref{eq:wedge} on $F_0,c_d$,
multiply by $u^{b-f}$ and divide by $\rho$. We obtain
\begin{equation}\label{eq:compare}
      -(B/\rho)V=\widetilde J H_J+\widetilde W H_W,\qquad
       \deg H_J\le L-1,\qquad \deg H_W\le s-1.
\end{equation}
Indeed the extra $F$ row gains at least $f-1$ powers at zero
and at most $b+1,b$ respectively at the top. In particular $u^{b-f}$ leaves no negative powers, since $b\ge1$.
Prescribing $c_d$ lowers the largest possible exponent sum of the remaining $G$
rows by $g,g-1$, respectively. These bounds with \eqref{eq:forms}
give \eqref{eq:compare}. Lemma~\ref{lem:back} and $s-1<\deg J$
ensure bounded multipliers in the first limit.

For $e=0$, $s=L-1$. To compute the coefficient of $H_J$ at $s$,
compare $M_F(F_0,c_d)$ with $U(c_d)$. Moving $F_0$ to the front
crosses $f-1+g$ rows. The $G$ shifts increase by one, now with
sum of exponents $T_G-g$ since $c_d$ is already in use.
By \eqref{eq:wedge} and \eqref{eq:back},
\[
 [u^s]H_J=\frac{(-1)^g q^{-\nu}\alpha}{\rho}
                 (-1)^{f-1+g}q^{T_G-g}\tau=-q^{-g}\tau .
\]
At the first limit \eqref{eq:ortho} gives
$\scm{B_* V}=(-1)^s q^{-g}\tau$. By Lemma~\ref{lem:back}
the left side differs from $(-1)^s\tau$ by a quantity tending to
zero. Since $g$ is odd, $\tau\to0$. Comparison at degree $L$
in \eqref{eq:mu} gives $\mu=q^{gb}\tau\to0$.

For $e=1$, $f=g$ and $s=L$. Here $[u^{L-1}]H_W$ is needed.
The highest coefficient of $u^{b-f} M_G(F_0,c_d)$ uses the same
sets of exponents as the highest coefficient of $U(F_f)/u^f$.
On $F$ we move $F_0$ across $2f-1$ rows in the first determinant
and $F_f$ across $f$ in the second. On $G$ we have replaced shift
zero by the highest coefficient row at the end. The ratio of
scalar determinants is the Vandermonde on $q,\ldots,q^{g-1}$
divided by that on $1,q,\ldots,q^{g-1}$. Both determinants are
one for $g=1$. Consequently
\[
 \begin{split}
 [u^{L-1}]H_W
   &=\frac{\sigma q^{-\nu}\beta}{\rho}\,
       \frac{(-1)^{f+1}\alpha}{\sigma\prod_{j=1}^{g-1}(q^j-1)}
     =-\mu q^{\binom g2-T_G}(q^g-1).
 \end{split}
\]
Now $\scm{B_*V}=(-1)^{L-1}\mu q^{\binom g2-T_G}(q^g-1)$
by \eqref{eq:compare}. The left side tends to zero since
$\deg V<L$ and $B_*\to P_L$. Again $\mu\to0$.

\subsection{Reversal and the discrete derivative test}

Reverse $F,G$ in grades $d_F,d_G$ and invert $q$, using the same
letters for the resulting data. By Section~\ref{sec:adjacent},
$U$ reverses in grade $h$ after choice of $\sigma$. Thus $\Phi$
reverses in grades $(h,d_G)$, preserving the isometry and the
normalization of $G$. In \eqref{eq:phi}, $\Xi$ reverses
in grades $(h-g,b)$ up to a signed power of $q$. Its evaluation
at the new $q^g u$ thus tends to zero, by reversal of
\eqref{eq:mu} in grade $h-g+b=L$. The limiting $\Xi$ is
divisible by $z+u$ since $g$ is odd. With $g=2r+1$, the other factors
in \eqref{eq:phi} tend to $(z-u)^{r+1}(z+u)^r$. Hence
$(z^2-u^2)^{r+1}$ divides the limiting $\Phi$. Separating the two
$z$ parities and then the two $u$ parities shows that $R,S$ in
\eqref{eq:variation} vanish on derivatives through order $r$ of
both parity rows of $G$, in the variable $w=u^2$.

The reversed targets in grades $s,L$ are $V_0(w),u^e E_0(w)$, where
\begin{equation}\label{eq:reversepair}
         V_0=u^sP_s(1/u),\qquad E_0=u^{L-e}P_{L-e}(1/u).
\end{equation}
Indeed $L$ is even when $e=0$ and odd when $e=1$. The polynomial
$E_0$ has $\ell=(L-e)/2$ distinct roots $w_j<-1/4$ and, by
\eqref{eq:pprime} at the reciprocal roots,
\[
          \frac{V_0(w_j)}{E_0'(w_j)}
                 =-\frac{w_j^e(1+4w_j)}{L+1-e}.
\]
In particular these quotients have constant nonzero sign.

Take $Y$ to be either parity row of $G$ differentiated $j\ge r$
times. By \eqref{eq:forms} and \eqref{eq:cost} the two multipliers
in \eqref{eq:wedge} on $Y,Y'$ have grades at most $L-2-e$ and
$L-1$, respectively. The first bound is strictly below the degree
$L$ of $u^e E_0$ in \eqref{eq:reversepair}. Since the two
reversed targets are coprime, both multipliers are bounded
at the first limit. In the coefficient of $u$ over $\R[w]$ the
second term vanishes at all $w_j$, and the multiplier of $V_0$
has grade at most $\ell-2$. Interpolation gives
\[
    \sum_j\frac{\big((U\wedge U_1)/u\big)_{\opar}(Y,Y')(w_j)}
                    {E_0'(w_j)V_0(w_j)}=0
\]
at this limit. Divide by $q^2-1$ and use \eqref{eq:variation}.
When both contractions vanish through the indicated order,
\eqref{eq:square} gives a sum of one sign. Both contractions on
$Y'$ vanish at the nodes. By \eqref{eq:factorial} their grades
are at most
\[
     \lfloor h/2\rfloor+\lfloor d_G/2\rfloor-2(r+1)
               \le\ell-1,\qquad h+d_G=L+2g.
\]
They vanish identically. Starting with order $r$, induction gives
vanishing on every coefficient of $G$, contrary to the isometry
and $\norm G=1$. This proves Proposition~\ref{prop:centered}.

\section{Displacement of the fixed point}\label{sec:displacement}

The comparison of Section~\ref{sec:centered} used the parity of
$g$ and the fixed grades in \eqref{eq:reversepair}. We now vary
the center and use the first variation of the targets for
\begin{equation}\label{eq:remaining}
 \begin{gathered}
       5\le m\le p,\quad m,p\ \text{odd},\quad m\equiv p\pmod4,\\
       m\ge6,\quad m\equiv2\pmod4,\quad p\ge3\ \text{odd}.
 \end{gathered}
\end{equation}
The auxiliary coordinate $v$ lets
us move the targets relative to the reflection. We order the lists
so that at zero displacement the first target is even in $v$.
Writing the two targets there as $E(w)$ and $v^\lambda Q(w)$
with $w=v^2$ and $\lambda\in\{0,1\}$ as in Section~\ref{sec:nodes},
we have $Q(w_j)/E'(w_j)>0$ at every root $w_j$ of $E$.

\subsection{Three choices of lists}

Retain $a,b$ from \eqref{eq:dimensions} and put $d=a+b$.
In the first row of \eqref{eq:choices} the difference $b-a$ is even.
In the two mixed cases $a$ is odd and $a\le b$ is equivalent to
$m<p$. We choose the shorter lists when there is a choice of
complementary frames.
\begin{equation}\label{eq:choices}
\begin{array}{c|cc|c|cc|cc|c}
 \toprule
   &m&p&\text{range}&f&g&d_F&d_G&\theta\\
 \midrule
 \OO&2a+1&2b+1&a\le b&a&a&d&d&q\\
 \MM&2a&2b+1&a\le b&a&a-1&d&d-1&1/q\\
 \NN&2a&2b+1&b<a&b&b&d-1&d&q\\
 \bottomrule
\end{array}
\end{equation}
Here $L=\lfloor mp/2\rfloor$ as before. Set
$\ell=\lfloor L/2\rfloor$ and $\lambda=2\ell+1-L$, so
$\lambda=1$ in $\OO$ and $\lambda=0$ in $\MM,\NN$.
In these presentations the targets in \eqref{eq:U} will be
\begin{equation}\label{eq:targets}
 \begin{array}{c|cc}
     & J(v;c)&W(v;c)\\\hline
   \OO&P_L(v+c)&P_{L-1}(v+c)\\
   \MM,\NN&v^{L-1}P_{L-1}(1/v+c)&-v^L P_L(1/v+c)
 \end{array}
\end{equation}
in grades $2\ell,L$, respectively. The sign of the last entry
can be absorbed into $\beta$.

We justify the simultaneous changes from \eqref{eq:adj}. First
translate to the centered variable $u-c$. In type $\OO$ interchange
the two lists, which have identical lengths and grades. In type
$\MM$ reverse both generating rows in their prescribed grades,
inverting the multiplier. By Section~\ref{sec:adjacent} the
two grades of reversal are $L-1,L$.

In type $\NN$ we first replace the original frame by a complementary
frame. We spell out the transformation because it must work on
both determinants at once. For a block of grade $D$ its $k$
evaluations have entries $\theta^{ji}v^i$, $0\le j<k$, $0\le i\le D$.
A basis of the kernel over $\R(v)$ consists of columns with entries
\begin{equation}\label{eq:complement}
       c_i\theta^{si}v^{D-i},\qquad
       c_i=\prod_{t\ne i}(\theta^i-\theta^t)^{-1},
       \qquad 0\le s<D+1-k ,
\end{equation}
where $0\le t\le D$. Orthogonality follows by Lagrange interpolation
since $j+s<D$, and independence follows from the Vandermonde
determinant. Complementary minors of the two arrays are proportional
with the complementary permutation signs. After removing both prefix
powers the proportionality is constant in $v$, since for $|I|=k$
\[
 \sum_{i\in I}i-\binom k2=
       \sum_{i\notin I}(D-i)-\binom{D+1-k}2 .
\]
Apply this to both blocks and take an ordinary real orthogonal
complement of the original frame in coefficient coordinates.
The minors of the complementary frame have the same permutation
signs up to an overall sign, so Cauchy--Binet gives proportional
polynomials. Formula \eqref{eq:complement} amounts to multiplying
the coefficients by $c_i$, reversing them and using multiplier
$1/\theta$, up to constant row factors. Since the weights are
independent of $k$, the same complementary frame works for both
prefixes. The old lengths $(a+1,a-1)$ and $(a,a)$ give $(b,b+1)$
and $(b+1,b)$, respectively. Ordering the shorter grade first
interchanges the two entries in each of these pairs. The new frame
has $2b+1$ columns. Finally reverse
the two generating rows as in $\MM$, inverting the multiplier
again. The grades are $L-1,L$. For example, when $(m,p)=(6,5)$
the lengths change from $(4,2),(3,3)$ to $(3,2),(2,3)$,
and we reverse in grades $14,15$. For $p=3$ the new lengths are
$(2,1),(1,2)$, so $f=g=1$. These operations preserve the
two limits with suitable nonzero scalar factors.

\subsection{The roots and the displacement derivative}\label{sec:nodes}

Let $J(v;0)=E(w)$, $W(v;0)=v^\lambda Q(w)$, where $w=v^2$.
In all three cases $E$ is monic of degree $\ell$, and its roots
$w_1,\ldots,w_\ell$ are distinct. The first derivative of $J$
with respect to $c$ at zero is $vK(w)$. From \eqref{eq:targets}
we obtain
\begin{equation}\label{eq:nodes}
\begin{array}{c|c|c|c}
 & w_j & p_j=Q(w_j)/E'(w_j) & K\\ \hline
 \OO&(-4,0)&(w_j+4)/(L+1)&2E'\\
 \MM,\NN&(-\infty,-1/4)&w_j(1+4w_j)/L&2\ell E-2w E'
\end{array}
\end{equation}
where the second column gives the interval containing each root.
The degrees of $Q$ in $\OO$ and in $\MM,\NN$ are $\ell-1$ and
$\ell$, respectively. The roots follow from the sine formula in
\eqref{eq:Chebyshev}. The quotients follow from
\eqref{eq:pprime}. In the mixed cases $2vE'=-v^{L-3}P_{L-1}'(1/v)$ at a root, and
$P_L=P_{L-2}$ there in the reciprocal variable.

In particular $p_j>0$. Two weights will be useful. Write
\begin{equation}\label{eq:weights}
 \mom T=\sum_{j=1}^{\ell}\frac{T(w_j)}{E'(w_j)Q(w_j)},\qquad
 P(w)=
 \begin{cases}
      w+4 &(\OO),\\
      -1-4w &(\MM,\NN).
 \end{cases}
\end{equation}
Both $\mom T$ and $\mom{PT}$ are positive weighted sums on these
nodes. For $\deg Y\le\ell-1$, interpolation gives
$\mom{QY}=[w^{\ell-1}]Y$. Moreover
\begin{equation}\label{eq:kappa}
     P(w_j)K(w_j)=\kappa Q(w_j),\qquad
      \kappa=2(L+1)\ \text{in }\OO,\quad 2L\ \text{in }\MM,\NN .
\end{equation}

For the rest of the proof set
\begin{equation}\label{eq:gamma}
                 c=\gamma\delta,\qquad \delta=q^2-1 .
\end{equation}
The following proposition states the bound on $\gamma$ that we
need. Its proof occupies Sections~\ref{sec:symbols}--\ref{sec:moments}.

\begin{proposition}\label{prop:exclude}
Fix dimensions in \eqref{eq:remaining} and use the corresponding
row of \eqref{eq:choices}. The set of real $\gamma$ with the
following property is bounded. There is a
sequence of negative $q$ tending to $-1$, $q\ne-1$, such that for
each of these $q$ there is a sequence of real frames as in
\eqref{eq:U} with
$(\widetilde J,\widetilde W)\to(J,W)$ of \eqref{eq:targets}
and \eqref{eq:gamma}.
\end{proposition}

In a proof by contradiction the order of limits is therefore
\[
 \begin{array}{ccl}
   (\widetilde J,\widetilde W)\to(J,W) && q,\gamma\ \text{fixed},\\
   q\to-1 && \gamma\ \text{fixed},\\
   |\gamma|\to\infty && \text{on the preceding limits}.
 \end{array}
\]
We take subsequences in this order. The first limit gives exact
targets before division by $\delta$. At fixed $\gamma$ we control
the selected parities in \eqref{eq:smallparts}, obtain
\eqref{eq:reduced} and justify setting $\alpha=\beta=1$.
We bound the full divided form in Section~\ref{sec:insertion}
for fixed $\gamma$. Only the limit $W_1$ of one parity component
needs a bound uniform in $\gamma$. The rescalings in \eqref{eq:last}
follow from the row estimates \eqref{eq:rowbounds} and \eqref{eq:sharp}
and preserve the nonzero evaluation in \eqref{eq:Zvalues} for each type.
We then combine the node relations
\eqref{eq:bz} with the two moments \eqref{eq:moments} and a
further coefficient at infinity.

\section{Parity and the two endpoint evaluations}\label{sec:symbols}

We begin the proof of Proposition~\ref{prop:exclude}. The isometry
of $U$ controls the left side of \eqref{eq:wedge}. To control the
generating rows we scale their two parities separately. The first
use of positivity will show that both normalized evaluations in
\eqref{eq:U} survive the reflection limit.

\subsection{The alternating forms at reflection}

Write $x=\ell-H$, $y=\ell-H'$ for the deficits in the grades of
$R,S$ in \eqref{eq:variation}. From \eqref{eq:Ugrades} and
\eqref{eq:choices},
\begin{equation}\label{eq:xygrades}
\begin{array}{c|cc|cc}
   &x&y&\Delta_F&\Delta_G\\ \hline
 \OO&(b-a)/2&(b-a)/2+1& b-a& b-a\\
 \MM&\lceil(b-a)/2\rceil&\lfloor(b-a)/2\rfloor+1&b-a&b-a+1\\
 \NN&\lfloor(a-b)/2\rfloor&\lceil(a-b)/2\rceil&a-b-1&a-b
\end{array}
\end{equation}
Thus $x\ge0$, $y\ge1$, and $y=x+1$ for even $h$, $y=x$ for odd
$h$. In all cases
\begin{equation}\label{eq:common}
 \begin{gathered}
 \Delta_F=x+y-1,\quad \Delta_G=x+y-\lambda,\quad
 h=2\ell+1-x-y,\\
 j_0=2\ell-2x-2y,\qquad w_0=j_0-1+\lambda .
 \end{gathered}
\end{equation}
Since $w_0<2\ell=\deg_v E(v^2)$ and $E(v^2),v^\lambda Q(v^2)$
are coprime, the map $(D_1,D_2)\mapsto E D_1+v^\lambda QD_2$
is injective in grades $j_0,w_0$. Its least singular value stays
positive for nearby targets. By \eqref{eq:wedge} both forms are
therefore bounded through the first two limits.

At the second limit the left side of \eqref{eq:wedge} is even.
Use subscripts $0,1$ after a comma for the even and odd parts as
in \eqref{eq:variation}, removing the factor $v$ from the odd part.
At the first limit, for fixed $\gamma$, we have
\begin{equation}\label{eq:smallparts}
            \mathcal M_{J,1}=O_\gamma(|\delta|),\qquad
            \mathcal M_{W,1-\lambda}=O_\gamma(|\delta|).
\end{equation}
Indeed $J,W$ differ from $E,v^\lambda Q$ by $O_\gamma(|\delta|)$.
Taking the odd part divided by $v$ gives
$E\mathcal M_{J,1}+Q\mathcal M_{W,1-\lambda}=O_\gamma(|\delta|)$ by
\eqref{eq:variation}. This linear map on the two parts is injective
since the second part has grade below $\ell$.

Let $J_0,W_0$ be the second limits of $\mathcal M_{J,0},\mathcal M_{W,\lambda}$,
and $J_1,W_1$ those of the parts in \eqref{eq:smallparts} divided
by $\delta$. Expanding \eqref{eq:wedge} with \eqref{eq:gamma} gives
\begin{equation}\label{eq:twoforms}
 \begin{split}
  -2R\wedge S&=E J_0+w^\lambda Q W_0,\\
  \wedgeform&=E J_1+Q W_1+\gamma K J_0+
            \gamma(\dot W v^\lambda W_0)_{\opar},
 \end{split}
\end{equation}
where $\dot W=\partial_c W(v;0)$. No derivatives of the frame or
of the two forms are taken.

\subsection{Evaluation by polynomials in the shift}

Write $f=2r+\eta$, $g=2s+\iota$, with $\eta,\iota\in\{0,1\}$.
Before either limit, use the independent row scales in \eqref{eq:U}
to write
\begin{equation}\label{eq:normalization}
 \begin{aligned}
 F&=\delta^{-r}\big(X_\epar+\delta^{1-\eta} vX_\opar\big),\\
 G&=\delta^{-s-\iota}\big(Z_\epar+\delta^\iota vZ_\opar\big).
 \end{aligned}
\end{equation}
Here $X_\epar,X_\opar,Z_\epar,Z_\opar$ are polynomial rows in $w$,
with $\norm{(X_\epar,X_\opar)}=\norm{(Z_\epar,Z_\opar)}=1$.
For each of the four rows $Y=A,B,C,D$ defined below we will use
the derivatives up to a specified order $n_Y$. Write
$Y_*=Y^{(n_Y)}$ for the derivative at this endpoint. The parity
$\pi$ refers to the original exponents in $v$.
\begin{equation}\label{eq:rows}
\begin{array}{c|cc|c|c|c}
 &\text{even length}&\text{odd length}& n_Y&2n_Y+\pi&
                 \text{grade in }w\text{ less }2n_Y\\ \hline
 A&2^r X_\epar&-2^{r+1}X_\opar&r&f&x\\
 B&2^{r+1}X_\opar&2^{r+1}X_\epar&r-1+\eta&f-1&y\\
 C&2^s Z_\epar&-2^{s+1}Z_\opar&s&g&x\\
 D&2^s Z_\opar&2^s Z_\epar&s+\iota&g+1&y-1-\lambda
\end{array}
\end{equation}
The relevant length is $f$ for $A,B$, $g$ for $C,D$. The last
column follows by subtracting $2n_Y$ from
$\lfloor(d_F-\pi)/2\rfloor$ or $\lfloor(d_G-\pi)/2\rfloor$.
For example the first entry is $\lfloor(\Delta_F+\eta)/2\rfloor=x$
by \eqref{eq:xygrades}. In the mixed cases $\eta=1$ in $\MM$
and $\eta=\iota$ in $\NN$. In particular for $p=3$ in $\NN$
we have $x=y=(a-1)/2$, $r=s=0$, and
$(n_A,n_B,n_C,n_D)=(0,0,0,1)$.

For a polynomial $p(z)=\sum a_j z^j$ the row $\sum a_j F_j$
has coefficient $p(q^k)$ times the original one at $v^k$.
Call $p$ its symbol. For $\deg p\le f$ the value under $U$
is $a_f U(F_f)$, with the analogous rule for $G$.

\begin{lemma}\label{lem:endpoints}
In \eqref{eq:normalization} the factors $\alpha,\beta$ are bounded.
At the second limit $R,S$ vanish separately on all derivatives of
each row of \eqref{eq:rows} below its endpoint, and
\begin{equation}\label{eq:endpoints}
   U(A_*)=\alpha E,\qquad U(B_*)=v\alpha E,\qquad
   U(C_*+vD_*)=\beta v^\lambda Q .
\end{equation}
\end{lemma}

\begin{proof}
Put $\psi_j=(z^2-1)^j$ temporarily. For a row with prefactor
$\delta^{-d_0}$ cancel the prefactor by multiplying the symbol
by $\delta^{d_0}$. We use
\begin{equation}\label{eq:actions}
 \frac{q^{2k}-1}{\delta}\to k,\qquad
 \frac{q^k-1}{\delta}\to k/2\ \ (k\text{ even}),\qquad
 q^k-1\to-2\ \ (k\text{ odd}).
\end{equation}
On parity $\pi$, multiplication by $k^j$ on the coefficient at
$v^k$ acts on the row in $w$ by $(2w\partial_w+\pi)^j$.
Its highest derivative has factor $2^j w^j$. An index range
with negative upper end is empty throughout.

For equally scaled parities use $\psi_j,z\psi_j$ divided by $\delta^j$
after cancellation of the prefactor. The signs at the two parities
separate the derivatives of order $j$ modulo lower ones. For a
row with the extra $\delta$ on its odd part, use $\psi_j/\delta^j$
and $(z-1)^2\psi_j/\delta^{j+1}$ after the same cancellation. The
first gives just the even part in the limit, the second four
times the odd part, each with the action of $k^j$. For pairs of
equal scale both symbols have degree below the list length when
$j<r$ on $F$ or $j<s$ on $G$. For unequal scales the first symbol
is allowed through $r-1$ on $F$ and $s$ on $G$, the second through
$r-2$ on $F$ and $s-1$ on $G$. For each allowed order these
symbols give rows annihilated by $U$. Modulo lower derivatives
we obtain the single parity derivative times a nonzero monomial
in $v$. Its contractions by both $R$ and $S$ vanish by separation
of parities. This proves the lower vanishings by induction.

At the endpoints the following symbols act directly on
\eqref{eq:normalization}, without any additional factors. Their
limits modulo those lower derivatives follow from \eqref{eq:actions}.
\begin{equation}\label{eq:tops}
\begin{array}{c|c|c}
   &\text{symbol}&\text{limiting row}\\ \hline
 F,\ \eta=0&\psi_r,\ (z-1)^2\psi_{r-1}&v^f A_*,\ v^{f-1}B_*\\
 F,\ \eta=1&\psi_r,\ z\psi_r&
     v^{f-1}(B_*-vA_*)/2,\ v^{f-1}(B_*+vA_*)/2\\
 G,\ \iota=0&\psi_s&v^g(C_*+vD_*)\\
 G,\ \iota=1&(z-1)\psi_s&v^g(C_*+vD_*)
\end{array}
\end{equation}
For example the even coefficients in the last line have action
$k^{s+1}/2$, and the odd coefficients have action $-2k^s$ after
the scalings. All the displayed rows stay bounded before passage
to the limit. The monic symbols of full length give bounded
$\alpha,\beta$ by \eqref{eq:U} and the nonzero limits of the
targets. For odd $f$ the first symbol in its line has degree $f-1$,
so has zero contraction. This gives \eqref{eq:endpoints} in all cases.
\end{proof}

\subsection{Nonvanishing of the two factors}\label{sec:induction}

For $Y$ any of $A,B,C,D$, \eqref{eq:cost} and \eqref{eq:common}
give the following bounds on testing the forms on $Y_*,Y_*'$.
The entries are grades in $v$ less $2\ell$, before extracting
the parity parts.
\begin{equation}\label{eq:testdegrees}
 \begin{array}{c|rr}
    &\MJ&\MW\\\hline
 A&-3&-6+\lambda\\
 B&-1&-4+\lambda\\
 C&-3-2\lambda&-2-\lambda\\
 D&-5-2\lambda&-4-\lambda
 \end{array}
\end{equation}
For example $C$ uses $2n_C+\pi=g$ with $g$ or $g-1$ previous
rows from $G$, so the increments are $2\Delta_G-3$ and
$2\Delta_G-1$. Each further differentiation of both test rows
decreases both bounds by four. These bounds pass to
\eqref{eq:twoforms}, including after division by $\delta$,
since the test rows are polynomials in $w$ and can be used
before taking limits.

For the \emph{derivative induction} let $T=Y^{(j)}$ with $j\ge n_Y$.
If $R,S$ vanish on this row,
then $J_0(T,T')=W_0(T,T')=0$. Indeed the first equation of
\eqref{eq:twoforms} gives a relation between the coprime polynomials
$E,w^\lambda Q$, and the grade of $W_0(T,T')$ is below $\ell$
by \eqref{eq:testdegrees}. In the second equation both displacement
terms now vanish. The grade of $W_1(T,T')$ is at most $\ell-2$,
so \eqref{eq:weights} and \eqref{eq:square} give
\[
                \mom{R(T')^2-wS(T')^2}=0 .
\]
Suppose $R,S$ annihilate all derivatives of $Y$ through order $j$.
Then $R(T'),S(T')$ have grade at most $\ell-1$ by \eqref{eq:rows}
and \eqref{eq:factorial}, since $H+y-2\le\ell-1$. Since the weights
are positive and the nodes negative, both contractions vanish at
every node and hence identically by interpolation. Starting at the
endpoint and using the isometry of $U$, we conclude that a row
annihilated through its endpoint by both $R,S$ must be zero.

If $\alpha=0$ in \eqref{eq:endpoints}, this argument gives
$A=B=0$, contrary to the first unit norm in
\eqref{eq:normalization}. Thus $\alpha\ne0$.

We next show that $W_0=0$. Take on $F$ the monic symbol
\begin{equation}\label{eq:shifted}
   p_f^+(z)=
     \begin{cases}
       z(z-1)(z^2-1)^{r-1}& f=2r,\\
       z(z^2-1)^r& f=2r+1 .
     \end{cases}
\end{equation}
It has zero constant term and gives a bounded row by
\eqref{eq:actions}. The row belongs to the span of $F_1,\ldots,F_f$,
so $\MW$ vanishes on it. Its limiting contraction with $U$ is
$v^f\alpha E\ne0$. Now $v^\lambda W_0$ wedges to zero with
$U(-v)$, by \eqref{eq:wedge} and the defining lists. Since the
form has definite parity, it wedges to zero with $U(v)$ as well.
For the limiting row $Y$ we thus have
$0=(U\wedge v^\lambda W_0)(Y,\cdot,\cdot)=v^{f+\lambda}\alpha E W_0$.
Consequently $W_0=0$, and \eqref{eq:twoforms} becomes
\begin{equation}\label{eq:reduced}
       J_0=-2R\wedge S/E,\qquad
       \wedgeform=E J_1+Q W_1+\gamma K J_0 .
\end{equation}

For the second factor put $\mathcal U(Y)=(R(Y),S(Y))\tp$.
Separating parities in \eqref{eq:endpoints} gives polynomials
$b_1,c_1,d_1$ with
\begin{equation}\label{eq:columns}
 \begin{array}{c|cc|c}
   &\mathcal U(C_*)\tp&\mathcal U(D_*)\tp&\\ \hline
 \OO&(-w d_1,c_1)&(b_1,d_1)& b_1+c_1=\beta Q\\
 \MM,\NN&(c_1,-d_1)&(d_1,b_1)&c_1+w b_1=\beta Q
 \end{array}
\end{equation}
Their respective grades are $\ell-1,\ell-1,\ell-2$ in $\OO$
and $\ell-1,\ell,\ell-1$ in $\MM,\NN$ by \eqref{eq:factorial}
and \eqref{eq:rows}. For $d_1$ in the mixed cases take the smaller
of $H+y-1$ and $H'+x$.

The two columns in \eqref{eq:columns} have determinant zero at each
node of $E$ by \eqref{eq:reduced}. If $\beta=0$, substitution of the
last column of the table gives $b_1=d_1=0$ there since $w_j<0$.
Their grades imply identical vanishing, and then $c_1=0$ as well.
The induction applied to $C,D$ contradicts the other unit norm
in \eqref{eq:normalization}. We have proved $\alpha\beta\ne0$.

Henceforth divide the actual rows $F,G$ by $\alpha,\beta$,
respectively, compensating in $\sigma$ to keep $U$ unchanged.
The scaled rows of \eqref{eq:rows} still have finite limits for
each fixed $\gamma$, since the two factors have nonzero limits.
The forms in \eqref{eq:wedge} are unchanged. We now have
$\alpha=\beta=1$ throughout, and in particular
\begin{equation}\label{eq:AB}
    R(A_*)=S(B_*)=E,\qquad S(A_*)=R(B_*)=0,\qquad
    J_0(A_*,\cdot)=-2S,\quad J_0(B_*,\cdot)=2R .
\end{equation}

\section{Bounds independent of the displacement ratio}\label{sec:bounds}

We now compare the second limits for different finite values of
$\gamma$. The isometry of $U$ is uniform. For the four rows
the normalization \eqref{eq:AB} is at present only a statement
about contractions. To bound the rows themselves we use the
linear weight $P$ from \eqref{eq:weights}.

\subsection{Residues and weighted tests}

First $b_1,c_1,d_1$ in \eqref{eq:columns} are uniformly bounded.
At the nodes of $E$ let $\beta_j,\chi_j,\eta_j$ be the residues
of $b_1/E,c_1/E,d_1/E$, respectively. The vanishing determinant
and the last column of \eqref{eq:columns} give
\begin{equation}\label{eq:residues}
 \begin{array}{c|cc|c}
  \OO &\beta_j\chi_j=-w_j\eta_j^2&
     \beta_j+\chi_j=p_j&\beta_j,\chi_j\ge0\\
  \MM,\NN&\beta_j\chi_j=-\eta_j^2&
     \chi_j+w_j\beta_j=p_j&-\beta_j,\chi_j\ge0 .
 \end{array}
\end{equation}
The signs follow from $p_j>0$ and $w_j<0$. Hence all residues
are bounded. Interpolation gives bounds for $b_1,d_1$, and
\eqref{eq:columns} then bounds $c_1$.

For a derivative $T$ of one of the four rows, at or beyond its
endpoint, we have
\begin{equation}\label{eq:weighted}
     \mom{P\wedgeform(T,T')}=0
     \quad\text{if}\quad
     \deg J_0(T,T')\le\ell-2,\quad\deg W_1(T,T')\le\ell-3 .
\end{equation}
In fact \eqref{eq:reduced} at the nodes and \eqref{eq:kappa} give
the same integral as $Q(PW_1+\kappa\gamma J_0)(T,T')$, which
vanishes by interpolation. By \eqref{eq:testdegrees} the bounds
hold for $A,D$ from the endpoint on, and for $B,C$ above the
endpoint. For $B_*$ we instead have
\begin{equation}\label{eq:Btest}
   \mom{\wedgeform(B_*,B_*')}=2\gamma\mom{K R(B_*')}
\end{equation}
by \eqref{eq:AB} and $\deg W_1(B_*,B_*')\le\ell-2$. For $C_*$
the only contribution to the weighted integral is
$([w]P)[w^{\ell-2}]W_1(C_*,C_*')$.

\subsection{The coefficient at the limiting grade}

We need an estimate linear in the norm of $C$. In type $\OO$ a
factor from the odd part of $U$ will also be needed.
Since $C_*,C_*'$ are polynomials in $w=v^2$, their insertion
commutes with parity extraction. Thus \eqref{eq:boundary-explicit}
uses only $\mathcal M_{W,1-\lambda}/\delta$, bounded after the
first limit by \eqref{eq:smallparts} for fixed $\gamma$.

\begin{lemma}\label{lem:boundary}
With a constant depending only on the dimensions,
\begin{equation}\label{eq:Cbound}
 \big|[w^{\ell-2}]W_1(C_*,C_*')\big|
               \le {\rm const.}\,\norm C\,\norm S^\lambda .
\end{equation}
\end{lemma}

\begin{proof}
Use the actual frames of \eqref{eq:U} after normalization to
$\alpha=\beta=1$. The coefficient is the limit of
$[v^{L-4}]\MW(C_*,C_*')/\delta$.
Indeed for $\OO$ we take the even part, for $\MM,\NN$ the
odd part divided by $v$. The full grade bound is $L-3$ by
\eqref{eq:testdegrees}, so the sum of the selected coefficient
indices must be one below the maximum.

Let $j=d_G-g$, and let $g_k$ denote the coefficient at $v^k$ of
the actual $G$. The maximizing sets of indices on $F,G$ are
\[
 I=\{d_F-f+1,\ldots,d_F\},\qquad
 \{j\}\cup J^+,\quad J^+=\{j+1,\ldots,d_G\}.
\]
Exactly one lowest index decreases by one. If it is on $F$, compare
the resulting coefficient determinant with $[v^{h-1}]U(g_j)$.
Here lowering an index on $G$ would repeat $g_j$. If it is on $G$,
compare with $[v^h]U(g_{j-1})$.

More explicitly, set $J_\omega=\{j-\omega\}\cup J^+$ for $\omega=0,1$ and write
$V_q(J^+)$ for the Vandermonde on the $q^k$, $k\in J^+$ in
increasing index order. Let $T_q(J_\omega)$ have columns indexed by
$k\in J_\omega$ and first $g-1$ rows $q^{rk}$, $1\le r<g$.
Its last two rows for $r=s,s+1$ are
\[
           \boldsymbol 1_{k\equiv\iota\ (2)}
                \prod_{t=0}^{r-1}(\lfloor k/2\rfloor-t) .
\]
The coefficients of $C$ are $a_0\delta^s g_k$ on this parity,
where $a_0=2^s(-2)^\iota$. Multilinear expansion gives
\begin{equation}\label{eq:boundary-explicit}
\begin{split}
 [v^{L-4}]\frac{\MW(C_*,C_*')}{\delta}
  ={}&(-1)^g q^{-\nu}a_0^2\delta^{2s-1}\\
  &{}\times\sum_{\omega=0}^1 q^{\sum I-1+\omega}
    \frac{\det T_q(J_\omega)}{V_q(J^+)}[v^{h-1+\omega}]U(g_{j-\omega}).
\end{split}
\end{equation}
The first-list shifts increase by one from $U$ to $\MW$, accounting
for the power with $\sum I$. Moving the appended coefficient past
the $g$ other $G$ rows gives $(-1)^g$. In particular the comparison
does not divide by a minor of the frame.

In expanding $\det T_q$ along its last two rows we omit two indices
of parity $\iota$ from $J_\omega$. A Vandermonde has order at $q=-1$
equal to the number of pairs of equal parity. The differences of
orders from the denominator in \eqref{eq:boundary-explicit} are
\begin{equation}\label{eq:orders}
 \begin{array}{cc|cc}
   \iota& j\bmod2 &\omega=0&\omega=1\\\hline
   0&0&1-s&3-s\\
   0&1&3-s&1-s\\
   1&1&1-s&4-s
 \end{array}
\end{equation}
when both indices can be chosen. If fewer than two indices of
the required parity are available, the determinant is zero.
Indeed $J^+$ has $s+\iota(j\bmod2)$
even indices. Add $j-\omega$ and remove the two indicated indices, then
sum the binomial coefficients of order two of the two parity counts.
Odd $g$ implies odd $j$ by \eqref{eq:choices}.
For $g=1$ we have $J^+=\{a+1\}$ in type $\NN$ and $\iota=1$.
Neither choice of $J_\omega$ contains two odd indices, so both terms
vanish before division by $\delta$.

For the entries $1-s$ the coefficient $g_{j-\omega}$ is of parity
$\iota$, hence bounded by a constant times $|\delta|^{-s}\norm C$.
The factor $\delta^{2s-1}$ thus suffices. Every other entry leaves
a positive power even with the scale $\delta^{-s-1}$ on the
other parity. These terms tend to zero for each fixed $\gamma$.
In $\OO$, $j=b$ has the parity of $g=a$. Thus only $\omega=0$
can contribute and $h$ is even, so
$[v^{h-1}]U$ is a coefficient of $S$. In the mixed cases all
coefficients of $U$ are bounded by isometry. This proves
\eqref{eq:Cbound}.
\end{proof}

\subsection{From contractions to bounds for the rows}

We apply the derivative induction of Section~\ref{sec:induction}
to normalized rows even if their unscaled coefficients diverge.
The vanishing sums for \eqref{eq:square} follow by dividing
\eqref{eq:weighted}--\eqref{eq:Cbound} by the squared row norm
and passing to the limit. All constants in what follows may depend
on $m,p$.

\begin{lemma}\label{lem:rowbounds}
The second limits satisfy
\begin{equation}\label{eq:rowbounds}
 \begin{gathered}
     \norm A+\norm C+\norm D=O(1),\qquad
                        \norm B=O(1+|\gamma|),\\
     \norm C=O(\norm S)\quad(\OO),\qquad
     \norm D=O(\norm S)\quad(\MM,\NN).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that $A$ or $D$ is unbounded. Divide the row by its
norm and take limits of the unit row and the isometry. By
\eqref{eq:AB}, \eqref{eq:columns} and the residue bounds, both
covectors vanish on the limiting row through its endpoint.
Equation \eqref{eq:weighted}, divided by the squared norm, gives
a positively weighted sum of the squares in \eqref{eq:square}. As in the
induction after \eqref{eq:testdegrees}, \eqref{eq:factorial}
gives vanishing on the next derivative, and then on every
coefficient. This contradicts the unit norm. The same proof applies
to $C$ since the exceptional term in \eqref{eq:Cbound} divided by
$\norm C^2$ tends to zero. If $\norm B/(1+|\gamma|)$ is unbounded,
\eqref{eq:Btest} divided by $\norm B^2$ has right side tending to
zero, and \eqref{eq:weighted} applies from the next order on. This
proves the first line of \eqref{eq:rowbounds}.

For the second line suppose the asserted ratio diverges. Then
$S\to0$. On the unit row the $S$ contraction at the endpoint
tends to zero directly. The $R$ contraction also tends to zero,
since $d_1$ in \eqref{eq:columns} is up to sign the $S$ contraction
of the other bounded row at its endpoint. In $\OO$ the quotient
of \eqref{eq:Cbound} by $\norm C^2$ tends to zero by the extra
factor $\norm S$. Thus the same induction gives a contradiction
in both cases.
\end{proof}

\section{The size of the odd part of the covector}\label{sec:scale}

Suppose now that the data of Proposition~\ref{prop:exclude} exist
along a sequence $|\gamma|\to\infty$. We show that the odd part
$vS$ of $U$ is of order $|\gamma|^{-1}$. The essential evaluation
takes place at the zero of the linear weight $P$, on one side of
all the interpolation nodes.

\subsection{Interpolation outside the nodes}

The values at the roots of $E$ of the polynomial two-form
\begin{equation}\label{eq:combined}
            T=PW_1+\kappa\gamma J_0
\end{equation}
are bounded independently of $\gamma$. Indeed they equal
$P\wedgeform/Q$ by \eqref{eq:reduced} and \eqref{eq:kappa}, and
$R,S$ are bounded. By \eqref{eq:common},
\[
       \deg J_0\le\ell-x-y,\qquad
       \deg W_1\le\ell-x-y-1+\lambda .
\]
Thus $T$ has grade less than $\ell$ except when $\lambda=1$,
$x=0$, $y=1$, that is, type $\OO$ with $a=b$.

Outside this exception, $T$ is bounded in coefficients by
interpolation. At the zero $w_*$ of $P$ we have
$\gamma J_0(w_*)=O(1)$, so $\gamma S(w_*)=O(1)$ by
\eqref{eq:AB} and Lemma~\ref{lem:rowbounds}.
In type $\OO$, the partial fractions of $c_1/E$ have nonnegative
residues by \eqref{eq:residues}, no polynomial part, and all poles
to the right of $-4$. Thus $|c_1(-4)|$ bounds their total mass up
to a fixed factor. The column of $C_*$ in \eqref{eq:columns} and
\eqref{eq:rowbounds} give
\begin{equation}\label{eq:smallc}
         \norm{c_1}\le {\rm const.}\,|c_1(-4)|
                        =O(\norm S/|\gamma|)\qquad(\OO).
\end{equation}
For $\MM,\NN$ use $-b_1/E$, whose poles are all to the left of
$-1/4$. Now the $D_*$ column gives
\begin{equation}\label{eq:smallb}
         \norm{b_1}\le {\rm const.}\,|b_1(-1/4)|
                        =O(\norm S/|\gamma|)\qquad(\MM,\NN).
\end{equation}

\subsection{Equal odd channel counts}

When $a=b$ in $\OO$, interpolation controls $T$ only up to a
constant two-form times $E$. We identify a subspace on which this
extra term vanishes.

\begin{lemma}\label{lem:equal}
Estimate \eqref{eq:smallc} also holds in $\OO$ for $a=b$.
\end{lemma}

\begin{proof}
Here $h=2\ell$ and $H=\ell$. Put
$\rho=[w^\ell]R$ and $T_0=[w^{\ell-1}]W_1$. We claim
\begin{equation}\label{eq:rho}
         \rho\ne0,\qquad \rho\wedge T_0=0,\qquad
                      \rho(C_*)=\rho(D_*)=0 .
\end{equation}
If $\rho=0$, \eqref{eq:factorial} for $A_*$ with grade bound
$\ell-1$ on $R$ contradicts $R(A_*)=E$ since $x=0$.
For the middle identity take the coefficient at $v^{h+2\ell-2}$
in $U_1\wedge\MW=0$, divide by $\delta$ and pass to the first
two limits. Indeed $\MW$ has grade $2\ell-2$ in $v$ and its even
part divided by $\delta$ tends to $W_1$.

The coefficients in $C_*,D_*$ come from $G$ indices $k\ge a$.
For $k>a$ the coefficient $[v^h]U(g_k)$ is zero by repetition
of a top index. At $k=a$ it is a fixed multiple, for each $q$,
of $[v^L]\widetilde W$. The two determinants use exactly the
highest $a$ indices of $F$ and the highest $a+1$ of $G$, with
nonzero Vandermonde factors and $\beta=1$. Since $W=P_{L-1}(v+c)$
has degree below $L$, this coefficient tends to zero at the first
limit. The row scalings in \eqref{eq:rows} involve only constants
at fixed $q$. This proves the last identities in \eqref{eq:rho}
coefficientwise.

Now $T-ET_0$ has grade at most $\ell-1$ and is bounded by its
values at the nodes. Since $\rho\wedge T_0=0$ and $\rho\ne0$,
$T_0$ vanishes on two inputs from $\ker\rho$. At $-4$ the form
$T$ equals $\kappa\gamma J_0$, and
$E J_0(C_*,D_*)=2(b_1c_1+w d_1^2)$ by \eqref{eq:reduced} and
\eqref{eq:columns}. Evaluating $T-ET_0$ on $C_*(-4),D_*(-4)$
and using \eqref{eq:rowbounds} gives
\begin{equation}\label{eq:four}
       |\gamma|\,|b_1(-4)c_1(-4)-4d_1(-4)^2|
                              \le {\rm const.}\,\norm S .
\end{equation}

To control cancellation, let $t_j=4+w_j$ and
$M_0=\max_j(-w_j)<4$. By the grade of $d_1$,
$\sum_j\eta_j=0$. Thus \eqref{eq:residues} and Cauchy--Schwarz give
\[
 16\left(\sum_j\frac{\eta_j}{t_j}\right)^2
  =\left(\sum_j\frac{-w_j\eta_j}{t_j}\right)^2
  \le M_0\left(\sum_j\frac{\beta_j}{t_j}\right)
         \left(\sum_j\frac{\chi_j}{t_j}\right).
\]
It follows that $4d_1(-4)^2\le (M_0/4)b_1(-4)c_1(-4)$.

Finally $|b_1(-4)|$ is bounded away from zero. Otherwise along
a subsequence $b_1\to0$ by the signs of its residues, hence
$d_1\to0$ and $c_1\to Q$. At each node $R\wedge S=0$ and the
$C_*$ column gives $c_1 R=-w_j d_1 S$ there. Thus $R(w_j)\to0$.
In a further limit of $R,S,A$ we would have $R=E\rho$ for a
constant covector $\rho$. Since $r=\lfloor a/2\rfloor\ge1$,
$R(A)=0$ implies that $\rho$ vanishes on every coefficient of
$A$, contradicting $R(A_*)=E$. This proves the lower bound.
Equation \eqref{eq:four} now gives \eqref{eq:smallc} by the same
partial fraction estimate as before.
\end{proof}

\subsection{Bounds at the last scale}

We can now return to the nodes of $E$. In $\OO$, \eqref{eq:smallc}
gives $b_1\to Q$ by \eqref{eq:columns}. At the nodes, for all
sufficiently late members,
\[
   d_1(w_j)^2\le {\rm const.}\,|c_1(w_j)|,\qquad
   S(w_j)=\frac{d_1(w_j)}{b_1(w_j)}R(w_j).
\]
These follow from \eqref{eq:residues} and $R\wedge S=0$ at the nodes.
In $\MM,\NN$, \eqref{eq:smallb} gives $c_1\to Q$ and
\[
   d_1(w_j)^2\le {\rm const.}\,|b_1(w_j)|,\qquad
   S(w_j)=-\frac{d_1(w_j)}{c_1(w_j)}R(w_j).
\]
Since $H'=\ell-y<\ell$, interpolation of $S$ in either case gives
$\norm S^2=O(\norm S/|\gamma|)$. Combining this with $S(B_*)=E$
and \eqref{eq:rowbounds} yields
\begin{equation}\label{eq:sharp}
          \norm S\asymp |\gamma|^{-1},\qquad \norm B\asymp|\gamma| .
\end{equation}
Here the ratios are bounded above and below by positive constants.
In particular $\gamma J_0$ is bounded by \eqref{eq:reduced}.
Evaluating the second equation of \eqref{eq:reduced} at the nodes
now bounds $W_1$ there and hence everywhere in coefficient norm,
since $\deg W_1<\ell$.

\section{Two residue identities at the last scale}\label{sec:moments}

The scale \eqref{eq:sharp} suggests retaining $B/\gamma$ and
$\gamma S$. To compare them at the nodes we need one more covector.
It comes from the first variation of the form obtained by deleting
the last $G$ row.

\subsection{An evaluation of the deleted determinant}\label{sec:insertion}

We now need both parities of the divided form. For fixed finite
$\gamma$ the full $\MW/\delta$ stays bounded
as $q\to-1$ after the first limit. Indeed the part of parity
$1-\lambda$ is bounded by \eqref{eq:smallparts}. If the norm
diverged, division by that norm would give a nonzero limit of
parity $\lambda$. It would wedge to zero with $U(-v)$ and
annihilate the shifted $F$ row of \eqref{eq:shifted}, just as in
the proof that $W_0=0$. Reflection and \eqref{eq:AB} give the
same contradiction. Denote a subsequential limit by $\mathcal M$.
Thus $W_1$ is its even part in $\OO$, its odd part divided by $v$
in $\MM,\NN$. Only $W_1$ needs the uniform bound in $\gamma$
proved in Section~\ref{sec:scale}.

Set $D_-=D^{(s+\iota-1)}$ and, when $g\ge2$, $C_-=C^{(s-1)}$.
Of these two derivatives we need $D_-$ in the mixed cases and
$C_-$ in type $\OO$. In particular, when $g=1$ we use $D_-=D$.

\begin{lemma}\label{lem:insert}
We have
\begin{equation}\label{eq:insert}
 \begin{aligned}
   \mathcal M(B_*+vA_*,\cdot)&=0,\qquad
   \mathcal M(D_-,\cdot)=R-vS,\\
   \mathcal M(C_-,\cdot)&=v(R-vS)\qquad(g\ge2).
 \end{aligned}
\end{equation}
The form also vanishes on derivatives of $C$ of orders $0\le j<s-1$
and of $D$ of orders $0\le j<s+\iota-1$.
\end{lemma}

\begin{proof}
The defining lists of $\MW$ include shifts $1,\ldots,f$ of $F$
and $1,\ldots,g-1$ of $G$. For lower derivatives use the symbols
from Lemma~\ref{lem:endpoints} multiplied by $z$. On equal scales
these are $z\psi_j,z^2\psi_j$ with $\psi_j=(z^2-1)^j$ and the
same powers of $\delta$ as there. They separate the two derivatives
for $j<r$ on odd $f$, $j<s-1$ on even $g$. On unequal scales
$z\psi_j$ isolates the even derivative for $j<r$ on even $f$,
$j<s$ on odd $g$. The symbol $z(z-1)^2\psi_j$ isolates the odd one
for $j<r-1$ or $j<s-1$, respectively. All degrees lie in the
stated shift ranges. Thus $\mathcal M$ vanishes on the lower
derivatives of $A,B$ and the indicated lower derivatives of $C,D$.

For $p_g^+$ use \eqref{eq:shifted} with $g$ in place of $f$
and $s$ in place of $r$.
On $G$ let $V$ be the row given by $\delta p_g^+$. Then
$U_1(V)=0$, $\MJ(V,\cdot)=0$ and
$U(V)=\delta v^g\widetilde W$. Hence \eqref{eq:wedge} gives
the exact identity
\begin{equation}\label{eq:V}
                    (\MW/\delta)(V,\cdot)=v^{g-1}U_1 .
\end{equation}
The required limiting rows, modulo the lower derivatives just
listed, follow from \eqref{eq:actions}.
\begin{equation}\label{eq:shifttable}
\begin{array}{c|c|c}
     &\text{symbol on the scaled row}&\text{limiting row}\\ \hline
 F&p_f^+&v^{f-1}(B_*+vA_*)/2\\
 G,\ \iota=0&\delta z\psi_{s-1}& v^{g-2}(C_--vD_-)/2\\
 G,\ \iota=1,\ s\ge1&\delta z(z-1)\psi_{s-1}&-v^{g-2}(C_--vD_-)/2\\
 G&\delta p_g^+&v^{g-1}D_-
\end{array}
\end{equation}
For $\delta p_g^+$ in \eqref{eq:shifttable}, even $g$ leaves
only the odd coefficients with
action $2k^{s-1}$ at exponent $k$. Odd $g$ leaves only the even
coefficients with action $k^s$. The other symbols in \eqref{eq:shifttable} use only
the defining lists of $\MW$, so their rows are annihilated by
$\MW/\delta$. This gives the first identity of \eqref{eq:insert}
and, for $g\ge2$, $\mathcal M(C_-,\cdot)=v\mathcal M(D_-,\cdot)$.
The limit in \eqref{eq:V} gives $\mathcal M(D_-,\cdot)=R-vS$.
In particular for $g=1$ we have $p_g^+=z$ and
$V=\delta G(qv)\to Z_\epar=D$.
\end{proof}

Define
\begin{equation}\label{eq:Z0}
                    Z_0=W_1(B_*,\cdot)/w^\lambda .
\end{equation}
This is polynomial. In $\OO$ the factor $w$ follows by taking
even parts of $\mathcal M(B_*,\cdot)=-v\mathcal M(A_*,\cdot)$.
Since $(R-vS)(B_*)=-vE$, \eqref{eq:insert} gives
$\mathcal M(B_*,D_-)=vE$ and, when $g\ge2$,
$\mathcal M(B_*,C_-)=wE$. Taking the appropriate parity gives
\begin{equation}\label{eq:Zvalues}
 \begin{array}{c|c|c}
    &\text{evaluation}&\text{row annihilated by $Z_0$ below its endpoint}\\\hline
    \OO& Z_0(C_-)=E&D\\
    \MM,\NN& Z_0(D_-)=E&C .
 \end{array}
\end{equation}
Indeed the other evaluation is zero when defined, and lower
derivatives are covered by Lemma~\ref{lem:insert}. For $g=1$ the
endpoint of $C$ has order zero.

For one input $B_*$ on $\MW$, the grade bound in $v$ is
$w_0+d_F-f-(f-1)=2\ell-x-y-1+\lambda$ by
\eqref{eq:common}. Extracting the parity part and using the $B$
line of \eqref{eq:testdegrees} for two inputs gives
\begin{equation}\label{eq:Zgrades}
 \begin{array}{c|cc}
  &\deg Z_0\ \text{at most}&\deg Z_0(B_*')\ \text{at most}\\\hline
   \OO&\ell-x-2&\ell-3\\
   \MM,\NN&\ell-y-1&\ell-3 .
 \end{array}
\end{equation}
By \eqref{eq:Zvalues}, \eqref{eq:factorial} and \eqref{eq:rows},
\begin{equation}\label{eq:extra}
  \deg Z_0(D_*)\le\ell-3\quad(\OO),\qquad
  \deg Z_0(C_*)\le\ell-y-1+x\quad(\MM,\NN).
\end{equation}

\subsection{Passage to the last limit}

By \eqref{eq:rowbounds}, \eqref{eq:sharp} and boundedness of $W_1$
we can take limits along $|\gamma|\to\infty$ as follows.
\begin{equation}\label{eq:last}
 \begin{split}
   (R,\gamma S,B/\gamma,Z_0/\gamma)&\longrightarrow
                       (R,\hatS,\hatB,Z),\\
   (\gamma C,D)&\longrightarrow(\hatC,D)\qquad(\OO),\\
   (C,\gamma D)&\longrightarrow(C,\hatD)\qquad(\MM,\NN).
 \end{split}
\end{equation}
Since the unscaled $S$ tends to zero, $R$ alone is an isometry.
Let $Y_0=D_*$ in $\OO$ and $Y_0=C_*$ in $\MM,\NN$. Equations
\eqref{eq:AB}, \eqref{eq:columns}, \eqref{eq:smallc},
\eqref{eq:smallb} and \eqref{eq:Zvalues} give
\begin{equation}\label{eq:lastvalues}
 \begin{gathered}
 R(Y_0)=Q,\qquad R(\hatB_*)=0,\qquad \hatS(\hatB_*)=E,\\
             Z(\hatC_-)=E\quad(\OO),\qquad
             Z(\hatD_-)=E\quad(\MM,\NN).
 \end{gathered}
\end{equation}
In particular $Z$ is nonzero of grade less than $\ell$.

Evaluate the second equation of \eqref{eq:reduced} on $B_*/\gamma$
in the first slot at a node $w_j$ and take the limits
\eqref{eq:last}. On the right use $J_0(B_*,\cdot)=2R$. On the
left use $R'(\hatB_*)=-R(\hatB_*')$ and the vanishing of the
unscaled $S$. We obtain at $w_j$
\begin{equation}\label{eq:lastnode}
          R(\hatB_*')R=w_j^\lambda Q Z+2K R .
\end{equation}
Here $R(w_j)\ne0$ since $R(Y_0)=Q$ and $Q(w_j)\ne0$.
Write $Z(w_j)=z_j R(w_j)$ and
$b_j=R(\hatB_*')(w_j)/E'(w_j)$. All these scalars are real.
By \eqref{eq:nodes} and \eqref{eq:lastnode},
\begin{equation}\label{eq:bz}
           b_j=\begin{cases}
              4+w_j p_j z_j &(\OO),\\
              -4w_j+p_j z_j &(\MM,\NN).
           \end{cases}
\end{equation}

\subsection{The two moments and the extra coefficient at infinity}

By \eqref{eq:Zgrades}, the rational function $Z(\hatB_*')/E$
is $O(w^{-3})$ at infinity. Its residues at $w_j$ are $b_jz_j$.
Expansion in partial fractions therefore gives the two identities
\begin{equation}\label{eq:moments}
                \sum_j b_jz_j=\sum_j w_j b_jz_j=0 .
\end{equation}
We combine them with one further coefficient at infinity.

In $\OO$, the first bound of \eqref{eq:extra} gives
$\sum_j p_jz_j=0$ from $Z(D_*)/E$. Consequently
\[
  0=\sum_j(w_j+4)b_jz_j=\sum_j(w_j+4)w_jp_jz_j^2
\]
by \eqref{eq:bz} and $p_j=(w_j+4)/(L+1)$. Every coefficient
of $z_j^2$ is strictly negative. Hence $Z$ vanishes at all
$\ell$ nodes, contradicting \eqref{eq:lastvalues} and its grade.

In $\MM,\NN$ with even $h$ we have $y=x+1$. Now
\eqref{eq:extra} gives $\sum_j p_jz_j=0$ from $Z(C_*)/E$.
Since $p_j=w_j(1+4w_j)/L$, we get
\[
  0=\sum_j(1+4w_j)b_jz_j=\sum_j(1+4w_j)p_jz_j^2 .
\]
All $w_j<-1/4$, yielding the same contradiction.

In $\MM,\NN$ with odd $h$ we have $x=y$. The covector $R$
annihilates the derivatives of $\hatB$ through its endpoint by
Lemma~\ref{lem:endpoints} and \eqref{eq:lastvalues}. Hence
\eqref{eq:factorial} gives
$\deg R(\hatB_*')\le H+y-2=\ell-2$. Thus $\sum_j b_j=0$.
Substitution in \eqref{eq:moments} gives
\[
 0=\sum_j(1+4w_j)b_jz_j
       =L\sum_j b_j(b_j+4w_j)/w_j=L\sum_j b_j^2/w_j .
\]
Every $b_j=0$ and $R(\hatB_*')=0$ by interpolation. The weighted
identity \eqref{eq:weighted} applies to the $B$ row starting one
order above its endpoint. Dividing it by $\gamma^2$ before the
last limit gives the same identity on $\hatB$ with $S=0$.
Starting at $\hatB_*'$, the derivative induction of
Section~\ref{sec:induction} with \eqref{eq:square} and
\eqref{eq:factorial} gives vanishing of every coefficient
under $R$. Since $R$ is isometric, this implies $\hatB=0$,
contrary to $\hatS(\hatB_*)=E$. This completes the proof of
Proposition~\ref{prop:exclude}.

\subsection{Conclusion for the dilation construction}

We can now make the successive parameter choices in
Construction~\ref{con:main}.

\begin{proposition}\label{prop:dilation}
Under \eqref{eq:dimensions}, allow all $a,b$ for $e=0$.
For $e=1$ assume either that $a$ is odd and $b$ is even or
that $2\le a\le b$ and $a\equiv b\pmod2$.
Then Construction~\ref{con:main} satisfies
\eqref{eq:missing} for suitable $(\theta,c)$ and all sufficiently
small $\eps>0$.
\end{proposition}

\begin{proof}
When $e=0$ with $a$ even or $e=1$ with $a$ odd and $b$ even,
use Proposition~\ref{prop:centered} with $c=0$. In the other
cases choose $\gamma$ outside the bounded set in
Proposition~\ref{prop:exclude}. With $\theta$ as in \eqref{eq:choices}
and $c=\gamma(q^2-1)$, the changes of lists in
Section~\ref{sec:displacement} exclude \eqref{eq:adj} for all $q<0$
sufficiently close to $-1$, $q\ne-1$. In either case fix the dilation
close enough to reflection for Proposition~\ref{prop:reduction}
to apply. Failure of \eqref{eq:missing} along any sequence
$\eps\downarrow0$ would then imply \eqref{eq:adj}.
\end{proof}

\section{Three outputs and two reflected rows}\label{sec:three}

The remaining pairs have $m=3$ and $p\equiv3\pmod4$. In
\eqref{eq:dimensions} these have $a=1$ and odd $b$. The two lists
would have $f=g=1$ in the odd case of \eqref{eq:choices}, whereas
the evaluation on $C_-$ in \eqref{eq:Zvalues} requires $g\ge2$.
We instead use the reflected rows of \cite[Sections~7--10]{Lu}.
Their normal vector satisfies a three-dimensional version of the
derivative test \eqref{eq:square}. When the normal tends to zero,
a perturbation with simple poles gives a second test, this time
on the roots of two polynomials.

It is convenient to exclude constants first. Reversing in grade
$n$ will then give \eqref{eq:missing}.

\begin{proposition}\label{thm:reflection}
For $p\equiv3\pmod4$ there is a $3\times(p+3)$ matrix $R(t)$
over $\R(t)$ with polynomial maximal minors of grade $3p$ such that
$\det(R(t)X)$ is nonconstant for every real three-frame $X$.
\end{proposition}

Throughout Sections~\ref{sec:three}--\ref{sec:roots} write
\[
       p=2d-1,\qquad d\ \text{even},\qquad
       L=3d-2,\qquad J_*=L/2,\qquad n=3p=2L+1.
\]
A frame in $\V_d\oplus \V_d$ consists of a pair $F,G$ of rows of
three polynomials, with the three columns of the stacked coefficient
matrix independent. For a function $f$ of $t$ put $f_\lambda(t)=f(\lambda t)$.
We take $\lambda$ real and negative, close to $-1$ but distinct from it.
Use $v=t^2$ and the polynomials of \eqref{eq:Chebyshev}, writing
$\widehat S_i=S_i(v+3)$. Set
\begin{equation}\label{eq:data}
 E=\widehat S_{J_*},\quad Q=\widehat S_{J_*-1},\quad
 A=-\widehat S_{J_*-2}+\mu t Q,\quad B=Q-\mu t E .
\end{equation}
Take $\mu=S_{J_*}(3)$. This choice will be used in Section~\ref{sec:finite}.
By the recurrence,
\begin{equation}\label{eq:bezout}
 AE+BQ=Q^2-\widehat S_{J_*-2}E=1.
\end{equation}
The degrees of $E,Q,B$ are $L,L-2,L+1$, respectively.
Since $A,B$ are coprime and $\deg B>L$, the map
$(Y_1,Y_2)\mapsto AY_1+BY_2$ from $\V_L^2$ to $\V_n$ is injective,
hence bijective by dimension.

\subsection{A normal vector near reflection}

For $H=F\times G$ we have $H\cdot F_\lambda/t,H\cdot G_\lambda/t\in \V_L$.
The determinants vanish at zero before division by $t$, and the
coefficient of degree $3d$ vanishes by a repeated row. If the image
of this pair under the bijection is constant, the pair must be
$c(E,Q)$. The vector triple product then gives
\[
          H\times H_\lambda/t=c(QF_\lambda-EG_\lambda).
\]
We need the following version in which the normal may arise as a
limit after rescaling.

\begin{lemma}\label{lem:normal}
For $\lambda\ne-1$ sufficiently close to $-1$, no real frame
$F,G$, nonzero $U\in \V_{2d}^3$ and $\kappa\in\R$ satisfy
\begin{equation}\label{eq:normal}
 U\cdot F=U\cdot G=0,\qquad
 U\times U_\lambda/t=\kappa(Q F_\lambda-E G_\lambda).
\end{equation}
\end{lemma}

\begin{proof}
Suppose there are solutions along $\lambda\to-1$. A constant right
basis change of the frame and the inverse transpose change of $U$
preserve the equations after adjusting $\kappa$. We may use
orthonormal coefficient frames and normalize $U$ separately to norm
one. The map $(F,G)\mapsto Q F_\lambda-E G_\lambda$ is injective even
at $-1$, by \eqref{eq:bezout} and $\deg E>d$. Thus $\kappa$ is bounded.
Pass to coefficient limits, with the same notation for limiting rows
when there is no ambiguity.

Write $U=I(v)+tJ(v)$ and $F=F_e(v)+tF_o(v)$, and decompose $G$
in the same way. In the limit each of $F_e,F_o,G_e,G_o$ is
perpendicular to both $I$ and $J$. Indeed, if the limit of
$\kappa$ is nonzero, the left side of the second equation in
\eqref{eq:normal} becomes even. By injectivity the odd parts of $F,G$
vanish, so we can separate the first two identities by parity.
If $\kappa\to0$, then $I\times J=0$ in the limit. Over $\R(v)$
the nonzero one of these rows spans both, and perpendicularity
follows again by separation of the even and odd parts.

Before passage to the limit put $q=\lambda^2$. The odd part of
$U\times U_\lambda/t$, divided by $t$, equals
\[
 \frac{I(v)\times I(qv)+\lambda v J(v)\times J(qv)}{v}.
\]
By \eqref{eq:normal} it is orthogonal componentwise to $\V_{d-2}$
for the translate of $\nu_{\rm sc}$ in \eqref{eq:Chebyshev} to $-5<v<-1$. Indeed
$\deg_v F_o,\deg_v G_o\le d/2-1$ and $(d-2)+(d/2-1)<J_*-1$.
Both cross products vanish at $q=1$ for each choice of coefficients.
Dividing by $q-1$ and taking limits therefore gives
\begin{equation}\label{eq:normalmoment}
          I\times I'-vJ\times J'\ \perp\ \V_{d-2},
\end{equation}
where the derivatives are in $v$.

For a row $D$ of degree at most $d/2$ perpendicular to $I,J$,
the test $D\times D'$ has degree at most $d-2$. The integrand
in \eqref{eq:normalmoment} is then
\[
           (I\cdot D')^2-v(J\cdot D')^2.
\]
Here we differentiated $I\cdot D=J\cdot D=0$. Since $v<0$, the
two scalar products vanish identically. The same test applies
successively to the derivatives of $D$. Starting with the highest
nonzero derivative and descending, we find that $I,J$ are
perpendicular to every coefficient vector of $D$.
The coefficient vectors of $F_e,F_o,G_e,G_o$ span $\R^3$,
contrary to the normalization of $U$.
\end{proof}

\subsection{The deformation and its polynomial minors}

Fix $\lambda$ as in Lemma~\ref{lem:normal}. If $F\times G=0$,
the undeformed determinant vanishes. To control such frames choose
at least $8d$ distinct positive real nodes $z_i$ with nonzero real
weights $\xi_i$. Their precise choice will be made in
Section~\ref{sec:charts}. Write $\omega=(A,B)$ and
$\omega^\perp=(B,-A)\tp$.

\begin{construction}\label{con:residues}
For small real $s$ define the two-row operator $\mathcal R$
on $\V_d\oplus \V_d$ by the equations
\begin{equation}\label{eq:resdef}
 \mathcal R(t)=\binom{F(t)}{G(t)}
     -s\sum_i\frac{\xi_i}{t-z_i}
        \omega^\perp(z_i/\lambda)\,\omega(z_i)\mathcal R(\lambda z_i).
\end{equation}
Here and below, formulas on $F,G$ give the action column by column.
Take for $R(t)$ the three rows of the stack
\[
       \begin{pmatrix}\mathcal R(t)\\ \omega(t)\mathcal R(\lambda t)/t\end{pmatrix}.
\]
\end{construction}

The equations obtained by evaluating at all $\lambda z_i$ form a real
linear system with identity matrix at $s=0$, since the evaluation
points avoid the poles. Hence the operators in \eqref{eq:resdef}
exist uniquely and are analytic in $s$ near zero. Denote the two
rows of $\mathcal R$ on a frame by $R_1,R_2$ and put
\begin{equation}\label{eq:pair-response}
   H=R_1\times R_2,\qquad
   \mathbf Y=\mathcal R_\lambda H\tp/t,\qquad
   \det(R(t)X)=\omega\mathbf Y .
\end{equation}
At $t=0$ the numerator of $\mathbf Y$ vanishes, and at infinity
$\mathbf Y=O(t^L)$ by the leading row cancellation used before
Lemma~\ref{lem:normal}. At $z_i$ both residue rows of $\mathcal R$
are proportional to $\ell_i=\omega(z_i)\mathcal R(\lambda z_i)$.
Thus $H$ has at most a simple pole, with residue perpendicular to
$\ell_i$. At $z_i/\lambda$ the residue of $\mathcal R_\lambda$
is the product of $\omega^\perp(z_i/\lambda)$ and a row,
and left multiplication by $\omega$ cancels the pole. At $z_i$ itself, $\omega(t)\mathcal R(\lambda t)$ evaluates
to $\ell_i$ and hence annihilates the residue of $H$.
Consequently
$\omega\mathbf Y$ is a polynomial of degree at most $2L+1=n$.
This applies in particular to all maximal minors.

\subsection{The scale of a possible solution}\label{sec:constant-limit}

Suppose there are orthonormal frames with $\omega\mathbf Y=c$ constant
along a sequence $s\downarrow0$. The scalar $c$ may vary and may be
zero. Pass to a limiting frame. By Lemma~\ref{lem:normal} and the
bijection after \eqref{eq:bezout} the limit satisfies $F\times G=0$.
By cancelling common factors we can write it as
\begin{equation}\label{eq:hkp}
 (F,G)=(hP,kP),\qquad d_P=\deg P\ge2,\quad \ell=d-d_P,\quad
 h,k\in \V_\ell .
\end{equation}
Here $P$ is a primitive polynomial row (entries of gcd one) with three independent
entries, and $h,k$ are not both zero. Define
\begin{equation}\label{eq:pairlim}
 \begin{aligned}
 V&=P\times P_\lambda/t,&
 W&=\det(P,P_\lambda,P_{\lambda^2})/t^3,\\
 D&=A h_\lambda+B k_\lambda,& Y&=Q h_\lambda-E k_\lambda .
 \end{aligned}
\end{equation}
In particular $D,Y$ are nonzero by coprimeness and the degree bounds.
The three independent entries of $P$ have a basis with distinct
lowest degrees. The leading determinant at zero in this basis contains
the Vandermonde of the corresponding powers of $\lambda$. These
powers are distinct since $\lambda<0$ and $\lambda\ne-1$. Thus $W$
and $V$ are nonzero. The sum of three distinct lowest degrees is at
least three, and using a basis of distinct highest degrees gives
$\deg W\le3d_P-6$. Similarly $\deg V\le2d_P-2$.

We compare the leading term of the normal with the next order of the determinant.

\begin{lemma}\label{lem:scalar}
For the limits \eqref{eq:hkp}--\eqref{eq:pairlim} of the sequence
in Section~\ref{sec:constant-limit} with $\omega\mathbf Y$ constant
in $t$, there exist real rational functions $w,Z$ and a real scalar
$\beta$ such that
\begin{equation}\label{eq:scalar}
   U=wV\ne0,\qquad ww_\lambda W/\lambda=\beta Y-ZD .
\end{equation}
The only possible finite poles of $U$ are simple poles at the $z_i$,
and $U=O(t^{2d})$ at infinity. The function $Z$ tends to zero at
infinity and has at most simple poles at $z_i,z_i/\lambda$.
The residues are
\begin{equation}\label{eq:pair-residues}
\begin{aligned}
 \res_{z_i}U&=\xi_i z_i D(z_i)D(z_i/\lambda)V(z_i),\\
 \res_{z_i}Z&=-\xi_i D(z_i/\lambda)\,U(\lambda z_i)\cdot P(z_i)/z_i,\\
 \res_{z_i/\lambda}Z&=-\xi_i D(z_i)\,U(z_i/\lambda)\cdot P(\lambda z_i)/z_i .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
All coefficient estimates for rational functions use fixed common
denominators and bounded numerator degrees. Let $\tau$ be the
coefficient norm of $H$ after multiplication by $\prod_i(t-z_i)$.
It tends to zero. Denoting by $\mathcal R_i^*$ the regular part at
$z_i$, we obtain
\[
 \res_{z_i}H=-s\xi_i\ell_i\times[\omega(z_i/\lambda)\mathcal R_i^*].
\]
After division by $s$ the limit is the first right side of
\eqref{eq:pair-residues}. At least one of these vectors is nonzero,
since the nonzero triple $tD(t)D(t/\lambda)V(t)$ has degree at most
$1+2(L+1+\ell)+2d_P-2=8d-3$. Hence $\tau\ge c_0s$ for some $c_0>0$.

By \eqref{eq:bezout} and $\omega\mathbf Y=c$ write
\[
        \mathbf Y=c(E,Q)\tp+\omega^\perp Z_s .
\]
Coprimeness of $A,B$ excludes poles of $Z_s$ outside the two lists,
and $\deg B=L+1$ gives $Z_s=O(1/t)$ at infinity. Direct substitution
in \eqref{eq:pair-response} gives
\begin{equation}\label{eq:Zs}
\begin{aligned}
 \res_{z_i}Z_s&=-s\xi_i H(\lambda z_i)\cdot
                 [\omega(z_i/\lambda)\mathcal R_i^*]/z_i,\\
 \res_{z_i/\lambda}Z_s&=-s\xi_i H(z_i/\lambda)\cdot\ell_i/z_i .
\end{aligned}
\end{equation}
Indeed for any row $T$ we have
$\mathcal R(\lambda z_i)(\ell_i\times T)\tp
 =\omega^\perp(z_i)(H(\lambda z_i)\cdot T)$.
At the other pole the residue factor $1/\lambda$ from changing the
argument combines with $1/t$ to give $1/z_i$. Thus $Z_s=O(s\tau)$.

The vector triple product now gives
\begin{equation}\label{eq:rationalcross}
 H\times H_\lambda/t
   =c[Q(R_1)_\lambda-E(R_2)_\lambda]-Z_s\,\omega\mathcal R_\lambda .
\end{equation}
The coefficient of $c$ tends to $YP_\lambda\ne0$. Consequently
$c=O(\tau^2)$, since $s=O(\tau)$. If $\tau/s$ tends to infinity
along a subsequence, the residues of $H/\tau$ tend to zero. Its
nonzero limit along a further subsequence is then polynomial of
degree at most $2d$. This limit is perpendicular to $F,G$ in
\eqref{eq:hkp}. Dividing \eqref{eq:rationalcross} by $\tau^2$ gives
\eqref{eq:normal} in the limit, contradicting Lemma~\ref{lem:normal}.

Hence $\tau$ is bounded above and below by positive multiples of $s$.
Pass to limits $H/s\to U\ne0$, $c/s^2\to\beta$, $Z_s/s^2\to Z$.
The residue calculations give \eqref{eq:pair-residues}. We have
$\mathcal R H\tp=0$ and $\mathbf Y=O(s^2)$, so $U$ is perpendicular
to $P$ and $P_\lambda$. It follows that $U=wV$ over $\R(t)$.
Since $V\times V_\lambda/t=W P_\lambda/\lambda$, division of
\eqref{eq:rationalcross} by $s^2$ and cancellation of $P_\lambda$
give \eqref{eq:scalar}.
\end{proof}

\section{Divisibility at finite points and at infinity}\label{sec:charts}

We choose the poles in \eqref{eq:resdef} so that they tend to infinity.
We will obtain two polynomial consequences of Lemma~\ref{lem:scalar}.
One can be studied by integration on a fixed interval. The other
will control roots that diverge with the poles.

\subsection{The choice of residues}

Let $\Mcal$ be a real linear functional on $\V_{40d}$ satisfying
\begin{equation}\label{eq:positiveM}
      \Mcal\big(q(y)q(-y)\big)>0
            \qquad (0\ne q\in \V_{10d}).
\end{equation}
This is an open condition by compactness on the unit sphere.
For existence, sum the evaluations at more than $10d$ distinct
purely imaginary arguments in conjugate pairs. Each pair contributes
a squared absolute value twice. In Section~\ref{sec:roots} we will
exclude finitely many proper algebraic subsets of the space of
functionals. We may do so within this nonempty real open set.

Fix $40d+2$ distinct positive $y_i$. We can write
$\Mcal(q)=\sum_i\chi_i q(y_i)$ with every $\chi_i$ real and nonzero.
Indeed the evaluations span the dual even after any one deletion,
by Vandermonde interpolation. Thus in the affine space of solutions
no coordinate vanishes identically. With $\rho>0$ small take
\begin{equation}\label{eq:pair-nodes}
       K_0=6d-5,\qquad x_i=\rho y_i,\qquad
       z_i=1/x_i,\qquad \xi_i=-x_i^{K_0}\chi_i .
\end{equation}
If Proposition~\ref{thm:reflection} fails, Lemma~\ref{lem:scalar} applies
for every fixed such $\rho$ and every admissible $\lambda$, by first
letting $s\downarrow0$. We shall take limits as $\lambda\to-1$
at fixed $\rho$, then as $\rho\downarrow0$.

\subsection{Cancellation of common factors}

We homogenize in the stated grades, including zeros at infinity.
In the following sections a bar denotes reversal, so
$\bar f(x)=x^j f(1/x)$ for $f$ of grade $j$.
For \eqref{eq:pairlim} we assign grades according to the table
\[
       d_D=L+1+\ell,\qquad
  \begin{array}{c|cccc}
        &D&Y&V&W\\ \hline
  \text{grade}&d_D&d_D-1&2d_P-2&3d_P-6.
  \end{array}
\]
Let $C$ be the homogeneous gcd of the entries of $V$ and let $g$
be its grade. Then
\begin{equation}\label{eq:pair-common}
 V=CV_0,\qquad W=C C_\lambda W_0,\qquad
 j=3d_P-6-2g\ge0 ,
\end{equation}
where $W_0$ has grade $j$. Indeed $V_0$ has no common finite root
and its maximum degree is $2d_P-2-g$. The identity
$V\times V_\lambda/t=W P_\lambda/\lambda$ gives the factorization
of $W$ at finite roots by primitivity of $P_\lambda$.
At infinity $V_0\times V_{0,\lambda}/t$ has degree at most
$2(2d_P-2-g)-2$ by cancellation of the leading term. As $\deg P=d_P$,
this gives the claimed grade of $W_0$.

Set $f=Cw$ and $s_0=2\ell+2+g$. Since $U=fV_0$, the scalar $f$
has growth $O(t^{s_0})$ at infinity and only possible simple poles
at the $z_i$. By \eqref{eq:pair-residues},
\[
      \res_{z_i}f=\xi_i z_i C(z_i)D(z_i)D(z_i/\lambda).
\]
Subtracting these principal parts with polynomial multipliers gives
a polynomial $u$ defined by
\begin{equation}\label{eq:udef}
 r_0(t)=\sum_i\frac{\xi_i z_i}{t-z_i},\qquad
 u=f-r_0 C D D_{1/\lambda}.
\end{equation}
We first claim
\begin{equation}\label{eq:finitechart}
                 D\mid u u_\lambda W_0/\lambda-\beta Y .
\end{equation}
Indeed by \eqref{eq:scalar}, $ff_\lambda W_0/\lambda=\beta Y-ZD$.
After division by $D$, the difference of the two products is
\begin{equation}\label{eq:correction}
 \frac{(ff_\lambda-uu_\lambda)W_0}{\lambda D}
  =\frac{W_0}{\lambda}
   \big(CD_{1/\lambda}r_0 f_\lambda+
          u C_\lambda D_\lambda(r_0)_\lambda\big).
\end{equation}
At $z_i$ only the first summand has a possible pole. At $z_i/\lambda$
use the equivalent expansion with $f_\lambda,u$ replaced by
$u_\lambda,f$, respectively, so that only the second summand
can have a pole. Using
\[
 V_0\cdot P_{\lambda^2}=t^2 C_\lambda W_0,\qquad
 V_{0,\lambda}\cdot P=t^2 C W_0/\lambda
\]
in \eqref{eq:pair-residues} shows that the residues in \eqref{eq:correction}
are the negatives of those of $Z$. Thus their sum is polynomial.
This proves \eqref{eq:finitechart}, including multiplicities when
$D$ vanishes at a pole.

We may now normalize $C,W_0,(h,k)$ independently to coefficient
norm one. If their respective multipliers are $c_1,c_2,c_3$, the
scalar relations are preserved by multiplying $f,u$ by $c_1c_3^2$
and $\beta,Z$ by $c_1^2 c_2 c_3^3$. In what follows we use these
normalized scalar data.

\subsection{The reversed equation}

For $x=1/t$, write $\bar f=x^{s_0}f(1/x)$ and
\[
            \mathcal H(x)=\bar C(x)\bar D(x)\bar D(\lambda x).
\]
Using \eqref{eq:pair-nodes} and $s_0+1-g-2d_D=-K_0$ in the residues of
$f$ gives
\begin{equation}\label{eq:reversal}
 \lambda^{d_D}\bar f(x)=\pi(x)+\sum_i\chi_i\frac{\mathcal H(x_i)}{x-x_i},
 \qquad
 \Pi(x)=\pi(x)+\sum_i\chi_i\frac{\mathcal H(x_i)-\mathcal H(x)}{x-x_i}.
\end{equation}
Here $\pi$ is the polynomial part, of degree at most $s_0$ by
regularity of $f$ at $t=0$. Our second divisibility is
\begin{equation}\label{eq:infinitychart}
 \bar D(x)\mid
 \lambda^{s_0-1-2d_D}\Pi(x)\Pi(x/\lambda)\bar W_0(x)-\beta\bar Y(x).
\end{equation}
At zero, reverse $ff_\lambda W_0/\lambda=\beta Y-ZD$ using
$2s_0+j=d_D-1$. The factor $Z(1/x)/x$ is regular there. Replacing
$\lambda^{d_D}\bar f$ by $\Pi$ changes it by a multiple of $\bar D$
regular at zero, and the same holds at the argument $x/\lambda$.
At nonzero $x$, \eqref{eq:udef} gives
\begin{equation}\label{eq:ureverse}
 x^{s_0}\lambda^{d_D} u(1/x)=\pi(x)+
   \sum_i\chi_i\frac{\mathcal H(x_i)-(x_i/x)^{K_0}\mathcal H(x)}{x-x_i}.
\end{equation}
Its difference from $\Pi$ is a multiple of $\mathcal H$ with multiplier
regular away from zero, including at $x_i$. Reversing
\eqref{eq:finitechart} thus gives \eqref{eq:infinitychart}
at all the remaining points, again with multiplicities.

We record the high coefficients in \eqref{eq:ureverse}. Write
$\mathcal H_{\le k}$ for truncation to degree $k$. Then
\begin{equation}\label{eq:pair-high}
 b_i=[t^{s_0+i}]\lambda^{d_D} u
   =\sum_\nu\chi_\nu x_\nu^{i-1}\mathcal H_{\le K_0-i}(x_\nu)
              \qquad (1\le i\le K_0).
\end{equation}
There are no higher powers. For a monomial $\mathcal H(x)=x^j$
with $j<K_0$, the fraction for the node $x_\nu$ in
\eqref{eq:ureverse} equals
$\sum_{i=1}^{K_0-j}x_\nu^{j+i-1}x^{-i}$. For $j\ge K_0$ it is a
polynomial in $x$ with all coefficients divisible by $x_\nu^{K_0}$
as polynomials in the node. Thus the coefficients of $\lambda^{d_D} u$
through degree $s_0$ agree with those of $t^{s_0}\pi(1/t)$ up to
$O(\rho^{K_0})$, since $\mathcal H$ has bounded coefficients.

\subsection{Uniform bounds and iterated limits}\label{sec:normalized-limits}

To find the degrees that persist in \eqref{eq:finitechart} we need
a lower bound on the norm of $u$. Define
\[
 T_i=t^{i\bmod 2}\widehat S_{\lfloor i/2\rfloor}\quad(i\ge0),
 \qquad \Dcal T_i=T_{i-2},\qquad T_{-1}=T_{-2}=0 .
\]
Use the integers
\begin{equation}\label{eq:indices}
 p_0=L-2-\ell,\qquad R_*=2\ell+2g+3=s_0+g+1,\qquad
 R_*+j=p_0+1 .
\end{equation}
By \eqref{eq:data} and \eqref{eq:pairlim},
\begin{equation}\label{eq:Dlower}
 Y\in\Span\{T_i:i\ge p_0\},\qquad D=\mu tY-\Dcal Y .
\end{equation}
In fact multiplication by $v$ moves the $\widehat S$ index by
at most one and commutes with lowering before reaching index zero.
Starting with $\widehat S_{J_*-1}$ or $\widehat S_{J_*}$, there are at
most $\lfloor\ell/2\rfloor\le d/2-1$ such multiplications. Counting
the odd powers of $t$ separately shows that the even and odd indices
in $Y$ have respective lower bounds
\begin{equation}\label{eq:indicesY}
       (p_0,p_0+3)\quad\text{if $\ell$ is even},\qquad
       (p_0+1,p_0+2)\quad\text{if $\ell$ is odd}.
\end{equation}
Thus for some $0\le\delta\le2\ell+2$,
\begin{equation}\label{eq:degD}
     \deg Y=p_0+\delta,\qquad
     \deg D=\deg Y+1,\qquad d_D-\deg D=2\ell+2-\delta .
\end{equation}
This holds also at limits of normalized data, with $\delta$ computed
anew there. By compactness and injectivity the norms of $D,Y$ are
bounded above and away from zero. The first $2\ell+3$ coefficients
of $\bar D$, taken together, also have norm bounded away from zero.

Put
\[
 \mathcal T_\rho=\norm{\bar C(\rho x)}\,\norm{\bar D(\rho x)}^2,
 \qquad \mathcal N=\norm{\lambda^{d_D} u}.
\]
We use $\gtrsim$ for an inequality up to a positive factor uniform
in the small parameters, and $\asymp$ for the two inequalities.
For $0<\rho<1$ we have $\mathcal T_\rho\gtrsim\rho^{g+4\ell+4}$.
With tildes denoting normalization after the substitution $\rho x$,
\[
 \mathcal H(\rho x)/\mathcal T_\rho
     =\widetilde C(x)\widetilde D(x)\widetilde D(\lambda x).
\]
Its moments under $\Mcal$ against $1,x,\ldots,x^g$ cannot all be
arbitrarily small. Indeed at $\lambda=-1$ test with
$\widetilde C(-x)$ and apply \eqref{eq:positiveM} to
$\widetilde C\widetilde D$, of degree at most $g+d_D<10d$.
The lower bound is uniform on the product of coefficient unit spheres
and persists near $-1$. Removing the truncation in \eqref{eq:pair-high}
costs $O(\rho^{K_0})$. We obtain
\begin{equation}\label{eq:pair-bounds}
\begin{aligned}
 b_i&=\rho^{i-1}\Mcal_y\big(y^{i-1}\mathcal H(\rho y)\big)
                 +O(\rho^{K_0})\qquad (1\le i\le K_0),\\
 \mathcal N&\gtrsim\rho^g\mathcal T_\rho,\qquad
 \norm{\pi}=O(\mathcal N),\qquad |\beta|=O(\mathcal N^2).
\end{aligned}
\end{equation}
For the lower bound on $\mathcal N$ we used
$K_0>2g+4\ell+4$, a consequence of $2g\le3d_P-6$ and $d_P+\ell=d$.
The estimate on $\pi$ follows from the low coefficients. For the
last estimate, if $|\beta|/\mathcal N^2$ tended to infinity, division
of \eqref{eq:finitechart} by $\beta$ would give $D\mid Y$ in the
limit, contrary to \eqref{eq:degD}. Throughout, divisibility passes
to coefficient limits of bounded-degree polynomials if the limiting
divisor is nonzero. Indeed the norm of a product of two unit
polynomials of bounded degrees has a positive minimum, so the
quotients are bounded.

First let $\lambda\to-1$ at fixed $\rho$. We take subsequential limits
of the normalized data and of
\[
       \lambda^{d_D} u/\mathcal N,\quad \pi/\mathcal N,\quad
       \beta/\mathcal N^2,\quad 1/\mathcal N .
\]
The last term is bounded for this fixed $\rho$. These data also
determine $\Pi/\mathcal N$. If $1/\mathcal N\to0$, all the normalized
$b_i$ tend to zero by \eqref{eq:pair-bounds}. Next let $\rho\downarrow0$,
taking subsequences with fixed integer data $d_P,\ell,g,j$ in both
limits. By \eqref{eq:pair-bounds}, $b_i/\mathcal N\to0$ for $i>g+1$.
Write $u_\infty$ for the iterated limit of $\lambda^{d_D} u/\mathcal N$ and retain
$Y,D,W_0$ for the other limits. Equation~\eqref{eq:finitechart}
now gives
\begin{equation}\label{eq:limitfinite}
   u_\infty(t)u_\infty(-t)W_0(t)=\beta'Y(t)+\eta(t)D(t),\qquad
   \norm{u_\infty}=1,\qquad \deg u_\infty\le R_* ,
\end{equation}
with $\beta'\in\R$ and $\eta$ polynomial, absorbing a nonzero scalar.

If $\deg u_\infty=R_*$, then $b_{g+1}/\mathcal N$ has nonzero iterated
limit. Thus on this subsequence for all sufficiently small $\rho$
the first limit of $1/\mathcal N$ was positive. We can then use
the original, unscaled equations
\eqref{eq:reversal}--\eqref{eq:pair-high} at $\lambda=-1$, with
\begin{equation}\label{eq:exactscale}
                    \mathcal N\asymp\rho^g\mathcal T_\rho
\end{equation}
by \eqref{eq:pair-bounds}. Only the necessary scalar equations will be
used at $\lambda=-1$. Construction~\ref{con:residues} was applied
at $\lambda\ne-1$.

Figure~\ref{fig:charts} shows where the two divisibilities are used.
We prove in Section~\ref{sec:finite} that $u_\infty$ in \eqref{eq:limitfinite}
has full degree, so we can recover the unscaled data at fixed $\rho$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
    x=1mm,y=-1mm, font=\small, inner sep=0pt, outer sep=0pt,
    flow/.style={-{Stealth[length=2mm,width=1.6mm]},line width=.6pt},
    chartbox/.style={align=center,minimum width=71mm,minimum height=15mm,
                 draw=black!60,line width=.45pt},
    band/.style={align=center,minimum width=152mm,fill=black!7}]
  \node[band,minimum height=14mm] at (76,7)
    {\textbf{Suppose the construction fails for all admissible choices.}\\
     As $s\downarrow0$ at fixed $\rho$ and $\lambda\ne-1$, we obtain
     \eqref{eq:scalar}--\eqref{eq:pair-residues}.};
  \draw[flow] (35.5,14)--(35.5,20);
  \draw[flow] (116.5,14)--(116.5,20);
  \node[chartbox] (finite) at (35.5,27.5)
    {\textbf{Finite coordinate $t$}\quad \eqref{eq:finitechart}\\
     $D\mid u u_\lambda W_0/\lambda-\beta Y$};
  \node[chartbox] (reversed) at (116.5,27.5)
    {\textbf{Reciprocal coordinate $x=1/t$}\quad \eqref{eq:infinitychart}\\
     $\bar D\mid\lambda^{s_0-1-2d_D}\Pi(x)\Pi(x/\lambda)\bar W_0-\beta\bar Y$\\
     For $x\ne0$ we use \eqref{eq:finitechart}.};
  \draw[flow] (finite.south)--(35.5,41);
  \draw[flow] (reversed.south)--(116.5,41);
  \node[band,minimum height=14mm] at (76,48)
    {\textbf{$\lambda\to-1$ at fixed $\rho$}\quad
     Subsequence limits of $\lambda^{d_D} u/\mathcal N$, $\Pi/\mathcal N$,
     $\beta/\mathcal N^2$ and $1/\mathcal N$ by \eqref{eq:pair-bounds}\\
     At this stage the limit of $1/\mathcal N$ could be zero.};
  \draw[flow] (35.5,55)--(35.5,62);
  \node[chartbox,minimum height=19mm] (degree) at (35.5,71.5)
    {\textbf{$\rho\downarrow0$ along a subsequence}\\
     $\deg u_\infty=R_*$ in \eqref{eq:limitfinite} by Proposition~\ref{prop:rigidity}.\\
     Thus $b_{g+1}/\mathcal N$ has a nonzero limit.};
  \node[chartbox,minimum height=19mm] (restore) at (116.5,71.5)
    {\textbf{Return to the fixed-$\rho$ limits}\\
     The limit of $1/\mathcal N$ is positive for small $\rho$\\
     on this subsequence. We recover \eqref{eq:exactscale}.};
  \draw[flow] (degree.east)--(restore.west);
  \draw[flow] (restore.south)--(116.5,88);
  \node[band,minimum height=16mm] at (76,96)
    {\textbf{Unscaled \eqref{eq:infinitychart} at $\lambda=-1$}\quad
     $\bar D$ and $\Pi$ still depend on $\rho$.\\
     With $\Mcal$ as in Section~\ref{sec:exceptional}, the $2\ell+2$ bounded roots
     $z_i^\pm$ of $\bar D(\rho x)$ tend to $\pm\alpha_i$,\\
     simple zeros of the limiting product $\Pi_*(x)\Pi_*(-x)$ in \eqref{eq:prodsharp}.};
  \draw[flow] (76,104)--(76,110);
  \node[align=center] at (76,119)
    {$z_i^+\longrightarrow\alpha_i\longleftarrow -z_i^-\quad$ in $\C$\\
     The divided difference of $\Pi_\rho(x)\Pi_\rho(-x)$ from \eqref{eq:scaledPi}
     at these arguments gives \eqref{eq:separation}.\\
     The odd part of \eqref{eq:oddbasis} then contradicts \eqref{eq:alternant}.};
\end{tikzpicture}
\caption{Finite and reciprocal equations in the proof of Proposition~\ref{thm:reflection}.}
\label{fig:charts}
\end{figure}

\section{Degrees in the finite limit}\label{sec:finite}

In \eqref{eq:limitfinite}, nonnegativity of $u_\infty(t)u_\infty(-t)$
on the imaginary axis and divisibility under reflection restrict
$\deg u_\infty$ and the lowest indices in $Y$.

\begin{proposition}\label{prop:rigidity}
Let $d$ be even and $\mu=S_{J_*}(3)$. For the normalized
iterated limits in \eqref{eq:limitfinite} obtained in
Section~\ref{sec:normalized-limits} with the restrictions
\eqref{eq:indices}--\eqref{eq:degD}, we have
\begin{equation}\label{eq:rigidity}
  \ell\ \text{even},\qquad \delta=0,\qquad
  \deg u_\infty=R_*,\qquad \deg W_0=j .
\end{equation}
In particular $Y$ is a nonzero constant multiple of
$\widehat S_{p_0/2}$.
\end{proposition}

\subsection{Moment and divisibility bounds}

For the proof write $c_*=3$. Integrate in $v$ against
$\sqrt{4-(v+c_*)^2}\dd v/(2\pi)$ on $(-5,-1)$, averaging equally
over $t=\pm\ii\sqrt{-v}$. Denote this integral by $\meet{\cdot}$.
By \eqref{eq:Chebyshev}, $\meet{t^k\widehat S_i}$ vanishes for
$k<2i$ and equals one for $k=2i$. Thus for $t\widehat S_i$ with
$i\ge1$ the corresponding first nonzero moment has index $2i-1$.
By \eqref{eq:indicesY} the moments of $Y$ vanish below $p_0$,
and by \eqref{eq:Dlower} those of $D$ vanish below $p_0-2$.

Write $e=R_*-\deg u_\infty$, $e'=j-\deg W_0$ and $G=u_\infty(t)u_\infty(-t)$.
Multiply \eqref{eq:limitfinite} by $W_0(-t)$ and integrate.
Since $j=p_0+1-R_*\le p_0-2$,
\begin{equation}\label{eq:scalarintegral}
 0<\meet{|u_\infty W_0|^2}=\meet{\eta(t)W_0(-t)D(t)} .
\end{equation}
In particular $\eta\ne0$. The term $\eta D$ has degree strictly
larger than that of $\beta' Y$ by \eqref{eq:degD}. Comparing degrees
and using $\deg(\eta W_0)\ge p_0-2$ gives
\begin{equation}\label{eq:degreeerrors}
 k:=\deg\eta=R_*-\delta-2e-e',\qquad
                  \delta+2(e+e')\le3 .
\end{equation}
For either parity of $\ell$, write $u_*,W_*,\eta_*$ for the leading
coefficients of $u_\infty,W_0,\eta$, respectively, in the current normalization.

For a row $a(t)=(a_1(t),a_2(t))$ write
$[a]=\det\binom{a(t)}{a(-t)}$, an odd polynomial. We will repeatedly
use
\begin{equation}\label{eq:reflectiondiv}
 GW_0=a_1(t)\widehat S_J+a_2(t)\widehat S_{J-1}
       \quad\Longrightarrow\quad G\mid [a] .
\end{equation}
Indeed by reflecting and eliminating one of the two even polynomials
we find that $G$ divides each of them times $[a]$. They are coprime
by the recurrence.

If $Y=f(t)\widehat S_J$ with $\deg f\le1$, use
$a=f(\beta'+\mu t\eta,-\eta)$. Then $[a]$ is nonzero of degree
$2\deg f+2k+1$ by the term $-2\mu t\eta(t)\eta(-t)$ before
multiplication by $f(t)f(-t)$. For odd $\ell$ and $\delta\le2$,
\eqref{eq:indicesY} gives this form with $2J=p_0+1$ and
$\deg f=\delta-1$. By \eqref{eq:degreeerrors} the determinant degree
is strictly less than $\deg G=2(R_*-e)$, contradicting
\eqref{eq:reflectiondiv}. For even $\ell$ and $\delta=0$ the same
argument with $2J=p_0$ and $f$ constant excludes $e+e'\ge1$.
When $\ell$ is even the value $\delta=1$ is excluded already by
\eqref{eq:indicesY}. Thus we need only treat $\delta=2,3$ for even
$\ell$ and $\delta=3$ for odd $\ell$. In all these cases $e=e'=0$.

For a real monic polynomial $T$ of degree $2J+1$ we will use the bound
\begin{equation}\label{eq:normminimum}
 \meet{|T|^2}\ge A_J=\frac{S_{J+1}(c_*)}{S_J(c_*)}
             >\alpha_*=\frac{c_*+\sqrt{c_*^2-4}}2 .
\end{equation}
The squared norm of its odd part is the squared norm of a monic
polynomial of degree $J$ in $v$ for the weight multiplied by $-v$.
The minimizer is $(\widehat S_{J+1}-A_J\widehat S_J)/v$. It is
polynomial because the numerator vanishes at $v=0$, and it is
orthogonal in the new weight to all lower degrees. Its squared
norm is $A_J$, by taking its inner product with itself and cancelling
$v$ in one factor. The strict inequality follows by induction from
$A_0=c_*$ and $A_i=c_*-1/A_{i-1}$.

\subsection{Even \texorpdfstring{$\ell$}{ell} and a higher term in \texorpdfstring{$Y$}{Y}}

Suppose $\ell$ is even and $\delta=2$ or $3$. With $2J=p_0$ write
\[
 Y=f\widehat S_J+q(t)\widehat S_{J+1},\qquad f\in\R,\qquad
 \deg q=\delta-2 .
\]
Here $f\ne0$. Otherwise the moments of $D$ vanish through
$\deg(\eta W_0)=p_0+1-\delta$, contradicting \eqref{eq:scalarintegral}.
By the recurrence the rows representing $Y,\Dcal Y$ on
$(\widehat S_J,\widehat S_{J-1})$ are
\[
 y=(f+(v+c_*)q,-q),\qquad z=(q,f).
\]
Thus in \eqref{eq:reflectiondiv} we may take
$a=\beta'y+\eta L_1$ with $L_1=\mu t y-z$.
The two degrees of $a$ are at most $R_*+1,R_*-1$.
As $[a]$ is odd and divisible by $G$ of degree $2R_*$, it vanishes
identically. For constant $q$ we have
\[
 [a]=\big(f^2+(v+c_*)fq+q^2\big)[(\beta'+\mu t\eta,-\eta)]\ne0 ,
\]
a contradiction.

Let $q=q_0+q_1t$ with $q_1\ne0$. For the determinant add $v+c_*$
times the second column to the first, an operation unchanged by
reflection. The transformed rows are
\[
          y=(f,-q),\qquad L_1=(\mu tf-q-(v+c_*)f,-\mu tq-f).
\]
Now $\ell\ge2$ by $\delta=3\le2\ell+2$, so $k=R_*-3\ge4$.
The mixed determinants of $y$ with the reflection of $L_1$ have
degree at most three. If $[L_1]\ne0$, then
$\eta(t)\eta(-t)[L_1]$ has degree at least $2k+1>k+3$.
This is incompatible with $[a]=0$.

For a row $L_1=L_e(v)+tL_o(v)$ the identity $[L_1]=0$ is equivalent
to $\det\binom{L_e}{L_o}=0$. It gives
\[
   \mu q_0\big(q_0+(v+c_*)f\big)
         +(\mu f-q_1)(\mu q_1 v+f)=0 .
\]
Comparing the two coefficients, with $\sigma=q_0/q_1$ and
$z_0=q_1/f$, yields
\begin{equation}\label{eq:zeven}
 z_0=\mu+\sigma,\qquad
 \sigma=0\quad\text{or}\quad 1=\mu z_0(c_*+\sigma z_0).
\end{equation}

Since $R_*$ is odd and $j$ even, comparison of leading terms in
\eqref{eq:limitfinite} and integration in \eqref{eq:scalarintegral}
give
\[
       -u_*^2 W_*=\mu q_1\eta_*,\qquad
       \meet{|u_\infty W_0|^2}=-f\eta_* W_* .
\]
Indeed only $-f\widehat S_{J-1}$ in $D$ contributes to the moment
of index $p_0-2$. Since $\deg(u_\infty W_0)=2J+1$, \eqref{eq:normminimum}
gives
\[
              1/(\mu z_0)=\meet{|u_\infty W_0|^2}/(u_*W_*)^2
                    \ge A_J>\alpha_*.
\]
Put $X=\mu z_0$. We have $0<X\le1/A_J<1$, so $\sigma=0$
is impossible since it would give $X=\mu^2$. Otherwise
$1=X(c_*-X)+X^3/\mu^2$ by \eqref{eq:zeven}. The function
$x(c_*-x)$ is increasing on $[0,1]$ and the recurrence gives
\[
 X(c_*-X)\le A_J^{-1}(c_*-A_J^{-1})
        =1-1/S_{J+1}(c_*)^2 .
\]
Here $S_{J+1}(c_*)^2-c_* S_J(c_*)S_{J+1}(c_*)+S_J(c_*)^2=1$
by induction. Since $J+1\le J_*$ and $\mu=S_{J_*}(c_*)\ge S_{J+1}(c_*)$,
the term $X^3/\mu^2$ is strictly smaller than $1/S_{J+1}(c_*)^2$,
a contradiction.

\subsection{The last possibility for odd \texorpdfstring{$\ell$}{ell}}

Suppose $\ell$ is odd and $\delta=3$. Then $2J=p_0+1$ and $j$
is odd. Rescale $Y,D$ by a common nonzero constant and adjust
$\beta',\eta$ so that
\[
              Y=(F_0-\mu Z_0t)\widehat S_J+\widehat S_{J+1}
\]
for real $F_0,Z_0$. Now only the term $\mu Z_0 t\widehat S_{J-1}$
in $D$ contributes to the moment of index $p_0-2=2J-3$. Hence
\[
     \meet{|u_\infty W_0|^2}=-\mu Z_0\eta_* W_*,\qquad
     -u_*^2 W_*=\mu\eta_* .
\]
Thus $Z_0$ is the squared norm of the monic normalization of $u_\infty W_0$,
of degree $2J$. The polynomial $u_\infty$ has odd degree, so there is a
real factor $t-t_0$. On the support of the measure,
$|t-t_0|^2\ge c_*-2=1$. Removing this factor and applying
\eqref{eq:normminimum} gives
\begin{equation}\label{eq:Zodd}
                         Z_0\ge A_{J-1}>\alpha_*>5/2.
\end{equation}

Write $f=F_0-\mu Z_0t$, $y=(f+v+c_*,-1)$, $z=(1,f)$,
$L_1=\mu t y-z$. Here $a=\beta'y+\eta L_1$ in
\eqref{eq:reflectiondiv} has degrees at most $R_*,R_*-2$, and
again $[a]=0$. For $k=R_*-3=2\ell+2g\ge2$ we have
\[
 \frac{[L_1]}{-2t}
  =\mu\big[(F_0-\mu^2 Z_0(Z_0-1))v+1-Z_0+F_0(F_0+c_*)\big].
\]
Since mixed determinants have degree at most three, comparison
of degree $2k+3$ in $[a]$ gives
\begin{equation}\label{eq:Fodd}
 F_0=\mu^2 Z_0(Z_0-1),\qquad
 K_1:=1-Z_0+F_0(F_0+c_*)>0
\end{equation}
for $\mu\ge3$. The term of degree $2k+1$ from
$\eta(t)\eta(-t)[L_1]$ cannot cancel for $k>2$.

It remains to consider $k=2$. Divide $a$ and both sides of
\eqref{eq:limitfinite} by $\eta_*$. Write the new row as
$b_1 y+(t^2+B_1t+C_1)L_1$. In its determinant divided by $-2t$
the coefficient of $t^4$ is $\mu(K_1+b_1 Z_0)$. After setting this
to zero the coefficient of $t^2$ is
$-\mu K_1(B_1^2-\mu B_1-C_1+c_*)$. We get
\begin{equation}\label{eq:oddsmall}
       b_1=-K_1/Z_0,\qquad C_1=B_1^2-\mu B_1+c_* .
\end{equation}

For $v\ge0$, let $\theta=\widehat S_{J-1}/\widehat S_J$.
By the recurrence $0<\theta<1$. Put $w=Z_0-1$ and
$T=v+c_*+F_0+w\theta$. The odd part of the rescaled right side
of \eqref{eq:limitfinite}, divided by $t\widehat S_J$, is
\begin{equation}\label{eq:strictodd}
 \mu T(v+N_1)+K_1(B_1+\mu w)/w,\qquad
                 N_1=B_1^2-\mu(Z_0+1)B_1+c_* .
\end{equation}
Indeed $L_{1,2}=\mu w(t-\mu Z_0)$ and
$L_{1,1}=(v+c_*+F_0)L_{1,2}/w+K_1/w$, giving
\eqref{eq:strictodd} by \eqref{eq:oddsmall}.

To verify strict positivity, divide by $\mu$ and replace $\theta$
by either endpoint $h=0,1$. In both cases we obtain a monic quadratic
in $v$ with linear coefficient at least
$2c_*+F_0-\mu^2(Z_0+1)^2/4>0$ by \eqref{eq:Zodd} and
\eqref{eq:Fodd}. Its constant coefficient is
\[
\begin{aligned}
 &(F_0+c_*+hw)B_1^2
 -\big[\mu(F_0+c_*+h(Z_0+1)w)+1/\mu\big]B_1\\
 &\hspace{3em} +(F_0+c_*)^2+(hc_*-1)w .
\end{aligned}
\]
The bracket is positive and at most $2\mu(F_0+c_*)$, since
$(Z_0+1)w\le 7F_0/(5\mu^2)$ and $\mu\ge3$. Minimizing in $B_1$
therefore gives a lower bound
$(F_0+c_*)^2-w-\mu^2(F_0+c_*)>0$ by \eqref{eq:Fodd}.
By linearity in $\theta$, \eqref{eq:strictodd} is positive for
every $v\ge0$. But the odd part of the rescaled left side, divided
by $t$, is divisible by the even polynomial $G$, which vanishes
at $t_0$. This includes $t_0=0$, since the division by $t$ is
performed on the odd part of $W_0$. We have contradicted
\eqref{eq:strictodd}, completing the proof of
Proposition~\ref{prop:rigidity}.

\section{Separation of opposite roots at infinity}\label{sec:roots}

Since $\deg u_\infty=R_*$ by Proposition~\ref{prop:rigidity}, we can return to
\eqref{eq:infinitychart} after the first limit, at $\lambda=-1$.
The polynomials in these estimates can still depend on $\rho$,
as indicated in Figure~\ref{fig:charts}.
We have \eqref{eq:exactscale}, and $b_{g+1}/\mathcal N$ tends to a
nonzero number. Write
\[
                      \Delta=2\ell+2,\qquad 2J=p_0 .
\]
By \eqref{eq:degD} and \eqref{eq:rigidity} the limit of $\bar D$
has a zero of multiplicity $\Delta$ at zero, while $\bar W_0(0)$
has a nonzero limit. We will locate the $\Delta$ roots tending to
zero and compare the separations within pairs of opposite roots.

\subsection{Rescaling the roots}

Every such root $z$ satisfies $|z|=O(\rho)$. Suppose instead that
$|z|/\rho\to\infty$ along a subsequence. For $x=z,-z$ we have
$\mathcal H(x)=0$, and the points $x_i$ have absolute values $o(|x|)$.
Expanding the fractions in \eqref{eq:reversal} to order $g$ and
using \eqref{eq:pair-bounds} gives
\[
 \frac{x^{g+1}\Pi(x)}{\mathcal N}
 =\frac{x^{g+1}\pi(x)}{\mathcal N}
 +\sum_{k=0}^g x^{g-k}\frac{b_{k+1}+O(\rho^{K_0})}{\mathcal N}
 +O\!\left(\frac{\rho^{g+1}\mathcal T_\rho}{|x|\mathcal N}\right).
\]
At both arguments this tends to the nonzero limit of
$b_{g+1}/\mathcal N$. Yet \eqref{eq:infinitychart} at $z$ gives
$\Pi(z)\Pi(-z)=O(\mathcal N^2)$ since $\bar W_0(z)$ stays away
from zero. This contradiction proves the bound.

After passage to subsequences let
\[
 C^\sharp=\lim\frac{\bar C(\rho x)}{\norm{\bar C(\rho x)}},\quad
 D^\sharp=\lim\frac{\bar D(\rho x)}{\norm{\bar D(\rho x)}},\quad
 \mathcal H^\sharp=C^\sharp D^\sharp(x)D^\sharp(-x).
\]
Then $\mathcal H(\rho x)/\mathcal T_\rho\to\mathcal H^\sharp$.
Also $\deg D^\sharp=\Delta$. Indeed the normalizing denominator
is bounded below by a positive multiple of $\rho^\Delta$, so
all higher coefficients vanish in the limit. The $\Delta$ roots
stay bounded after scaling by $1/\rho$. Their limits are roots
of $D^\sharp$ counted with multiplicity, by continuity of roots.

For two more restrictions on the coefficients put
\[
 E^\#=x^L E(1/x),\qquad Q^\#=x^{L-2}Q(1/x),\qquad
 h^\#=x^\ell h(-1/x).
\]
By \eqref{eq:bezout} and \eqref{eq:pairlim}, $ED+BY=h(-t)$.
Reversal gives
\begin{equation}\label{eq:triangular}
 \bar D(x)=(\mu-x^3Q^\#/E^\#)\bar Y(x)+x^{2L+1}h^\#(x)/E^\#(x).
\end{equation}
The factor of $\bar Y$ is a unit at zero. Now $d_D-1$ is even
and the possible odd terms in $Y$ are $T_i$ with $i=p_0+3,p_0+5,
\ldots,d_D-2$, by \eqref{eq:indicesY}. Thus the odd part of $\bar Y$
is in the span of $\ell$ fixed odd polynomials with initial terms
$x,x^3,\ldots,x^{2\ell-1}$. It follows that
\begin{equation}\label{eq:missingpower}
       [x^{\Delta-1}]D^\sharp=0,\qquad \lim h^\#(0)\ne0 .
\end{equation}
For the first assertion, the coefficient of degree $\Delta-1$ in
$\bar Y$ is a fixed linear combination of earlier coefficients.
By the triangular relation \eqref{eq:triangular}, the same holds
for $\bar D$ since $2L+1>\Delta$. After scaling and normalization
such a linear combination has limit zero in degree $\Delta-1$.
For the second assertion, the limiting $Y$ is a nonzero multiple
of $\widehat S_J$. Its coefficient at that index in
$Q h(-t)-E k(-t)$ can only come from the top term of $h(-t)$
times $Q$, as it takes $\ell/2$ downward steps in the recurrence
from $\widehat S_{J_*-1}$ to $\widehat S_J$. This includes $\ell=0$.

Next, pass to a limit of $\mathcal N/(\rho^g\mathcal T_\rho)$,
positive and finite by \eqref{eq:exactscale}. In \eqref{eq:pair-bounds}
divide the equation for $b_{k+1}$ by $\rho^k\mathcal T_\rho$.
The resulting limits give
\begin{equation}\label{eq:sharpMoments}
 \Mcal(x^k\mathcal H^\sharp)=0\quad (0\le k<g),\qquad
 \Mcal(x^g\mathcal H^\sharp)\ne0 .
\end{equation}
Equation~\eqref{eq:positiveM} with $q=C^\sharp D^\sharp$ now
implies $\deg C^\sharp=g$, since testing $\mathcal H^\sharp$ with
$C^\sharp(-x)$ gives a strictly positive value.

By \eqref{eq:reversal} we have coefficient convergence
\begin{equation}\label{eq:scaledPi}
 \Pi_\rho(x):=\frac{\rho\,\Pi(\rho x)}{\mathcal T_\rho}
 \ \longrightarrow\
 \Pi_*(x):=\Mcal_y\!\left(\frac{\mathcal H^\sharp(y)-\mathcal H^\sharp(x)}{x-y}\right).
\end{equation}
Indeed $\rho\norm{\pi}/\mathcal T_\rho=O(\rho^{g+1})$. Scaling
\eqref{eq:infinitychart} and passing to the limit gives
\begin{equation}\label{eq:prodsharp}
                    D^\sharp\mid\Pi_*(x)\Pi_*(-x)
\end{equation}
since $\rho^2\beta/\mathcal T_\rho^2=O(\rho^{2g+2})$ and the
limit of $\bar W_0(0)$ is nonzero.

\subsection{The exceptional sets of functionals}\label{sec:exceptional}

A single zero of $\Pi_*$ can account for two opposite roots of
$D^\sharp$ in \eqref{eq:prodsharp}. We show that for general
$\Mcal$ this is the only possibility and all those roots are simple.
For this argument we work over $\C$ and take $C^\sharp,D^\sharp$
monic by rescaling. This leaves the zero conditions in
\eqref{eq:missingpower}, \eqref{eq:sharpMoments} and
\eqref{eq:prodsharp} unchanged.

For a fixed monic divisor $U$ of $\mathcal H^\sharp$ of degree $h$,
the vanishing moments in \eqref{eq:sharpMoments} together with
$U\mid\Pi_*$ impose $g+h$ independent linear conditions on $\Mcal$
when $C^\sharp,D^\sharp$ are fixed. Indeed modulo $U(x)$ the
polynomial inside $\Mcal_y$ in \eqref{eq:scaledPi} equals
\[
     \frac{\mathcal H^\sharp(y)}{U(y)}
                    \frac{U(y)-U(x)}{x-y}.
\]
After taking out the common nonzero factor
$\mathcal H^\sharp(y)/U(y)$, the $h$ coefficients in $x$ give a
triangular basis of degrees zero through $h-1$ in $y$. The other
$g$ conditions use $U(y)y^k$ for $0\le k<g$ after the same
factor is removed. All the original tests have degree below $40d$.

Group the nonzero roots of $D^\sharp$ up to sign, writing
$\alpha_1,\ldots,\alpha_q$ for representatives and $a_i,b_i$
for the multiplicities at $\alpha_i,-\alpha_i$, respectively.
One multiplicity may be zero. Let $a_0$ be the multiplicity at zero.
By \eqref{eq:prodsharp} a common monic divisor $U$ of
$D^\sharp(x)D^\sharp(-x)$ and $\Pi_*$ can be chosen of degree
\[
          h=\lceil a_0/2\rceil+\sum_i\max(a_i,b_i)\ge q .
\]
Indeed the combined multiplicity at the two signs in $\Pi_*$
is at least $\max(a_i,b_i)$, and at zero twice the multiplicity
in $\Pi_*$ is at least $a_0$. For fixed multiplicity data and a
choice of the allocation to $U$, there are at most $g+q$ parameters,
the coefficients of $C^\sharp$ and the representatives, subject to
\[
                  \sum_i(a_i-b_i)\alpha_i=0
\]
by \eqref{eq:missingpower}.

If $h>q$ or some $a_i\ne b_i$, the parameters have dimension strictly
less than $g+h$. Thus these conditions hold only in a proper algebraic
subset of the space of functionals. More explicitly, on a chart of
a nonzero maximal minor of the linear conditions, solve for $g+h$
of the moment coordinates in terms of the parameters and remaining
coordinates. The Zariski closure of the image has dimension at most
the sum of these free dimensions, strictly less than $40d+1$.
There are only finitely many charts, multiplicities and allocations.

Consequently outside a finite union of proper algebraic subsets all
roots of $D^\sharp$ are simple nonzero pairs $\pm\alpha_i$, with
$q=\ell+1$. Also the product in \eqref{eq:prodsharp} vanishes simply
at these roots. Otherwise one could increase $h$ by one, since
$D^\sharp(x)D^\sharp(-x)$ contains both roots of a pair twice.
Finally we may require
\begin{equation}\label{eq:alternant}
       \det\big[(1,\alpha_i^2,\ldots,\alpha_i^{2\ell-2},
                        \alpha_i^{2L})_{i=1}^{\ell+1}\big]\ne0 ,
\end{equation}
with only the final column when $\ell=0$. This determinant is a
nonzero polynomial because its expansion has distinct monomials.
Its vanishing would reduce the parameter dimension by at least
one in the remaining case $h=q$. This finishes the specification
of $\Mcal$ for all finitely many degree data. No finite union of
these proper complex algebraic sets can contain the nonempty real
open set in \eqref{eq:positiveM}.

\subsection{The order of separation}

For each $i$ let $z_i^+,z_i^-$ be the roots of $\bar D(\rho x)$
tending to $\alpha_i,-\alpha_i$. At each such root $z$,
\eqref{eq:triangular} gives $\bar Y(\rho z)=O(\rho^{2L+1})$.
By \eqref{eq:infinitychart} at $\lambda=-1$,
\[
             \Pi_\rho(z)\Pi_\rho(-z)=O(\rho^{2g+2+2L+1}).
\]
The polynomial on the left is even, and its limit has a simple
zero at $\alpha_i$. Its divided difference between $z_i^+$ and
$-z_i^-$ tends to a nonzero number, using the derivative for
coincident arguments. Therefore
\begin{equation}\label{eq:separation}
                  z_i^++z_i^-=O(\rho^{2g+2+2L+1}).
\end{equation}

Dividing \eqref{eq:triangular} by the unit multiplying $\bar Y$
shows that
\begin{equation}\label{eq:oddbasis}
 \bar Y(\rho x)+(\rho x)^{2L+1}
      \frac{h^\#(\rho x)}{\mu E^\#(\rho x)-(\rho x)^3Q^\#(\rho x)}
\end{equation}
vanishes at both roots. Its derivative is uniformly bounded on each
fixed complex disk for small $\rho$. By \eqref{eq:separation}, its
odd part at $z_i^+$ is $o(\rho^{2L+1})$. The second summand divided
by $\rho^{2L+1}$ tends to $H_0x^{2L+1}$ with
$H_0=\lim h^\#(0)/\mu\ne0$ by \eqref{eq:missingpower}.

For the odd part of $\bar Y(\rho x)$, use the $\ell$ polynomials
preceding \eqref{eq:missingpower}, scaled to initial coefficient
one after the substitution. They tend to $x,x^3,\ldots,x^{2\ell-1}$.
Their evaluations at any $\ell$ of the $z_i^+$ give an invertible
limiting matrix by the Vandermonde determinant in the distinct
nonzero squares. Hence the coefficients of the odd part in this
scaled basis are $O(\rho^{2L+1})$. Dividing by $\rho^{2L+1}$ and
passing to a limit gives a linear combination of
$x,x^3,\ldots,x^{2\ell-1}$ agreeing with $-H_0x^{2L+1}$ at all
$\ell+1$ points $\alpha_i$. Dividing each equation by $\alpha_i$
contradicts \eqref{eq:alternant}. For $\ell=0$ the first summand
in \eqref{eq:oddbasis} has zero odd part and the contradiction is
immediate.

This proves Proposition~\ref{thm:reflection}. Indeed, after the choices
of $\mu$ and $\Mcal$, failure for all small $\rho$, all sufficiently
close admissible $\lambda$ and all small positive $s$ would give
exactly the successive limits just excluded. Thus some choice in
Construction~\ref{con:residues} excludes every constant, including
zero. For $d=2$ one necessarily has $d_P=2$, $\ell=g=j=0$ and
$\Delta=2$, so the argument covers this endpoint as well.

\subsection{Completion of the classification}\label{sec:completion}

Reversal in grade $n$ carries the constant line onto $\R t^n$.
Thus the last construction fits the same criterion as the others.

\begin{proof}[Proof of Theorem~\ref{thm:classification} and Corollary~\ref{cor:grass}]
Section~\ref{sec:plants} proves the parity criterion and the two
odd-degree assertions. Suppose the degree is even. After exchanging
channels if needed, Proposition~\ref{prop:two} covers two outputs
and Proposition~\ref{thm:realify} covers two even counts.

Otherwise we can take $p$ odd and $m,p\ge3$. If $m$ is even,
Proposition~\ref{prop:dilation} applies. For two odd counts with
different residues modulo four, take $m\equiv3$, $p\equiv1$.
For equal residues order them by $m\le p$. Proposition~\ref{prop:dilation}
then covers both cases except $m=3$, $p\equiv3\pmod4$. In that case
use Proposition~\ref{thm:reflection} with $V(t)=R(1/t)$ and
$k=n$ in \eqref{eq:missing}.

Thus \eqref{eq:missing} holds in every even-degree case in
Table~\ref{tab:cases}. Proposition~\ref{prop:transfer} gives
\eqref{eq:margin}. The choice of a plant without a complex base
point in Section~\ref{sec:plants} then gives the even-degree
assertion of the corollary.
\end{proof}

\appendix
\section{Rational witnesses and open boxes of plants}\label{sec:parameters}

For each even-degree pair we give rational choices for the
determinants in \eqref{eq:missing}. A common linear system then
gives a rational plant, an entrywise radius and a translation
depending on $\lceil M\rceil$. We also specify a rational $V$ for
Corollary~\ref{cor:grass}. The large powers of two in these choices
can be left unexpanded.

\subsection{A bound for the parameter boundary}\label{sec:heights}

For a polynomial or Laurent polynomial $F$ we use the coefficient
norm $\norm F_1=\sum_\nu |F_\nu|$ in all height estimates, including
parameter powers and taking moduli for complex coefficients. Norms
in constraints on frames and tuples remain Euclidean. The following
estimate \cite[Lemma~B.1]{Lu} converts our successive small parameter
choices into a single tuple of rationals. Its parameters $q,t,h,b$
refer only to the size and coefficients of the polynomial to which
we apply the estimate.

\begin{lemma}\label{lem:effective}
Let $P(\tau,y)$ have integer coefficients with $\tau\in[0,1]^k$ and
$y\in\R^q$. Assume $P\ge0$ and $P\to\infty$ as $\norm y\to\infty$
uniformly in $\tau$. Take an integer $t\ge1$ with $\deg_y P\le t$, an even
$h>t$ and an integer $b\ge0$ with $\norm P_1\le2^b$. Put
\begin{equation}\label{eq:exponent}
 \begin{aligned}
   a_0&=\lceil\log_2 h\rceil,\quad Q_0=(h-1)^q,\quad L_0=q(h-2)+t,\\
   E_0&=1+Q_0\big(qa_0+1+(L_0+1)(a_0+b)\big).
 \end{aligned}
\end{equation}
There is a nonzero integer polynomial $g(\tau)$ with
$\norm g_1<2^{E_0}$ and $\deg g\le Q_0(L_0+1)\deg_\tau P$
vanishing on the relative boundary in the cube of
$\{\tau:\min_y P(\tau,y)>0\}$.
\end{lemma}

\begin{proof}
The minimum $\mu(\tau)$ is continuous by restriction to a compact
ball. For $\delta>0$ let $\mu_\delta$ be the minimum after adding
$(\delta/h)\sum_i y_i^h$. By evaluating at an original minimizer
we obtain $\mu_\delta\to\mu$ pointwise. At the perturbed minimum
we have
\[
      y_i^{h-1}=-\delta^{-1}\partial_{y_i}P,\qquad
      h\mu_\delta=F:=hP-\sum_i y_i\partial_{y_i}P .
\]
For each of the $Q_0$ monomials $u$ with individual exponents less
than $h-1$, reduce $uF$ using these equations to a linear combination
of the same monomials. Total degree in $y$ decreases on each
replacement, so there are at most $L_0$ steps along any branch.
With $H=2^b$, the bounds $\norm F_1\le hH$ and
$\norm{\partial_{y_i}P}_1\le tH$ give a bound $B=hH(tH)^{L_0}$
on the sum of coefficient norms in each row of the resulting
matrix in $\tau,\delta^{-1}$. Its entries have degree in $\tau$
at most $(L_0+1)\deg_\tau P$. The monomials at a minimizer give
a nonzero eigenvector with eigenvalue $h\mu_\delta$.

The characteristic polynomial in $z$ has norm at most
$Q_0!(1+B)^{Q_0}<2^{E_0}$ and degree in $\tau$ at most
$Q_0(L_0+1)\deg_\tau P$. Take its coefficient $R(\tau,z)$ at the
highest power of $\delta^{-1}$. Multiplying the eigenvalue identity
by the corresponding power of $\delta$ and taking the limit gives
$R(\tau,h\mu(\tau))=0$. Divide $R$ by its largest common power of
$z$ and set $z=0$ in the quotient to obtain $g$. The quotient
vanishes at $h\mu$ wherever $\mu>0$. At a boundary point $\mu=0$,
so continuity gives $g=0$.
\end{proof}

For a single parameter with $\mu(\tau)>0$ for sufficiently small
$\tau>0$, we may take $\tau=2^{-E_0}$. In fact a nonzero root in
$(0,1]$ of $g$ satisfies $1\le\tau\norm{g}_1$ by removing the
lowest power and estimating the other terms. There can be no first
zero of $\mu$ up to this parameter.

For several parameters assume $\deg_\tau P\le b$, so $\deg g\le E_0$.
We may also need an integer polynomial $F_0\ne0$ to be nonzero,
with $\deg F_0\le E_0$ and $\norm{F_0}_1\le2^{E_0}$. Take $F_0=1$
if no additional condition is needed. Consider the region
\begin{equation}\label{eq:nested}
  0<\tau_1<2^{-3E_0},\qquad
  0<\tau_{i+1}<\tau_i^{4E_0}\quad(1\le i<k).
\end{equation}
On this connected region, convex in logarithmic coordinates,
$gF_0$ has no zero. Indeed choose the monomial with nonzero
coefficient and least exponent vector in lexicographic order
starting at $\tau_k$. If the first differing exponent for another
monomial is at index $i>1$, its ratio to the chosen monomial is
at most $\tau_i/\tau_{i-1}^{2E_0}<2^{-3E_0}$ using the degree bound.
For $i=1$ the ratio is at most $\tau_1$. The sum of coefficient
moduli is less than $2^{2E_0}$, whereas the chosen integer coefficient
has modulus at least one. Thus if the minimum is positive anywhere
in \eqref{eq:nested}, it is positive throughout. In particular we
can take
\begin{equation}\label{eq:layers}
                        \tau_i=2^{-(8E_0)^i}\qquad (1\le i\le k).
\end{equation}

\subsection{Two outputs and realification}

In each case we give the polynomial $P$ as a sum of squares.
Norm constraints on all variables ensure the uniform growth in
Lemma~\ref{lem:effective}. We can use an upper bound on $q$ because
\eqref{eq:exponent} is increasing in $q$.

\paragraph{Two outputs.}
Start with the target $T=(1+x)^{2d-2}$ of Proposition~\ref{prop:two}.
Take successive odd parts as in Lemma~\ref{lem:two} and choose
parameters starting at the innermost step. Suppose $2^A$ clears
the coefficients of $M$ in \eqref{eq:operator}, with $A=0$ for
ordinary differentiation. For each $k$ in that lemma use the
coefficients of $f,g,h_i$ as variables. Write $D$ for the left
side of \eqref{eq:tuple}. Sum the squares of the coefficients of
$T(0)D-D(0)T$ and of the four quantities
\[
 \norm f^2-1,\quad \norm g^2-1,\quad
 \langle f,g\rangle,\quad \sum_i\norm{h_i}^2-1 .
\]
Multiply by $2^{2A}$ to obtain an integer polynomial. Since $T(0)\ne0$,
a zero would give a normalized failure of \eqref{eq:tuple}. Take
\[
 \begin{aligned}
 q&=(\ell+2)(d+1),\qquad t=8,\qquad h=10,\\
 H&=2^{2A}\left(4(q+1)^2+
      \big(4\norm{T}_1\ell(d+1)^5\big)^2\right),\qquad
 b=\lceil\log_2 H\rceil .
 \end{aligned}
\]
Indeed each product $h_i f$ has coefficient norm at most $(d+1)^2$.
The image of each monomial under $L_\eps$ has coefficient norm
at most $d+1$ by induction, including $\eps$ as an indeterminate.
Thus $\norm D_1\le2\ell(d+1)^5$ and $H$ bounds the norm of the
integer polynomial. Set $\eps=2^{-E_0}$ at this stage. The new
denominator divides $2^{A+E_0}$.

\paragraph{Both counts even.}
Use the real and imaginary coefficients of $Z$ in
Proposition~\ref{thm:realify} as parameters in any fixed order. Sum
the squares of the entries of $X\tp X-I_m$ and of the coefficients
below degree $n$ of $\det(Z_\R X)$. Take
\[
 \begin{aligned}
 q&=mN,\quad t=2m,\quad h=2m+2,\\
 H&=m^2(N+1)^2+\big(m!\,(N(p+1))^m\big)^2,\qquad
 b=2m+\lceil\log_2 H\rceil .
 \end{aligned}
\]
Each entry of $Z_\R X$ has coefficient norm at most $N(p+1)$,
so $H$ suffices. The degree in the parameters is at most $2m$.
By Proposition~\ref{thm:realify} every open region of parameters
contains a successful choice. Thus \eqref{eq:layers} applies.

\subsection{The reflected pair}

For Proposition~\ref{thm:reflection}, a single choice must handle
the generality of the functional, the order of the three limits
and invertibility of the system in \eqref{eq:resdef}. We first
give the full list of parameters. Let $J=40d+2$, $y_i=i$ for
$1\le i\le J$, and put
\begin{equation}\label{eq:integerweights}
 \chi_i^0=(-1)^{J-i}\binom{J-1}{i-1}
   \sum_{h=1}^{J} 2\operatorname{Re}
           \prod_{\substack{1\le k\le J\\k\ne i}}(\ii h-k).
\end{equation}
By Lagrange interpolation these integers represent $(J-1)!$ times
the sum of evaluations at $\pm\ii h$ for polynomials of degree
at most $J-1$. Thus they satisfy \eqref{eq:positiveM}. Use
\eqref{eq:exponent} and \eqref{eq:layers} with
\begin{equation}\label{eq:reflectlayers}
 \begin{gathered}
 q=3N,\qquad t=6,\qquad h=8,\qquad b=J^{13},\qquad k=J+3,\\
 \chi_i=\chi_i^0+\tau_i,\qquad
 \rho=\tau_{J+1},\qquad\lambda=-1+\tau_{J+2},\qquad s=\tau_{J+3}.
 \end{gathered}
\end{equation}
The nodes and residues are then given by \eqref{eq:pair-nodes}, with
$\mu=S_{J_*}(3)$ as in Section~\ref{sec:three}.

To prove that these choices suffice we express the frame determinant
at the integers $v=1,\ldots,n+1$ by polynomial determinants. Write
$P(t)=\binom{F(t)}{G(t)}$ on a frame. Instead of solving for all
entries in \eqref{eq:resdef}, solve for the rows
$\ell_i=\omega(z_i)\mathcal R(\lambda z_i)$.
With $\ell$ their stack this system is $\mathsf B\ell=\mathsf T$,
where
\[
 \mathsf B_{ij}=\delta_{ij}+
  s\xi_j\frac{\omega(z_i)\omega^\perp(z_j/\lambda)}
                       {\lambda z_i-z_j},\qquad
 \mathsf T_i=\omega(z_i)P(\lambda z_i).
\]
Here $\delta_{ij}$ is the Kronecker delta. Define
\[
 \mathsf C_{v,j}=s\xi_j
  \begin{pmatrix}
    \omega^\perp(z_j/\lambda)/(v-z_j)\\
    \omega(v)\omega^\perp(z_j/\lambda)/(v(\lambda v-z_j))
  \end{pmatrix},\qquad
 \mathsf D_v=\begin{pmatrix}P(v)\\ \omega(v)P(\lambda v)/v\end{pmatrix}.
\]
These are the columns of $\mathsf C_v$ and the full block
$\mathsf D_v$, respectively. Then
$R(v)X=\mathsf D_v-\mathsf C_v\mathsf B^{-1}\mathsf T$.

A common denominator for all entries is
\begin{equation}\label{eq:commonDen}
\begin{split}
 \Gamma={}&(J!)^{4J}(\rho\lambda)^{4J}
       \prod_{i,j=1}^{J}(\lambda j-i)\\
 &{}\cdot\prod_{v=1}^{n+1}\prod_{j=1}^{J}
               (v\rho j-1)(\lambda v\rho j-1).
\end{split}
\end{equation}
In fact $(\lambda z_i-z_j)^{-1}=\rho ij/(\lambda j-i)$, and
the other two differences give the factors on the second line.
The evaluations at $z_i,z_j/\lambda,\lambda z_i$ introduce at
most $2J$ powers of the denominators $\rho,\lambda$ and integers
at most $J$ per entry, since $\deg A,\deg B,d<J$ and $n+1<J$.
Define integer polynomials
\[
 \Phi_v=\det\left(\Gamma
       \begin{pmatrix}\mathsf B&\mathsf T\\
                       \mathsf C_v&\mathsf D_v\end{pmatrix}\right),
 \qquad F_0=\Gamma\det(\Gamma\mathsf B).
\]
The latter is nonzero as a polynomial since $\mathsf B=I$ at $s=0$.
At $F_0\ne0$ we have
$\Phi_v=\Gamma^{J+3}\det(\mathsf B)\det(R(v)X)$.
Take as the polynomial in Lemma~\ref{lem:effective} the sum of
squares of entries of $X\tp X-I_3$ and of
$\Phi_v-\Phi_1$ for $2\le v\le n+1$. It has frame degree at most
six since only three columns involve $X$. Its minimum is positive
exactly when all real frame determinants are nonconstant, on
$F_0\ne0$. Indeed the $n+1$ evaluations determine a polynomial
of degree at most $n$.

We check the height bound in \eqref{eq:reflectlayers}. The recurrence
gives $\norm{\widehat S_i}_1\le5^i$, and each entry of $\omega$
has norm at most $5^J$. By \eqref{eq:integerweights},
$|\chi_i^0|\le 2J(4J)^{J-1}<2^{J^2}$. The product of the factor
norms in \eqref{eq:commonDen}, including $(J!)^{4J}$, is at most
\[
           (J!)^{4J}2^{4J}(3J)^{J^2}(2J^2+1)^{2J^2}<2^{J^4}.
\]
Every cleared entry has degree and logarithm to base two of its
nonzero coefficient norm at most $J^5$. To see the latter bound,
expand the at most two entries of $\omega$ and the frame row in
each term. After cancellation of denominator factors the remaining
part of $\Gamma$ has the same norm bound $2^{J^4}$. The other
factors cost at most
\[
         2\cdot 5^{2J}(d+1)(1+2^{J^2})(2J)^{6J}
\]
by \eqref{eq:pair-nodes}, the integer evaluations, the numerators of
the three differences and $\norm{\lambda}_1=2$. Here $\Gamma$
has degree at most $5J^2+8J$, and at most $6J$ additional powers
occur per term. Since $J\ge82$, determinant expansion gives
degree and log norm at most $J^7$ for $F_0$ and each $\Phi_v$.
Squaring and summing gives both required bounds with $b=J^{13}$.

Finally every region \eqref{eq:nested} for these parameters contains
a successful choice. For the first $J$ parameters we have an open
set accumulating at zero. Its image in the space of functionals
contains open sets arbitrarily close to the positive functional
in \eqref{eq:integerweights}, since the evaluation map onto the
dual is surjective. We can thus meet \eqref{eq:positiveM} and
avoid all exceptional sets of Section~\ref{sec:exceptional} as well as
the hyperplanes $\chi_i=0$. For these fixed weights the remaining
inequalities permit $\rho$ arbitrarily small, then $\lambda$
arbitrarily close to $-1$ from above, then $s$ arbitrarily small.
For fixed admissible $\rho,\lambda$ the determinant of $\mathsf B$
is nonzero near $s=0$. Failure throughout this region would therefore
give the successive limits excluded in Section~\ref{sec:roots}.
The connectedness argument after \eqref{eq:nested} proves the
claim for the specific tuple \eqref{eq:reflectlayers}.

\subsection{Dyadic choices for the two lists}

For Proposition~\ref{prop:dilation} use the orientation of
Table~\ref{tab:cases} and $D=a+b$ as in \eqref{eq:dimensions}.
Use \eqref{eq:exponent} with $(q,t,h,b)=(v_0,d_0,h_0,b_0)$, where
$v_0=mN$, $d_0=2m$, $h_0=2m+2$ and
\begin{equation}\label{eq:height}
 \begin{split}
 H_0&=N(m+1)2^{m(D+1)+3D+1},\\
 b_0&=\max\{2m(2mD+m+3D),\
  \lceil\log_2((m!H_0^m)^2+m^2(N+1)^2)\rceil\}.
 \end{split}
\end{equation}
For $r_j=(8E_0)^j$ and $\tau_j=2^{-r_j}$, $1\le j\le3$, put
\begin{equation}\label{eq:explicit}
  T=1+\tau_1\tau_2,\qquad q=-T,\qquad
  c=\tau_2(2+\tau_1\tau_2),\qquad \eps=\tau_3 .
\end{equation}
Use $\theta$ from \eqref{eq:choices}, or, for the cases of
Proposition~\ref{prop:centered}, take $\theta=q$ and replace $c$
by zero. We show that these choices suffice in
Construction~\ref{con:main}.

Let $\tau$ vary in the unit cube. Use the frame $X$ in the basis
of powers of $v=u-c$. Denote the response by $D_X$, multiplying
each row by $T^{mD}$ in type $\MM$ to clear denominators.
For $k\ge i$ a difference of order $i$ on $v^k$ gives
$\tau_3^i v^{k-i}\prod_{j=0}^{i-1}(\theta^{k-j}-1)$ including
the scaling by $\eps^i$. Thus
\[
   P(\tau,X)=\sum_{i,j}((X\tp X-I_m)_{ij})^2
                     +\sum_{j=0}^{mp-1}([t^j]D_X)^2
\]
is an integer polynomial, nonnegative and uniformly coercive in
$X$. Its degree in $X$ is at most $d_0$. Its total parameter
degree is at most $b_0$ and the sum of absolute coefficients is
at most $2^{b_0}$. Indeed after clearing, the product of the
$i$ factors involving $\theta$ has norm at most $2^{mD+m}$ and
parameter degree at most $2mD$. For $\theta=-1/T$ the cleared
product has an extra power $T^{mD-\sum_{j=0}^{i-1}(k-j)}$ beside
the factors $(-1)^{k-j}-T^{k-j}$. Also $v$ has Laurent coefficient
norm at most five and parameter degree at most three. This gives
the entry bound $H_0$ including the corrections, and determinant
expansion gives \eqref{eq:height}.

With these bounds Lemma~\ref{lem:effective} applies on the cube.
We check that the region \eqref{eq:nested} with three parameters
contains a point with positive minimum.

In the displaced cases $c=(q^2-1)/\tau_1$. We can first choose
$\gamma=1/\tau_1$ sufficiently large, then $\tau_2$ sufficiently
small to bring $q$ close to $-1$, and finally $\eps=\tau_3$
sufficiently small. In the centered cases only the last two
choices are needed. Thus by \eqref{eq:missing} the minimum of
$P$ is positive somewhere in this region, and by connectedness
it is positive throughout. Positivity at the specified point
excludes the entire line on orthonormal frames, hence on every
frame by a change of basis.

\subsection{Realization by a fixed linear system}

For any of the constructions let $V$ and $k$ be as in
\eqref{eq:missing}, using the rational parameters just specified.
For the reflected pair take $V(t)=R(1/t)$ and $k=n$.
Let $I$ be an ordered set of $m$ columns for which
$\lambda=t^k\det V_I$ has $\lambda(0)\ne0$. Such a choice exists
by the polynomial basis in Proposition~\ref{prop:transfer}. One
may take the first such set in lexicographic order. Let $J$ list
the remaining columns in their original order.

For Construction~\ref{con:main} we give this choice directly. Use
the basis in powers of $v$ and include the clearing factor in type
$\MM$. Label columns by the list and the exponent of $v$. Take
\[
      I=(\mathrm F_b,\ldots,\mathrm F_D,\
                     \mathrm G_{b+1},\ldots,\mathrm G_{D-1+e}).
\]
For $f=a+1$, $g=a+e-1$, $\nu=\binom f2+\binom g2$, the only
contribution to $\lambda$ at order $\nu$ in $\eps$ is the prefix
$(f,g)$ without corrections. Each increment in \eqref{eq:response}
increases the total order. By \eqref{eq:prefix} this term apart
from its power of $\eps$ is a nonzero scalar times
\[
             t^{L-a+g}v^{bf+(b+1)g}=(tv)^{L+e-1},
\]
by the Vandermonde determinants on the two sets of powers of
$\theta$. Since $tv=t^2-ct-1$, the constant coefficient
$\lambda(0)$ is a nonzero polynomial in the parameters. Its
degree and coefficient norm are bounded by $b_0$ and $2^{b_0}$
as in \eqref{eq:height}. Hence we can take $F_0=\lambda(0)$ in
the argument following \eqref{eq:nested}. This proves nonvanishing
at \eqref{eq:explicit}.

Write $Z=\lambda V_I^{-1}V_J$. Its entries are scaled replacement
minors, so they have grade $n$, as does $\lambda$. Use the
coefficient matrix $H$ of the map
\begin{equation}\label{eq:boxlinear}
 \begin{split}
    \V_p^{1\times m}\oplus\V_p^{1\times p}
       &\longrightarrow \R^{1\times m}\oplus\V_{n+p}^{1\times p},\\
     (d,y)&\longmapsto(d(0),dZ-\lambda y).
 \end{split}
\end{equation}
It is injective. In the kernel, $y(0)=d(0)=0$, and $(d,y)/t$
belongs to the rational row span of $[V_I\ V_J]$. A nonzero
such row has grade at most $p-1$ and gives a real base point by
the common kernel argument in Proposition~\ref{prop:transfer}.

For each coordinate row $e_i$ there is a solution with image
$(e_i,0)$. Indeed the polynomial rows obtained in the proof of
Proposition~\ref{prop:transfer} have the same scaled minors up to
a common constant. They have grade $p$, and their columns in $I$
are invertible at zero. Normalizing these columns to the identity
there gives the required solutions. Thus we can compute the rows
of solutions $[D_*(t)\ Y(t)]$ by the normal equations for
\eqref{eq:boxlinear}. Since $D_*(0)=I_m$, we apply
\eqref{eq:companion}--\eqref{eq:realize} to
\begin{equation}\label{eq:boxW}
    W(s)=s^p[\,D_*(1/s)\ \ Y(1/s)-D_*(1/s)Y(0)\,].
\end{equation}
The column change is invertible. The resulting rational plant
$\Sigma_0$ has nonconstant extended determinant on all real frames.

\subsection{The radius and the translation}

We give height bounds for $\Sigma_0$ and then a uniform lower
bound on the positive-degree coefficients in \eqref{eq:extended}.
Put $\ell_2(z)=\lceil\log_2 z\rceil$. The matrix $H$ has $r=m+p(n+p+1)$
rows and $w=N(p+1)$ columns. Multiply \eqref{eq:boxlinear}
and the right hand sides by a common positive denominator.
Let $C_0$ be any nonnegative integer such that the resulting
integers have modulus at most $2^{C_0}$. This only involves the
scaled minors and the identity blocks. For the two lists we can
take the multiplier $2^{b_0r_3}$ and $C_0=b_0(r_3+1)$ by the
parameter degree and norm bounds in \eqref{eq:height}. With
$t_0=n+m$, set
\begin{equation}\label{eq:bits}
 \begin{aligned}
 C_1&=w(2C_0+\ell_2(r)+\ell_2(w)),\\
 C_2&=2C_1+\ell_2(m+1),\\
 C_3&=1+t_0(C_2+\ell_2(2p+3)+\ell_2(t_0)).
 \end{aligned}
\end{equation}
The entries of the integer normal equations are bounded by
$r2^{2C_0}$. By Cramer's rule we get a common positive denominator
$d\le2^{C_1}$ for the
solutions, with numerators of modulus at most $2^{C_1}$.
By \eqref{eq:boxW} the plant has denominator $d^2$ and numerator
bound $2^{C_2}$.

Let $k=d^{2t_0}$. For a plant perturbation $\Delta$, the polynomial
$f_*=k f_{\Sigma_0+\Delta,X}$ has integer coefficients of total
absolute sum below $2^{C_3}$ in $s,\Delta,X$. Indeed each entry of
the matrix in \eqref{eq:extended} multiplied by $d^2$ has coefficient
norm at most $(2p+3)2^{C_2}$. Expand the determinant and use
\eqref{eq:bits}. Also $k<2^{C_3}$.

Use \eqref{eq:exponent} again to define $E'$ by the choices
\[
       q=mN,\qquad t=4m,\qquad h=4m+2,\qquad
       b=4C_3+\ell_2(m^2(N+1)^2+4).
\]
For $0\le z\le1$ use the integer polynomial
\[
 \sum_{i,j}((X\tp X-I_m)_{ij})^2+
       \left(\sum_{j=1}^n\big([s^j]f_*|_{\Delta=0}\big)^2-z\right)^2 .
\]
It satisfies these bounds, since $f_*$ has degree at most $m$ in
$X$ and the coefficient norm of the square is at most
$(2^{2C_3}+1)^2$. The minimum of the inner sum over orthonormal
frames is positive. If it is at most one, it is a boundary point
of the set of $z$ where the displayed polynomial has positive
minimum over all $X$. By Lemma~\ref{lem:effective}, this point is
a root of a nonzero integer polynomial of norm below $2^{E'}$.
Removing any powers of $z$ and estimating the nonconstant terms
shows the root is greater than $2^{-E'}$. Consequently
\[
          \sum_{j=1}^n|[s^j]f_{\Sigma_0,X}|>
                       \rho:=2^{-E'-C_3}\qquad(X\tp X=I_m).
\]

Set $\zeta=E'+2C_3+2$. On the box of entrywise radius $2^{-\zeta}$
about $\Sigma_0$, the sum of absolute coefficient changes is at
most $2^{C_3-\zeta}=\rho/4$, since each changed monomial contains
a perturbation entry. We can use $c_0=\rho/2$, $B_0=2^{C_3}$ and
$R=2^{\zeta+n}$ in Proposition~\ref{prop:transfer}, since
$B_0((1+1/R)^n-1)\le B_0(2^n-1)/R<\rho/4$. Translating the box by
$(R+\lceil M\rceil+1)I_n$ in the state matrix gives \eqref{eq:margin}.
If we exchanged the counts, transposing the plant as in
Section~\ref{sec:plants} preserves the entrywise radius.

\subsection{A rational matrix without complex base points}

The nonconstancy of the extended determinant on all real frames
holds throughout the box before translation. Inside it we now
choose a companion plant without complex base points. With $W$
from \eqref{eq:boxW} and $O$ from \eqref{eq:osc}, let
\begin{equation}\label{eq:mix}
 W_\tau=(1-\tau)W+\tau O,\qquad
 V_\tau(t)=t^p W_\tau(1/t),\qquad \tau=2^{-\zeta^2}.
\end{equation}
The entries of the plant change by at most
$\tau(2^{C_2}+2^p)<2^{-\zeta}$, since $\zeta>C_2+p+2$.

To check the base point condition let $\tau$ vary. The complex
parameters for which $W_\tau$ has a complex base point form a
Zariski closed set missing $1$ by the proof of
Lemma~\ref{lem:generic}. Thus there are only finitely many. Write
$X$ in $2mN$ real coordinates, with $X^*$ its conjugate transpose.
On $[0,1]$ these exceptional parameters are precisely the zeros
of the minimum over $X$ of
\[
    \sum_{i,j}|(X^*X-I_m)_{ij}|^2+
        \sum_{j=0}^n\big|[s^j]\det(d^2 W_\tau(s)X)\big|^2 .
\]
Indeed one can take an orthonormal basis on every complex plane.
Each such zero is a relative boundary point of positivity.

This integer polynomial is uniformly coercive in $X$, with degree
at most $2m$ in $X$ and at most $2m$ in $\tau$. Its coefficient
norm is at most $m^2(4N+1)^2+2^{2C_3}$. In fact each entry of
$d^2W_\tau$ has norm at most $2^{C_2}(2(p+1)+2^p)$, so the
determinant has norm at most
\[
       m!\big(N2^{C_2+p+3}\big)^m\le 2^{C_3}.
\]
Here each complex entry of $X$ has coefficient norm two, and
\eqref{eq:bits} suffices since $t_0=m(p+1)\ge N$,
$m!\,N^m\le t_0^{2m}$ and $2^{p+3}\le(2p+3)^{p+1}$ for $m,p\ge2$.
We can therefore use the same bounds as for $E'$ with the number
of variables doubled. The resulting exponent $E''$ is less than
$(E')^2$, since in \eqref{eq:exponent} the factor $Q_0$ is squared
and its multiplier, greater than two, at most doubles.
Every positive exceptional parameter in $[0,1]$ exceeds $2^{-E''}$.
This excludes the choice in \eqref{eq:mix} from the exceptional set.

Hence $V_\tau$ has no complex base point. Its maximal minors span
$\V_n$, since otherwise at most $n$ linear equations would define
the base points as in Lemma~\ref{lem:generic}. Thus their gcd is
one and their maximum degree is $n$. Reversal takes the constant line to
$\R t^n$, so $\det(V_\tau X)\notin\R t^n$ on every real frame.

If the counts were exchanged, take as rows the transposes of
the $p$ solutions $y(t)$ of grade $m$ given by
\[
      V_\tau y=0,\qquad y(0)_{\text{last }p}=e_j,\quad 1\le j\le p .
\]
Each system is square since $m(m+p+1)+p=N(m+1)$. In the homogeneous
system $y(0)=0$ because $V_\tau(0)=[I_m\ 0]$. If $y\ne0$,
an $m$-plane containing the coefficient vectors of $y/t$ gives a
base point. This proves invertibility. The maximal minors of the
new matrix are proportional over $\R(t)$ to the signed complementary
minors of $V_\tau$ by orthogonality. The factor is polynomial by
gcd one and constant by attainment of degree $n$. It is nonzero
by the prescribed values at zero. By Cauchy--Binet the determinant
on a plane thus agrees up to a nonzero constant with that on its
annihilator for $V_\tau$, over either field.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in
developing and checking mathematical arguments, searching the
literature, preparing and revising the manuscript, and preparing
and running reproducible computational materials. The mathematical
conclusions are based on the arguments presented in the paper.
The author takes responsibility for the manuscript.

\end{document}